\documentclass[11pt]{article}
\usepackage[letterpaper,margin=.96in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathrsfs,amsmath,amssymb,amsthm,mathtools,microtype,xcolor}
\usepackage{fancyhdr}
\definecolor{ink}{HTML}{162F46}
\definecolor{sea}{HTML}{006665}
\definecolor{mute}{HTML}{546C77}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=sea,urlcolor=sea,citecolor=sea,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\usepackage{enumitem}
\setlist[enumerate,1]{label=\textup{(\arabic*)}}
\title{Ordinary Chowla correlations of all orders}
\author{Vlado Vojdanovski}
\date{}
\hypersetup{pdfsubject={The local Gowers criterion and its application to the Liouville and M\"obius functions},
bookmarksopen=true,bookmarksopenlevel=-1}
\newcommand{\righthead}[1]{\fancyhead[R]{\footnotesize\sffamily\color{sea}#1}}
\righthead{Introduction}
\fancypagestyle{appcontents}{\righthead{Contents}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Zh}{\widehat{\mathbb Z}}
\newcommand{\one}{\mathbf 1}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}

\newcommand{\cD}{\mathcal D}
\newcommand{\cE}{\mathcal E}

\newcommand{\cG}{\mathcal G}

\newcommand{\cL}{\mathcal L}
\newcommand{\cM}{\mathcal M}
\newcommand{\cP}{\mathcal P}
\newcommand{\cR}{\mathcal R}
\newcommand{\cS}{\mathcal S}

\newcommand{\cW}{\mathcal W}
\newcommand{\eps}{\varepsilon}
\newcommand{\la}{\lambda}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\T}{\mathbb R/\mathbb Z}

\allowdisplaybreaks[1]

\newcommand{\cJ}{\mathcal J}

\newcommand{\cQ}{\mathcal Q}

\newcommand{\EE}{\mathbf E}

\DeclareMathOperator{\Lip}{Lip}
\DeclareMathOperator{\Ent}{H}
\DeclareMathOperator{\KL}{KL}
\DeclareMathOperator{\MI}{I}
\DeclareMathOperator{\Law}{Law}
\newcommand{\qcost}{\mathcal B}
\newcommand{\qbig}{\mathcal D}

\newcommand{\sB}{\mathscr B}
\newcommand{\sP}{\mathscr P}
\newcommand{\sU}{\mathscr U}
\newcommand{\sV}{\mathscr V}
\DeclareMathOperator{\Poly}{Poly}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\conv}{conv}

\DeclareMathOperator{\tr}{tr}
\newcommand{\rad}{\operatorname{rad}}

\newcommand{\M}{\mathcal M}
\newcommand{\outline}[2]{\subsection*{\textnormal{(#1)}\quad #2}
\addcontentsline{toc}{section}{\protect\numberline{#1}#2}}
\newcommand{\appendixcontents}{\clearpage\thispagestyle{appcontents}
{\Large\bfseries\color{ink}Contents\quad\textnormal{\large Appendix and references}\par}
\vspace{.3em}\setlength{\parskip}{0pt}}
\makeatletter
\renewcommand*\l@section[2]{\@dottedtocline{1}{.75em}{2.95em}{#1}{#2}}
\renewcommand*\l@part[2]{\addvspace{.82em}\begingroup\bfseries
\@dottedtocline{0}{0em}{3.15em}{#1}{#2}\endgroup\nobreak}
\makeatother
\begin{document}
\makeatletter\renewcommand*\toclevel@part{-1}\makeatother
\pdfbookmark[-1]{Introduction and main results}{opening}
\maketitle
\thispagestyle{empty}

\begin{abstract}
We prove that the product of the Liouville function along any
fixed collection of pairwise nonproportional affine forms of positive
slope has mean zero. The average is over the integers up to $x$,
with $x$ tending to infinity through all real values.
We show that the full family of correlation estimates is equivalent
to local Gowers uniformity of every fixed order. The reduction keeps
track of the cutoff under dilations and constructs a common predictor
on many prime progressions. In the appendix we prove local uniformity
at every length tending to infinity. The proof transfers a correlation
to longer intervals while preserving the class of nilsequences, then
uses estimates for prime sums from the Dirichlet case of the extended
Riemann hypothesis.
\end{abstract}
\medskip
\noindent
Let $\lambda(n)=(-1)^{\Omega(n)}$, where $\Omega(n)$ counts
prime factors with multiplicity, and let $\mu$ be the M\"obius
function. We consider Chowla's conjecture for correlations of
fixed order.

\begin{theorem}\label{main}
Fix $k\ge1$ and integers $a_j>0$ and $b_j$ for $1\le j\le k$
with $a_i b_j\ne a_j b_i$ whenever $i\ne j$.
For every periodic $c\colon\Z\to\C$,
\begin{equation}\label{ordinary}
       \sum_{1\le n\le x}c(n)\prod_{j=1}^k
                         \la(a_j n+b_j)=o(x)\qquad(x\to\infty).
\end{equation}
The same conclusion holds with any or all of these Liouville
factors replaced by odd positive powers of the M\"obius function.
One may also include fixed positive even powers of the M\"obius
function on further integer affine forms of positive slope.
Terms with nonpositive arguments are omitted.
\end{theorem}

In particular, for distinct integers $b_1,\ldots,b_k$ and signs
$\epsilon_1,\ldots,\epsilon_k$, the set of $n$ such that
$\lambda(n+b_j)=\epsilon_j$ for all $j$ has natural density $2^{-k}$.
This follows by expanding $2^{-k}\prod_j(1+\epsilon_j\lambda(n+b_j))$.
The same relative density holds in every fixed arithmetic progression.

Write $[H]=\{0,\dots,H-1\}$. The interval Gowers norm
$\|f\|_{U^s[H]}$ uses the uniform average over integer cubes
contained in $[H]$, with the $2^s$-th root taken.

\begin{theorem}[Local criterion]\label{criterion}
The following assertions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
 \item For every nonempty finite set of distinct integer
 shifts, the ordinary mean of the product of the shifted
 Liouville functions tends to zero.
 \item For every integer $s\ge2$,
 \begin{equation}\label{local}
    \lim_{H\to\infty}\limsup_{x\to\infty}
    \frac1x\sum_{x\le n<2x}
       \|( \lambda(n+i))_{i\in[H]}\|_{U^s[H]}=0 .
 \end{equation}
 \item All the conclusions of Theorem~\ref{main} hold.
\end{enumerate}
For a fixed $s\ge2$, \eqref{local} at that order alone
implies \textup{(iii)} for all $k\le s+1$.
\end{theorem}

\noindent
Theorem~\ref{criterion} uses the inverse theorem \cite{GTZ} and
prime uniformity \cite{TT}. It requires no assumption on zeros of
$L$-functions.
We obtain Theorem~\ref{main} by applying this criterion to
\hyperref[app:localmain]{Theorem~\ref*{app:localmain} of Appendix A}.
The Dirichlet case of \cite[Corollary 1.2]{D} enters
the prime sum estimate in Section~\ref{app:G:ex}.

\clearpage

\begingroup\normalsize
\phantomsection\pdfbookmark[-1]{Background and structure of the proof}{context}
{\noindent\large\bfseries Background and structure of the proof\par}\medskip
\noindent
Chowla's conjecture for $\lambda$ \cite[Problem 57]{Ch}
concerns polynomials which are not constant multiples of squares.
We treat the case of products of linear factors. The
corresponding assertion for shifts of $\mu$ follows by a
squarefree sieve. For the relations between the formulations see
\cite{Ra}.

Tao \cite{Ta} established the logarithmically averaged
two-point conjecture. Tao and Ter\"av\"ainen proved the odd-order
cases with logarithmic averaging \cite{TTl} and at almost
all scales with ordinary averaging \cite{TTa}.
For ordinary two-point correlations the estimates of
\cite{O} and \cite{H} give logarithmic savings.
Our proof treats all orders together and gives no rate of convergence.

The link with local uniformity goes back to Tao
\cite[Theorem 1.8]{T} for logarithmically averaged
correlations. Matom\"aki, Radziwi\l\l, Tao, Ter\"av\"ainen and Ziegler
\cite[Proposition 1.7]{M} obtained a sufficient
short-interval condition in that setting. A difficulty for the
ordinary mean is that division by a prime changes the cutoff.
We keep $t=n/N$ as a coordinate in the limiting measure.
Dilation by $p$ then moves both the time interval and the sites
of the product.

Section~\ref{sec:deduction} reduces the local criterion to two
estimates. Part~\ref{part:recover} proves the recovery estimate
(Proposition~\ref{recovery}), and Part~\ref{part:local} proves the
weighted uniformity estimate (Proposition~\ref{marked}).
The deduction of Theorem~\ref{main} is on page~\pageref{ded:main}.
Appendix A gives an independent proof of local uniformity.
Its main steps are summarized on pages
\pageref{app:localmain}--\pageref{app:how}.
\par\endgroup\medskip
\pdfbookmark[-1]{Contents}{contents}
\begingroup\small\linespread{1.03}\selectfont
\tableofcontents
\endgroup

\clearpage\phantomsection
\addcontentsline{toc}{part}{Outline of the proof}
\righthead{Outline of the proof}
\section*{Outline of the proof}
\outline{i}{The ordinary cutoff and the limiting law}

Fix any sequence of cutoffs $N\to\infty$. Pass to a subsequence
on which the following data converge in law on compact intervals
of positive time, using mass $1/n$ at each $n$,
\[
 t=n/N,\qquad z=(n\bmod d)_{d\ge 1},\qquad
 X_r=\lambda_{\mathbb Q}(n+r)\quad(r\in\mathbb Q).
\]
For positive $a/b$ the last function equals $\lambda(a)\lambda(b)$.
The limiting measure $\M$ has time marginal $dt/t$ and the
residues are Haar at each time, up to null sets. The time test
$t\,\one_{\epsilon\le t\le 1}$ changes $1/n$ to $1/N$ on the
retained interval. Sending $\epsilon$ to zero therefore gives
the ordinary cutoff.

\paragraph{Conditional means at distinct sites.}
Let $M_i$ be the conditional expectation of $X_i$ given $t,z$
and all signs except $X_i$. The key identity in
Lemma~\ref{omit} is that $M_i$ can still be read if any fixed
finite set of signs is hidden. To prove this, we dilate by a randomly chosen divisor.
At the dilated point there are many choices for that divisor even
given the entire sample. A fixed finite set of questions about
exterior signs can thus be made to avoid the hidden positions.
Consequently in a product at distinct sites each $X_i$ can be
replaced by $M_i$ in turn, against any bounded test of $t,z$.

\paragraph{Prime dilations.}
Write $S$ for translation by one, $D_p$ for dilation by a prime
and $K_p(z)=p\one_{p\mid z}$. In the limit,
\[
 (D_p)_*\M=K_p\M,\qquad D_p S^h=S^{ph}D_p,\qquad
                      M_0(D_p y)=-M_0(y).
\]
Proposition~\ref{recovery} supplies a \emph{single} observation $C_P$
such that $C_P(D_p y)$ recovers $M_0(y)$ in mean square over
$p\in[P,2P)$ and $1\le t\le 5$ along a sequence $P\to\infty$.
At the upper point the product is now sampled at the sites
$ph_i$ with weight $K_p$. Translation invariance permits a common
shift $v\in[0,P)$.

The number of possible $C_P$ words of length $O(P)$ has logarithm
$o(P/\log P)$. For any one fixed word, the shifted weights
$K_p(z+v)$, averaged in $v$ against bounded coefficients, give
independent bounded random variables in $p$ under Haar measure.
A union bound over all words therefore allows us to replace $K_p$
by one even when the word uses the residues. The prime step is
now amenable to Gowers estimates.

\outline{ii}{A common prediction on prime progressions}

The scale $P$ is chosen inside a fixed ordinary limit law.
This order of limits is essential. The prediction can depend
on that law, and no bound on its finite approximation in
terms of the original cutoff is needed.

\paragraph{Sampling the divisors.}
Approximate $M_0$ by a function of time, a finite residue and
a finite set $\mathcal J$ of other signs. At a position $i$
with $d\mid z+i$, the same prediction can be tried using
the signs at $i+ds$ for $s\in\mathcal J$. The divisor family
in Lemma~\ref{C:choices} gives many eligible choices of $d$
under a suitable weight. Different choices can share a query
only through $ds=d's'$. Thus each set of queries meets at
most $|\mathcal J|^2$ sets, including itself. Randomly retaining
a small fraction of eligible sites gives a low-variance
estimate of the average over $d$. A fixed choice for each
sample yields the first list of words.

\paragraph{Iteration.}
Introduce several short prime intervals at each stage. Give
weight to positions where two primes from each interval
are available, so there are many possible rows through a
position. Two different rows meet at most once. If $\beta$
bounds any single posterior row probability, the error
bound of Lemma~\ref{entropy} is
\[
                e_{\rm out}\le e_{\rm in}+2\sqrt{\beta}
                                      +(8J_{\rm err})^{1/4}.
\]
The first error has coefficient one. The last term controls
information shared by pairs of rows after a small subset of
row messages has been retained. Both additional costs are
summable with total $o(1)$ in the construction.
After stage $j$ the logarithm of the list size is bounded
by the block length divided by the weight cap, times
$\exp(-u^{19/10}(13/10)^j)$, with $u=\log\log Q$
and $Q$ the initial divisor scale.

\paragraph{Fitting the rows.}
Use the earlier list to compare candidate rows, and the final
list to record a large block at much lower cost per position.
First fit rows corresponding to composite divisors from the
later prime intervals. Then fit rows of a new prime $p$ at
their intersections with those composite rows. The concentration estimates
hold simultaneously for every possible record. In particular
the proof never conditions the top residues on which record
was actually selected.

The final observation averages the prime rows and then removes
the earlier weights. The new prime scale $P$ is set by the
\emph{later} intervals alone. This leaves room to store all the
earlier choices while retaining logarithmic count $o(P/\log P)$.

\outline{iii}{A weighted form of the local criterion}

A second use of the word list is needed. Write $\nu_P=\E_{p}K_p$
for the mean over the primes in $[P,2P)$. Recovery controls
$C_P+M_0$ in the measure $\nu_P\,d\M$. To show that $C_P$ has
small $U^s$ norm, first seek cancellation of
\[
              \frac1P\sum_{i=0}^{P-1}
                 \nu_P(z+i)X_i\,w(i)
\]
on average, maximized over bounded-complexity nilsequences $w$
of degree at most $s-1$. Dividing out $p$ at once leaves
only one position of a given progression in the block.

\paragraph{Changing length once.}
In Theorem~\ref{B:main} the original weight is denoted by $W$.
Two auxiliary bands of much smaller primes send the original
block and a longer one to the same upper length. With $H=P$,
these lengths satisfy
\[
     H'=2^\ell H,\qquad 2^k H=2^{k-\ell}H',\qquad
     \ell=\lfloor(\log H)^{1/5}\rfloor .
\]
Each auxiliary band has an operator
$U_j A=-\sum_q w_{j,q} A\circ D_q$, where the nonnegative
weights sum to one. The Gram estimate of Lemma~\ref{B:rem}
permits a common choice of $k$ for which the two lowered
tests have nearly equal pairings with $X_0$ in the measure
$W\,d\M$.

Suppose a weighted pairing at length $H$ is large.
Lemma~\ref{B:round} and Lemma~\ref{small:approx}
produce an upper test $C$ for which subtracting $U_k C$
decreases the \emph{unweighted} squared norm by a fixed amount.
At length $H'$ the pairing with $U_{k-\ell} C$ is small.
Indeed division by the original prime now leaves length
$\lfloor H'/p\rfloor\to\infty$, where the unweighted local
hypothesis applies. So subtraction barely changes the original
weighted pairing. Repetition would give a negative squared norm.

\paragraph{Returning to ordinary words.}
Conditional Jensen transfers the resulting maximal estimate
from $X_i$ to $M_i$, then recovery transfers it to $C_P$.
For each possible word, select a wave nearly maximizing its
\emph{unweighted} pairing. Concentration over this list removes
$\nu_P$. The inverse theorem now gives small $U^s$ norm.

For $k\ge 2$ the $k$ forms $v+ph_i$ are joined by the
form $p$ when replacing the primes by a periodic model. The
latter step uses prime uniformity of order $k$. After Fourier
expansion the dependence on $p$ can be absorbed into two of
the other forms, leaving order $\max(2,k-1)$ sufficient for the word.

\outline{iv}{Transfer to longer intervals}

Starting from a failure of local uniformity, the inverse theorem
produces a positive correlation with a test on short blocks.
The number of changes of length needed to reach
$(\log\log X)^{12}$ can grow without bound. The test on each
block is allowed to lie in a scaled convex hull of a fixed
list of observables, evaluated on arbitrary polynomial orbits
in fixed filtered nilmanifolds. This list stays fixed.

\paragraph{An upper test and three comparisons.}
Write $UA(n)=-\sum_{p}w_p A(pn)$ for a narrow band near $P$
with reciprocal prime weights normalized to sum to one.
In the harmonic inner product its adjoint is
\[
               B(n)=-\sum_{p\mid n} w_p p A(n/p).
\]
This is usually too sparse for a direct norm argument.
The terms of $\|B\|^2$ with distinct primes $p,q$ are computed
by writing $n=pqm$. Their sum equals $\|UA\|^2$ up to the
small diagonal of the latter. Lemma~\ref{app:B:raise} constructs
a bounded test $C$ on the upper blocks satisfying, up to
the stated small errors,
\[
      \|C\|^2\simeq\|UA\|^2,\quad
      \Re\ip A{UC}\simeq\|UA\|^2,\quad
      \|UC\|^2\le\|UA\|^2+\text{error}.
\]
Thus subtracting $UC$ gains about $\|UA\|^2$ in squared norm.
The same calculation gives $\|UA\|\le\|A\|+o(1)$.

\paragraph{The statistical and geometric steps.}
For the first step each prime has a finite label $Y_p$ giving
a residue and a rounded row. Choose one observation $\omega$
minimizing
\[
                  \sum_p w_p \mathsf H(Y_p\mid\omega)
                                      +\theta\mathsf H(\omega).
\]
Comparing with refinements controls how much dependence
remains between pairs of rows. Comparing with the trivial
observation controls how far the conditional residues can
be from uniform. The estimate retains the cost of rare
intersections when $P$ is much larger than the lower length.

The conditional average is structured separately on each
progression. Theorem~\ref{app:D:main} approximates it by the
original class on the \emph{whole} block. A higher Gowers norm
first detects an error. Convex separation then reduces the
problem to extending a polynomial sequence from a progression
while matching a prescribed projection. The induction is
on the dimension of the kernel of that projection, even when
the dimension of the base increases.

\outline{v}{Cancellation at the final scale}

Two broad ranges of primes are marked \emph{before} the first
change of length. Each normalized count is then close enough
to one in mean square for the original positive correlation
to survive. At length $H\asymp(\log\log X)^{12}$ retain one
narrow band near $P$ from the first range. Keep the second
count $\overline W$ averaged over its entire range.

\paragraph{A finite set of levels.}
Let $\nu_j$ count ordered $j$-tuples in the first band whose
product divides the argument, divided by the $j$-th power
of the reciprocal prime mass. With $\nu_0=1$ put
$F_j=\lambda\overline W\nu_j$. At length $HP^{j-1}$ use
the \hyperref[app:E:rec]{exact identity}
\[
             \ip{F_j}A=\ip{F_{j-1}}{UA}.
\]
At level zero $F_0$ has bounded local norm. At a fixed sufficiently large
level $J$ the pairing is small by Theorem~\ref{app:H:thm}.
On tests of norm at most one, compare
$\Re\ip{F_j}A/D_j$ with the corresponding quantities at
the two neighbouring levels, where $D_j/D_{j-1}$ decreases
slightly with $j$. If passing to $UA$ below or $C$ above
after normalization fails to increase the ratio sufficiently,
the three norm comparisons above make the
renormalized $A-\theta UC$ improve it at the present level.
The repeated gain exceeds the uniform bound before the costs
or supports can exceed their allowed sizes.

\paragraph{The estimate at level $J$.}
Extracting a prime from $\overline W$ and applying
Cauchy--Schwarz gives many pairs of intervals whose polynomial
orbits correlate after cross multiplication by primes.
The locations satisfy $|px-qy|\le Q/10$, with $p,q$ in one
doubling band near $Q$. The prime estimate in
Section~\ref{app:G:ex} controls expansion of this graph.
Lemma~\ref{app:G:paths} preserves many paths of length four
between large subsets, allowing the comparison to be lifted
repeatedly despite deletions.

For polynomial phases the comparisons force a common
logarithmic phase up to rational and slowly varying terms.
An estimate for twisted Dirichlet polynomials rules this out.
For a nonabelian obstruction one passes to a two-step group
with a one-dimensional commutator subgroup. Lifting the central congruences
gives a real differential equation, forcing too many prime
ratios into the thin set defined by \eqref{app:H:strip}.
The Fourier bound on that set contradicts the edge count.
The \hyperref[app:H:extract]{dimension induction} covers the remaining
cases and completes the local estimate.

\clearpage
\righthead{\ifnum\value{part}>0 Part \thepart\else Local criterion\fi}
\phantomsection\addcontentsline{toc}{part}{Proof of the local criterion}
\section*{Proof of the local criterion}

The implication from ordinary correlations to \eqref{local}
is short. For fixed $H$ the distribution of the sign word
is asymptotically uniform, by expanding word indicators and
subtracting prefixes. In the expected $2^s$-th power
of the norm of a fair random word, a cube contributes zero
unless there is a repeated vertex. The repeated cubes
number $O_s(H^s)$ by one linear constraint, among
$\asymp_s H^{s+1}$ cubes. This proves \eqref{local} by
H\"older. The implication (iii) $\Rightarrow$ (i) is immediate.

For (ii) $\Rightarrow$ (iii) we work with a fixed integer $s_0\ge2$
and assume
\eqref{local} only at $s=s_0$. We prove (iii) for $k\le s_0+1$.
All nilsequences used in the reduction can have filtration degree
at most $s_0-1$.
\section{Ordinary limit laws}\label{sec:laws}

For $a,b>0$ integral set $\la_{\Q}(a/b)=\la(a)\la(b)$.
Complete multiplicativity and $\la^2=1$ make this definition
unambiguous. Give it arbitrary sign values at nonpositive
arguments. For any sequence of cutoffs $N\to\infty$ form
the measures
\[
 \sum_{n\ge1}\frac1n
 \delta_{(n/N,\,n,\,(\la_{\Q}(n+r))_{r\in\Q})}
 \quad\text{on}\quad
 (0,\infty)\times\Zh\times\{-1,1\}^{\Q}.
\]
Here $\Zh=\varprojlim_d\Z/d\Z$ and the integer $n$ in the
middle coordinate represents all its residues. The last two
spaces are compact metrizable. On compact subintervals of
$(0,\infty)$ we may therefore take a joint subsequential
limit, written
\[
  d\cM=(dt/t)\,d\mu_t,\qquad y=(t,z,(X_r)_{r\in\Q}).
\]
We call this an ordinary law. Indeed on a compact interval
the arithmetic weight $1/N$ is obtained simply by multiplying
the measure by $t$. Counting in every fixed residue class
gives the Haar law $dz$ for $z$ at almost every $t$. We write
$\mu_I$ for normalized restriction to any compact time
interval $I$ of positive length.

For an integer $d\ge1$ put $K_d(z)=d\one_{d\mid z}$.
Define a shift $S$ and dilation $D_d$ by
\begin{align}
 S(t,z,X)&=(t,z+1,(X_{r+1})_r),\nonumber\\
 D_d(t,z,X)&=(dt,dz,(\la(d)X_{r/d})_r),\nonumber\\
 S_*\cM&=\cM,\qquad (D_d)_*\cM=K_d(z)\cM,\qquad
 D_dS=S^dD_d,\quad D_dD_e=D_{de}.                 \label{affine}
\end{align}
The notation $dz$ in the argument of $D_d$ denotes
multiplication by $d$. In the first measure identity shift
the summation variable by one. The time displacement and
the total weight change on compact intervals tend to zero.
For the second, substituting $m=dn$ gives exactly the multiplier
$d$ on the indicated slice, with the sign rule true eventually
on every fixed finite cylinder. Each map is an isomorphism
onto its image, by its explicit inverse. These identities
also hold on the completed measure spaces. All countably
many identities can be taken on a common conull domain.

Set $\cB=\sigma(t,z)$ and
\begin{equation}\label{mean}
       M_i=\E[X_i\mid\cB,(X_r)_{r\in\Q\setminus\{i\}}],
       \qquad M=M_0,\qquad
       \cA=\sigma(\cB,(M_r)_{r\in\Q}).
\end{equation}
One can use the equivalent probability $e^{-t}dt\,d\mu_t$
for the conditional expectations. The fields contain time,
so this leaves their conditional laws unchanged. From
\eqref{affine} we have
\begin{equation}\label{cov}
     M_i\circ S^j=M_{i+j},\qquad
     M_{di}\circ D_d=\la(d)M_i .
\end{equation}
In fact the exterior sites are relabeled bijectively, and
the restriction to the image slice is determined by the base.

Throughout $[h]=\{0,1,\ldots,h-1\}$ and averages over a
finite set are uniform unless weights are specified.
A dictionary of length $h$ is a finite set of words in
$[-1,1]^h$. Saying that an observation has its sliding words
in this dictionary means that for almost every $y$ the word
of its values at $S^i y$, $i\in[h]$, is in the dictionary.
For aligned words we require this only at starts specified
by one residue class of $z$ modulo $h$. All logarithms
without an indicated base are natural.

\subsection*{Recovering the prediction after omitting finitely many sites}

\begin{lemma}\label{omit}
For every finite $E\subset\Q$, each $M_i$ is measurable
with respect to $\cB$ and $(X_r)_{r\notin E}$. In particular,
conditional on $\cA$ the signs are independent with means $M_i$.
\end{lemma}
\begin{proof}
We use a simple fact about divisors. For integral $Q$ let
\[
      \mu=\sum_{Q\le d<2Q}1/d,\qquad
      w(z)=\sum_{Q\le d<2Q}\one_{d\mid z}.
\]
If $d$ is drawn with probabilities $1/(d\mu)$ and $z'$ is
independently Haar, then $dz'$ has density $w/\mu$.
Under this law $w$ tends to infinity in probability.
Indeed, put $u=\log\log Q$ and count the distinct primes
at most $Q^{1/4}$ dividing an argument. Under Haar measure
this count has mean $u+O(1)$ and variance $O(u)$ by
independence and the reciprocal prime sum. Under the
uniform law on the integers in $[Q,2Q)$ the same estimates
hold. Counting multiples of one or two distinct primes
has total rounding error $O(Q^{-1/2})$ in the second
moment and $O(Q^{-3/4})$ in the first. Thus the count
for $d$ is $(1+o(1))u$ in probability, also with the
harmonic prior by bounded density. The expected number
shared by $d$ and $z'$ is $O(\sum_p p^{-2}+u/Q)=O(1)$.
The count for $dz'$ is therefore at least $3u/2$ with
probability tending to one. The Haar probability of
this event is $o(1)$. Its probability under $w/\mu$
with $w\le K$ imposed is at most $K/\mu$ times the
Haar probability, for each fixed $K$. This proves the fact.

Fix $I=[a,b]\subset(0,\infty)$ and $\epsilon>0$. Choose
a bounded real function $f$ of the base and the signs at
a finite set $J\subset\Q\setminus\{0\}$ with $|f|\le1$ and
\[
       \int_{a/2\le t\le2b}|f-M|^2\,d\cM<\epsilon .
\]
Sample $d$ as above, and conditional on $d$ choose $y$
with law $\mu_{[Qa/d,\,2Qb/d]}$. Put $x=D_d y$. The law
of $x$ has density $w(z(x))/\mu$ against $\mu_{[Qa,2Qb]}$.
Given the entire $x$, the posterior for $d$ is uniform among
its $w(z(x))$ divisors in the indicated range, since the
factor $d$ in \eqref{affine} cancels $1/d$.
Draw $q$ independently given $x$ from that posterior. Then
\[
       \E|\la(q) f(D_q^{-1}x)-M(x)|^2\le
                               \epsilon/\log(2b/a)
\]
by exchangeability of $q,d$ and \eqref{cov}.

The predictor $\la(dq) f(D_q^{-1}D_d y)$ for $M(y)$
reads only the base and signs at $qs/d$, $s\in J$.
Set it to zero if any of those positions is in $E$.
The probability of a collision given $x,d$ is at most
$\min(1,|E||J|/w(z(x)))$, with mean $o(1)$.
Averaging the modified predictor over $q$ given $y,d$
uses coefficients determined by the base and $d$.
For each $d$ it gives a function $f_d$ measurable from
the base and signs outside $E$. Each divided interval
contains $I$ and has logarithmic length $\log(2b/a)$,
so Jensen gives
\[
           \E_d\int_{t\in I}|f_d-M|^2\,d\cM
                                  \le \epsilon+o(1).
\]
This proves the assertion for $M$. At rational $i$ clear
its denominator by $m$ and use
$M_i=\la(m)M\circ S^{mi}D_m$, taking the forbidden set
$m(E-i)$ for $M$.

Finally $\cA$ lies in the exterior field of every single
site. In a product of distinct signs tested against
a bounded $\cA$-measurable function we can thus replace one
sign at a time by its conditional mean in \eqref{mean}.
The resulting identities of moments give the claimed
conditional independence.
\end{proof}

\section{The reduction to two estimates}\label{sec:deduction}

We first isolate the two estimates that will be proved in
the remaining sections. Write $\cP=\{p\text{ prime}:P\le p<2P\}$,
$m_P=|\cP|$ and $\nu_P=\E_{p\in\cP}K_p$.
Here $P$ runs through powers of two.

\begin{proposition}[Recovery]\label{recovery}
In any ordinary law, along some $P\to\infty$ there are
real observations $C_P(y)$ with $|C_P|\le1$ whose
sliding words of length $P$ belong to a dictionary of
logarithmic size $o(m_P)$, such that
\begin{equation}\label{agrees}
      \E_{p\in\cP}\int_{1\le t\le5}
            |C_P(D_p x)-M(x)|^2\,d\cM(x)=o(1).
\end{equation}
The same observation is used at every prime of the band.
\end{proposition}

\begin{proposition}[Local estimate with a prime divisor]\label{marked}
Assume \eqref{local} at $s=s_0$. In any ordinary law, for
nilsequences of filtration degree at most $s_0-1$ and
any fixed complexity bound,
\begin{equation}\label{wavebound}
 \int_{2P\le t\le5P}
    \sup_{w}\left|\E_{v\in[P]} \nu_P(z+v) X_v w(v)\right|
                                 \,d\cM=o(1).
\end{equation}
Here $w$ ranges over polynomial nilsequences on $[P]$
of modulus at most one with that complexity bound.
\end{proposition}
Here and throughout, we use any fixed finite list of filtered
nilmanifolds with fixed Lipschitz bounds, allowing arbitrary
polynomial coefficients. The precise conventions appear in
Section~\ref{sec:weighted}.
We prove Proposition~\ref{recovery} in
Sections~\ref{sec:count}--\ref{sec:prefix} and
Proposition~\ref{marked} in Sections~\ref{sec:weighted}--\ref{sec:exit}.
For the rest of this section assume \eqref{local} at $s=s_0$ and
the two propositions.

\subsection*{Deleting a divisibility condition}

For each prime $p\in\cP$ and position $v\in[P]$ consider
an array entry $A(p,v)$ bounded in modulus by one. Suppose
the array is selected, possibly using the whole sample, from
a deterministic list with logarithmic size $o(m_P)$. The list
may be fixed separately at each time. For a Haar residue $z$,
\begin{equation}\label{erase}
       \E\max_A\left|\E_{p\in\cP}\E_{v\in[P]}
                        (K_p(z+v)-1) A(p,v)\right|=o(1).
\end{equation}
Indeed, for any fixed array the inner averages over $v$
are centered independent variables in $p$, of modulus
at most three because a prime hits at most one position.
Apply Hoeffding's inequality to real and imaginary parts,
then a union bound at each fixed positive tolerance.
The maximum is at most three. The same conclusion holds
for arrays approximable at each fixed precision in
supremum norm by such lists, since an error $\epsilon$
costs at most $3\epsilon$.

\begin{lemma}\label{Cuniform}
For $s=s_0$, along the sequence in
Proposition~\ref{recovery},
\[
  \int_{2P\le t\le5P}
     \left\|(C_P(S^v y))_{v\in[P]}\right\|_{U^s[P]}\,d\cM(y)=o(1).
\]
The interval norm is normalized using the uniform mean on
integer cubes contained in the interval.
\end{lemma}
\begin{proof}
On this upper time window, $1\le t/p\le5$ for all the
primes. Thus \eqref{affine}, \eqref{cov} and \eqref{agrees}
give
\[
 \int_{2P\le t\le5P}\E_{v\in[P]}\nu_P(z+v)
               |C_P(S^v y)+M_v(y)|^2\,d\cM(y)=o(1).
\]
Here stationarity inserts the average over $v$ and
$\la(p)=-1$ accounts for the sign. By Lemma~\ref{omit},
$\E[X_v\mid\cA]=M_v$. The weights and time are
$\cA$-measurable, so conditional Jensen for the supremum
of absolute linear functionals gives \eqref{wavebound}
with $M_v$ in place of $X_v$. One can take the supremum
over a countable dense set of words. Cauchy--Schwarz
and $\int\nu_P\,dz=1$ now give that bound with
$C_P(S^v y)$ in place of $X_v$.

For each possible word in the dictionary of
Proposition~\ref{recovery} choose one wave attaining the
unweighted supremum to within $1/P$. In \eqref{erase}
use the array obtained by multiplying the word by its
chosen wave at each position, identically for all $p$.
The resulting list has the same size bound. Comparing
the resulting weighted pairing with the weighted supremum
just estimated, we obtain
\[
 \int_{2P\le t\le5P}
   \sup_w\left|\E_{v\in[P]} C_P(S^v y)w(v)\right|d\cM(y)=o(1)
\]
for every fixed complexity. The interval inverse theorem
\cite{GTZ} at each fixed threshold, including the earlier cases
of orders two and three, proves the assertion.
\end{proof}

\subsection*{Products on a sampled progression}

We give the prime comparison in detail, keeping track of
the order of uniformity required. Fix distinct integers
$h_1=0,h_2,\ldots,h_k$ with $k\ge1$ and let $s\ge\max(2,k-1)$.
Let $|G_P|\le1$ satisfy the conclusion of
Lemma~\ref{Cuniform} at this $s$. For a fixed additive character
$\chi(z)=\exp(2\pi i a_0 z/d)$ modulo $d$, a unit class $b\bmod d$ and a fixed
continuous function $a$ of compact support in $(2,5/2)$,
we claim
\begin{equation}\label{prime}
 \int_{2P\le t\le5P}\E_{p\in\cP}\one_{p\equiv b\bmod d}\,
      a(t/p)\chi(z)\prod_{j=1}^k G_P(S^{p h_j}y)
                                      \,d\cM(y)=o(1).
\end{equation}
By stationarity, we can insert an average over the shifts
$S^v$, $v\in[P]$. This introduces $\chi(v)$ and replaces
each $ph_j$ by $v+ph_j$ in the argument of $G_P$. When
$k=1$ the $v$ average is just a linear twist of the word
in Lemma~\ref{Cuniform}. Its absolute value is bounded by
a constant times the norm there, so assume $k\ge2$.

Replace the prime mean by $P^{-1}\sum_{P\le p<2P}\Lambda(p)$,
where $\Lambda$ is the von Mangoldt function. The error is
$o(1)$ uniformly for bounded integrands by the prime number
theorem, the negligible higher prime powers and
$\log p/\log P=1+o(1)$ on primes.
For $w\ge2$ put
\[
       \Lambda_w(p)=\prod_{\ell<w,\ \ell\ {\rm prime}}
                    \frac{\one_{\ell\nmid p}}{1-1/\ell}.
\]
By \cite[Theorem 1.4]{TT}, for each fixed $k\ge2$,
\begin{equation}\label{tt}
 \lim_{w\to\infty}\limsup_{P\to\infty}
       \|\Lambda-\Lambda_w\|_{U^k([P,2P))}=0 .
\end{equation}
Indeed subtract the two prefix estimates after zero extension
to a common cyclic group of sufficiently large size comparable
to $P$. The norm of each interval indicator is bounded below
there, and supported cubes have the integer interpretation, so
the interval normalizations cost bounded factors.

Work at each fixed $y$ with the forms
\[
                    p,\qquad v+h_jp\quad(1\le j\le k).
\]
Embed in a prime field of size $q$ between $AP$ and $2AP$,
where $A$ is a sufficiently large constant depending on the
shifts. Use centered integer representatives. Put the prime
and start cutoffs on $p$ and $v$ respectively, with $\chi(v)$
on the latter. Restrict each other function to its range of
possible arguments. There is no wraparound on the indicated
support and normalizing the two variables now costs a bounded
factor.

For any $l\ge2$ pairwise nonproportional linear forms
over the field, an average of this type is bounded by the
$U^{l-1}$ norm of the function at any one distinguished
form when all the others have modulus at most one.
Indeed for each other form choose a vector annihilated by
it along which the distinguished form has increment one.
Average over translations by a field multiple of this
vector. Taking Cauchy--Schwarz in the original variables
eliminates the invariant factor and produces a difference
in the new step. Repeat, retaining all previous step variables
in Cauchy--Schwarz. The resulting distinguished cube has
independent uniform increments. No supremum bound on the
distinguished function is used. We also use that the Gowers
norms on the group are nondecreasing in their order, starting
with $U^1$ equal to the absolute mean. This follows by
Cauchy--Schwarz in the cube formula.

First distinguish $p$ to replace $\Lambda$ by $\Lambda_w$.
At each fixed precision we may approximate $a(t/p)$ on
$[P,2P)$ by a bounded linear combination of phases
$e(\alpha p)$, where $e(x)=\exp(2\pi i x)$. This follows
from uniform trigonometric approximation on $[1,2]$ of the
compact family $u\mapsto a(\tau/u)$, $2\le\tau\le5$, using
a period greater than one. The total error is bounded by
a constant times the precision since $\Lambda$ and, for
fixed $w$, $\Lambda_w$ have mean $1+o(1)$ there.
Expand the residue indicator by finite Fourier expansion.
Even if $\alpha$ is not a field frequency, multiplying by
$e(\alpha p)$ preserves the interval norm, since the
supported cubes lift to integer cubes and $k\ge2$.
The replacement thus costs $o(1)$ in the successive limits
$P\to\infty$, $w\to\infty$, by \eqref{tt} followed by
letting the precision tend to zero.

For fixed $w$ the remaining factor of $p$ is
\[
 \one_{P\le p<2P}\Lambda_w(p)\one_{p\equiv b\bmod d}\,a(t/p).
\]
In normalized $L^1$ on the field it can be approximated
at any fixed precision by a bounded linear combination of
\emph{field} characters, uniformly in $t,q,P$ for large $P$.
Indeed expand the periodic part into ordinary phases
$e(\beta p)$, and replace the two endpoints of the cutoff
by linear ramps of width $\epsilon P$, at cost $O_w(\epsilon+1/P)$.
For each phase take the nearest integer $r$ to $q\beta$
and extract $e(rp/q)$. The remaining factor, as a function
of $p/q$, belongs to an equicontinuous bounded family on
the circle, since $|q\beta-r|\le1/2$ and the support stays
inside $(-1/2,1/2)$. Uniform trigonometric approximation
gives the claim.

Every field character of $p$ is a product of characters of
$v+h_2p$ and $v$, since $h_2$ is invertible in the field.
Absorb these phases in those two functions. There remain
$k$ forms. Distinguish $v$ and bound the resulting norm
by $U^s$ since $s\ge k-1$. All linear twists of the start
word disappear from its $s$-cubes. The bound is therefore
at most the interval norm of the word in Lemma~\ref{Cuniform}.
This also proves the estimate used for $k=1$ by bounding
the absolute mean by $U^s$. Integrating first and sending
$P\to\infty$ at fixed $w$ proves \eqref{prime} upon taking
the indicated limits.

\subsection*{From the estimates to ordinary cutoffs}

Fix $1\le k\le s_0+1$, $J=[2,5/2]$, a bounded measurable
$a(t)$ of modulus at most one and an additive character $\chi$ modulo
$d$. We show
\begin{equation}\label{zero}
        \int_{t\in J}a(t)\chi(z)\prod_{j=1}^k X_{h_j}\,d\cM=0 .
\end{equation}
By density in $L^1(J,dt/t)$ it suffices to consider continuous
$a$ of compact support in the interior of $J$. A common
translation of the sites changes the character
by a constant phase, so we may keep $h_1=0$.
First replace all the signs by $M_{h_j}$ by Lemma~\ref{omit}.
By stationarity and \eqref{agrees}, with cost $o(1)$
we may use $C_P(D_p S^{h_j}x)$ in place of each $M_{h_j}$,
averaging over the \emph{same} $p$ in every factor.
This follows by telescoping, the letter bounds and
Cauchy--Schwarz. In upper variables the result is
\begin{equation}\label{markedprod}
 \int_{2P\le t\le5P}\E_{p\in\cP} K_p(z)
     \one_{t/p\in J}a(t/p)\chi(p^{-1}z)
                 \prod_j C_P(S^{p h_j}y)\,d\cM(y).
\end{equation}
For large $P$ the inverse of $p$ is taken modulo $d$.

We can replace $K_p$ by one in \eqref{markedprod} at
cost $o(1)$. Insert a simultaneous shift $S^v$, $v\in[P]$,
using stationarity for both expressions. At each fixed
time the remaining coefficient array is specified by
$z\bmod d$ and the word of $C_P$ on an interval of
length $O_{h_1,\ldots,h_k}(P)$ containing all $v+p h_j$.
A bounded number of sliding words suffices. The list
therefore has logarithmic size $o(m_P)$ and \eqref{erase}
applies, including the shifted residue in the character.
This step permits the observation to depend on all
upper prime residues.

In the resulting expression split the primes into
unit classes modulo $d$. On each class
$\chi(p^{-1}\,\cdot)$ is a fixed character.
Lemma~\ref{Cuniform} and \eqref{prime}, with $s=s_0$, now give
\eqref{zero} by sending $P\to\infty$. There is no dependence
on $P$ on the left side of \eqref{zero}.

The same identity holds on any compact time interval
in $(0,\infty)$. Indeed if the original law is obtained
along $N_l$, the law with time replaced by $t/c$ is
obtained along $cN_l$ and hence is also an ordinary law.
Use \eqref{zero} there and cover the compact interval
by finitely many multiples of $J$, restricting the time
tests to a disjoint partition. Finite Fourier expansion
allows an arbitrary periodic multiplier.

\begin{proof}[Proof of (ii) $\Rightarrow$ (iii) of Theorem~\ref{criterion} given the two propositions]
For any $k\le s_0+1$ distinct rational sites $r_j$ clear denominators by
a single positive integer $D$. Under $D_D$ their signs
become $\la(D)$ times the corresponding integer-site
signs at $D r_j$. An integral with a periodic factor
$c(z)$ is thus an integer-site integral with multiplier
\[
          \la(D)^k D\one_{D\mid z}\,c(z/D)
\]
and rescaled time test. This multiplier is periodic, so
the integral vanishes. For $k\le s_0+1$ this holds for every
nonempty subset of the $k$ sites. Consequently these $k$
rational signs are jointly independent fair signs even
after conditioning on time and all residues. This follows
first for finite residue quotients and then by approximation
for all residues.

For the fixed affine forms take $r_j=b_j/a_j$.
At positive arguments
$\la(a_j n+b_j)=\la(a_j)\la_{\Q}(n+r_j)$, and the
$r_j$ are distinct. For any $0<\xi<1$, multiply the
limiting integral on $[\xi,1]$ by the time test $t$.
It equals the subsequential limit of the arithmetic sum
on $\xi N_l\le n\le N_l$ divided by $N_l$, up to the
fixed signs $\la(a_j)$. It is zero. Every sequence of
cutoffs admits such a subsequence and the discarded
part costs at most $\xi\|c\|_\infty+o(1)$. Letting
$\xi\downarrow0$ proves \eqref{ordinary}.

Finally $\mu(n)=\lambda(n)\mu(n)^2$ for the M\"obius
function $\mu$. Each squarefree indicator on a fixed
form $an+b$ can be replaced by the periodic product
over primes $p\le w$ forbidding $p^2\mid an+b$.
For $w>a$, the number of omitted exceptions up to $x$
is
\[
       \ll_{a,b}\sum_{w<p\ll_{a,b}\sqrt x}(x/p^2+1)
                    \ll_{a,b} x/w+\sqrt x .
\]
Apply the periodic version with $w$ fixed and send
$w\to\infty$. This proves all the assertions.
\end{proof}

\subsection*{How the two propositions fit together}

Consider the three shifts $0,1,2$. After predicting each
sign, dilating, and deleting the factor $K_p$, the three
positions in a common upper word are
\[
                              v,\quad v+p,\quad v+2p .
\]
At this stage $p$ is still prime. In the replacement of
the prime weight the system has \emph{four} forms, including
$p$. Thus the estimate needed for the primes is of order
three. After the replacement, a character of $p$ can be
written as a character of $v+p$ times a character of $v$.
The three remaining forms require only order two on the
upper word. This accounts for the different roles of the
prime estimate and the local Liouville estimate. The same
count of forms applies for arbitrary fixed $k\ge3$.

There are two distinct uses of the short list in
Proposition~\ref{recovery}. First, in the proof of
Lemma~\ref{Cuniform}, one wave is selected \emph{for each
possible word} before applying \eqref{erase}. This passes from
the weighted bound of Proposition~\ref{marked} to an ordinary
norm bound on the word. Second, in \eqref{markedprod}, the
same realized word has to specify the products for \emph{all}
the candidate primes. A separate observation for each prime
would lose this second property. This is the reason for
the last comparison between prime rows in
Section~\ref{sec:late}.

In Part I the initial, intermediate and final word counts
are given in Theorem~\ref{C:start}, Corollary~\ref{A:ready}
and Section~\ref{sec:prefix}, respectively. Part II can be
read independently after Section~\ref{sec:laws} and the
statement of Proposition~\ref{marked}.

\clearpage
\part{Recovery from a prime progression}
\label{part:recover}

\section{The first saving in the number of words}\label{sec:count}

We start with a fixed approximation of $M$ using finitely
many exterior signs. At a position known to have a
suitable divisor there can be many ways to select that
divisor. Each choice gives a different list of signs
that can be used to approximate the same value. This
allows us to retain just a small proportion of the
signs. We quantify the gain relative to the number of
positions that carry the weight.
\begin{theorem}\label{C:start}
Fix an ordinary law, $I=[a,b]$ with $0<a<b$ and $\epsilon>0$. For large integers
$Q$ set $H=Q^2$, $L=\log Q$, $u=\log L$ and $[H]=\{0,\dots,H-1\}$.
There are constants $c>0$, finite sets of integers
$\cD\subset[Q,2Q)$, weights $W(z)$ and numbers $B$ with
\begin{gather}
  0\le W(z)\le G(z)=\frac1\mu\sum_{d\in\cD}\one_{d\mid z},
      \qquad \mu=\sum_{d\in\cD}1/d,\qquad
      \int(G-W)\,dz=o(1), \label{C:mass}\\
  W\le B,\qquad 1\le B=\exp(O(L^{1/5}u)),\qquad
  \frac1H\sum_{i\in[H]}W(z+i)\le 1+2Q/H. \label{C:cap}
\end{gather}
There is a dictionary $\cW\subset[-1,1]^H$ with
\begin{equation}\label{C:budget}
              \log(2|\cW|)\le H B^{-1}\exp(-c u^2)
\end{equation}
and a measurable choice $a(y)\in\cW$ satisfying
\begin{equation}\label{C:accurate}
    \int\E_{i\in[H]}W(z+i)|M_i-a_i(y)|^2\,d\mu_{QI}(y)
                  \le\epsilon .
\end{equation}
The weight $W$ depends only on divisibility tests with
moduli $\le2Q$. In particular $W(b'z)=W(z)$ for any integer
$b'$ coprime to all these primes.
\end{theorem}
Here $dz$ is Haar probability.

\subsection{The divisor family}

Take a fixed finite nonempty set $\cJ\subset\Q\setminus\{0\}$
of size $k$, and an integer $D$ clearing its denominators.
These will be chosen from a finite approximation at the end.
Let
\[
 \cS=\{p\text{ prime}: e^{L^{1/5}}<p\le e^{L^{2/5}}\},\quad
 A=\sum_{p\in\cS}1/p=u/5+o(1),\quad m=\lfloor L^{1/5}\rfloor .
\]
Take $d=Dq=Dhr$ with $h$ a product of exactly $m$
distinct primes in $\cS$ and $r$ a prime chosen so that
$Q\le Dhr<2Q$. Thus $h\le\exp(L^{3/5})$ and $r$ is unique
as the largest prime factor for all large $Q$.
Define $\cD$ to be the set of these $d$. By the prime
number theorem the sum of $1/r$ for each $h$ is comparable
to $1/L$ uniformly. Sampling $m$ independent primes with
probabilities $1/(pA)$, the probability of repetition is at
most $m^2/(A e^{L^{1/5}})=o(1)$. Hence
\begin{equation}\label{C:mu}
             \mu\asymp \frac{A^m}{DLm!},
         \qquad \log(1/\mu)=O_D(L^{1/5}u).
\end{equation}
Put $w(z)=\sum_{d\in\cD}\one_{d\mid z}$ and
$w^+(z)=\sum_{d\in\cD}\one_{(d/D)\mid z}$. We have
$w\le w^+$ and $\int w^+(z)\,dz=D\mu$.
With $b_0=1/25$ take a small fixed $\gamma>0$ to be specified
in terms of $k$, and put
\[
 U=e^{(b_0-\gamma)u^2},\qquad V=e^{(b_0+\gamma)u^2},
 \qquad W(z)=G(z)\one_{U\le w(z)\le V},\qquad B=V/\mu .
\]
The cap in \eqref{C:cap} follows from \eqref{C:mu}. Counting each
divisor separately on a translated interval of length $n$ gives
\begin{equation}\label{C:count}
   \sum_{i<n} w(z+i)\le(n+2Q)\mu,\qquad
   \sum_{i<n} w^+(z+i)\le (Dn+2Q)\mu ,
\end{equation}
where the indices start at zero.

\begin{lemma}\label{C:choices}
Choose $d\in\cD$ with probabilities $1/(d\mu)$ and set
$y_0=d z'$ for an independent Haar residue $z'$. With probability
$1-o(1)$,
\[
 U\le w(y_0)\le V,\qquad
            w^+(y_0+d s)\ge U\quad(s\in\cJ).
\]
\end{lemma}
\begin{proof}
For $z\in\Zh$ let $N(z)$ count the primes in $\cS$ dividing it.
For the sampled $y_0$, each $y_0+ds$ equals $q(Dz'+Ds)$,
where $q=d/D$. The $m$ primes of $h$ are present and all
other tests in $\cS$ are independent with probabilities $1/p$
at each fixed $s$, also for $s=0$. Their mean sum is
$u/5+o(1)$ and their variance sum is $O(u)$.
In particular with high probability, simultaneously,
\[
              |N(y_0+ds)-m-u/5|\le u^{3/4}.
\]
On the event here for $s=0$, each counted divisor in $w(y_0)$
uses one of $\binom{N(y_0)}m$ subsets and a prime at least
$Q^{1/2}$. The number of prime divisors between $Q^{1/2}$
and $2Q$ is bounded in expectation under the sampled law,
since one is included in $q$ and the remaining reciprocal
sum is bounded. Thus we may take that number at most $u$
at cost $o(1)$. Using $\log m=u/5+o(1)$,
\[
 \log \binom{m+j}m=j\log m-\log(j!)+O(j^2/m)
                   =(b_0+o(1))u^2
        \quad (j=u/5+O(u^{3/4})).
\]
This proves the upper bound.

For the lower bound put $j=\lfloor u/5-u^{3/4}\rfloor$.
Haar probability satisfies
\begin{equation}\label{C:rare}
 \frac1\mu\Pr(N\ge m+j)
       \le\frac1\mu\frac{A^{m+j}}{(m+j)!}
       \le\exp((-b_0+o(1))u^2).
\end{equation}
Indeed use the factorial moment of order $m+j$, then
\eqref{C:mu} and $A^j m!/(m+j)!\le(A/m)^j$.
The law of $y_0$ has density $w/\mu$. Each $y_0+d s$ has
density at most $w^+/\mu$, by summing the densities on
$z\equiv d s\bmod d$. Thus the probability on the event
in \eqref{C:rare} of a count below $U$, using $w$ at the
center or $w^+$ elsewhere, is at most
$\exp((-\gamma+o(1))u^2)$. This proves the lemma.
\end{proof}
In particular the lost mass in \eqref{C:mass} is $o(1)$.

\subsection{Sampling a fixed prediction}

Fix a real function $f$ taking values in $[-1,1]$,
depending on time, a residue modulo a fixed positive
integer $a_0$, and the signs at $\cJ$. We require only a finite interval partition of time in
$f$. For $i\in[H]$ and $d\mid z+i$ put
\[
          f_{i,d}(y)=\la(d) f(D_d^{-1}S^i y).
\]
Only $d\in\cD$ are used here and below. In terms of the data at
$y$ this uses the time $t/d$, the residue $(z+i)/d\bmod a_0$
and the signs $\la(d) X_{i+ds}(y)$.
On the support of $W(z+i)$ define the average
\[
 F_i^*(y)=\frac1{w(z+i)}\sum_{d\mid z+i} f_{i,d}(y).
\]
Let $F_i^\circ$ be the same expression with a summand omitted
if $w^+(z+i+d s)<U$ for any $s\in\cJ$, retaining the same
denominator. Set both expressions to zero off this support.

\begin{proposition}\label{C:code}
For a suitable $\gamma>0$ and $c>0$ depending only on $k$,
there is a deterministic dictionary as in \eqref{C:budget}
and a choice of word satisfying
\[
             \sup_y \E_{i\in[H]} W(z+i)
                |a_i(y)-F_i^\circ(y)|^2\le e^{-c u^2}
\]
on the full measure domain of the observations.
\end{proposition}
\begin{proof}
Take $\tau=b_0/(4k)$, $\gamma=\tau/8$ and sample
the integer sites $j$ with $w^+(z+j)\ge U$ independently
at probability $\theta=e^{-\tau u^2}$. Use a fixed interval
containing every $i+d s$ in question. It has length
$H+O_\cJ(Q)$, so by \eqref{C:count} the number of eligible
sites is at most $C_D H\mu/U$ for all sufficiently large $Q$.

For every summand retained in $F_i^\circ$ use its value if
all $k$ queried sites were sampled, multiplying it by
$\theta^{-k}$. Otherwise use zero. The random estimate before
clipping has mean $F_i^\circ$. If two sets of queries at the
same center intersect, then $d s=d' s'$ for two members of
$\cJ$. Each term thus meets at most $k^2$ terms, counting
itself, and the other pairs are independent in this random
mask. Each covariance in absolute value is at most
$\theta^{-k}$ by Cauchy--Schwarz. The variance at $i$ is bounded by
\[
           \frac{k^2}{w(z+i)\theta^k}\le\frac{k^2}{U\theta^k}
\]
on the support. Clip the estimates to $[-1,1]$, which
does not increase squared errors. By \eqref{C:cap} the expected
weighted error is at most $2 k^2/(U\theta^k)$, and the expected
number sampled is at most $C_D H\mu\theta/U$. By Markov's
inequality there is a choice with both quantities at most
four times their bounds.

We count the possible outputs with this size restriction.
The table of eligible sites and divisors, including the
quotient residue tests, is determined by
$z\bmod a_0\,\operatorname{lcm}(1,\ldots,2Q)$.
The time tests require only the cell in a partition with
$O_f(Q)$ endpoints. The logarithmic cost of these two
items is $O_f(Q\log Q)$. The set of sampled indices and
their signs cost at most
\[
          O_{D}\big( (1+H\mu\theta/U)\log H\big)
\]
by listing the indices. These data determine a word. Dividing
the sum of these costs by $H/B$ gives at most
\[
          Q^{-1+o(1)}
             +O_f\big(e^{-(\tau-2\gamma)u^2+u}\big).
\]
Since $b_0-\gamma-k\tau>0$, both bounds in the proposition
hold for instance with $c=\tau/4$. The choice of a successful
mask can be made by finite enumeration.
\end{proof}

\subsection{The approximation error}

\begin{proof}[Proof of Theorem~\ref{C:start}]
Choose the fixed function $f$ so that
\begin{equation}\label{C:true}
       \frac1{\log(b/a)}\int_{a/2\le t\le b}
                         |f-M_0|^2\,d\cM<\epsilon/10 .
\end{equation}
This is possible by approximation on the base and finitely
many exterior signs, since their full field defines $M_0$.
We may include a dummy query. The choice fixes $D,k$
and the constants in Proposition~\ref{C:code}.
By Jensen, stationarity and the dilation identity,
\begin{align*}
 \int \E_i W(z+i)|F_i^*-M_i|^2\,d\mu_{QI}
 &\le\sum_{d\in\cD}\frac1{d\mu}
      \int |f-M_0|^2\,d\mu_{(Q/d)I}
     <\epsilon/10 .
\end{align*}
Indeed the low time intervals lie inside $[a/2,b]$.
The same sum, with the conditional proportion of discarded
divisors in place of the squared error, is $o(1)$ by
Lemma~\ref{C:choices}. This bounds the weighted squared
distance of $F^\circ$ from $F^*$. The proposition and
the triangle inequality prove \eqref{C:accurate}.
\end{proof}

\section{Reducing the number of descriptions in one step}
\label{sec:entropy}

The following lemma lets us retain a small fraction of
the descriptions. Its error bound has coefficient one
on the error already present. This matters because we
will apply it many times.

Let $v$ range over a finite set of positions and $d$
over a finite set of rows. A random sample supplies public
data $B$ with finite range, determining nonnegative weights
$\pi(v,d)$ with $\E\sum_{v,d}\pi(v,d)\le1$. Put
\[
 m_v=\sum_d\pi(v,d),\quad q_d(v)=\pi(v,d)/m_v,\quad
 \mu_d=\max_{d'\ne d}\sum_v\pi(v,d)q_{d'}(v)
\]
using zero for a vanishing denominator or an empty maximum.
Assume $q_d(v)\le\beta$. Each row supplies a message $A_d$
with at most $\exp(c_d)$ possibilities for each fixed $B$,
where $c_d\ge0$ is deterministic. From $B,A_d$ one reads
$a_d(v)\in[-1,1]$. The target $Y_v\in[-1,1]$ is arbitrary.
No independence is assumed. For $0<\theta<1$ set
\[
       J=\theta^{-1}\E\sum_d \mu_d c_d,\qquad
       e^2=\E\sum_{v,d}\pi(v,d)|Y_v-a_d(v)|^2 .
\]

\begin{lemma}\label{entropy}
There is a deterministic subset $\Gamma$ of rows with
$\sum_{d\in\Gamma}c_d\le\theta\sum_d c_d$ such that
from $B$ and the retained messages one can compute
a word $C(v)\in[-1,1]$ satisfying
\begin{equation}\label{newerr}
    \left(\E\sum_v m_v|Y_v-C(v)|^2\right)^{1/2}
                 \le e+2\sqrt{\beta}+(8J)^{1/4}.
\end{equation}
\end{lemma}

\begin{proof}
For a subset $G$ use $\cG_G=\sigma(B,(A_d)_{d\in G})$.
Write $\mathsf H_b$ and $\mathsf I_b$ for entropy in nats
and mutual information under the law conditional on $B=b$.
Put
\[
     \Phi(G)=\E_b\sum_d\mu_d(b)\mathsf H_b(A_d\mid\cG_G),
            \qquad K=\sum_d c_d .
\]
If $\Phi(\varnothing)>0$, set
$\alpha=\Phi(\varnothing)/(\theta K)$ and minimize
$\Phi(G)+\alpha\sum_{d\in G}c_d$ over the finitely many
subsets. Comparison of a minimizer $\Gamma$ with the empty
set gives its cost bound. Comparison with
$\Gamma\cup\{d'\}$ gives, after summing,
\begin{align}
 \E_b\sum_{d,d'}\mu_d(b)
            \mathsf I_b(A_d;A_{d'}\mid\cG_\Gamma)
 &=\sum_{d'}\big(\Phi(\Gamma)-\Phi(\Gamma\cup\{d'\})\big)
      \le\alpha K\le J .\label{drops}
\end{align}
If $\Phi(\varnothing)=0$ take $\Gamma=\varnothing$.
Then the left side is zero by monotonicity.

Use $P_G$ for conditional expectation on $\cG_G$.
Set $\bar a(v)=\sum_d q_d(v)a_d(v)$,
$C=P_\Gamma\bar a$ and $z_d(v)=a_d(v)-P_\Gamma a_d(v)$.
Expand $\E\sum_v m_v|\bar a(v)-C(v)|^2$ using
$\bar a-C=\sum_d q_d z_d$. The diagonal costs at most
$4\beta$ since $|z_d|\le2$. In an off-diagonal pairing
with $z_{d'}(v)$ we can replace $z_d(v)$ by
\[
     (P_{\Gamma\cup\{d'\}}-P_\Gamma)a_d(v).
\]
Indeed the other factor and the weights are measurable
on the enlarged field. At fixed $B=b$ the expected
square of the replacement is at most
$2\mathsf I_b(A_d;A_{d'}\mid\cG_\Gamma)$ by Pinsker's
inequality applied to the two conditional message laws.
This bound does not depend on $v$. Summing it against
$\pi(v,d)q_{d'}(v)$ over $v$ costs at most $\mu_d(b)$
times that bound. Thus the sum of these squared terms
is at most $2J$ by \eqref{drops}. The corresponding
sum for $z_{d'}(v)$ is at most four. Cauchy--Schwarz gives
\[
        \E\sum_v m_v|\bar a(v)-C(v)|^2
                       \le4\beta+2\sqrt{2J}.
\]
Since $\E\sum_v m_v|Y_v-\bar a(v)|^2\le e^2$ by
Jensen, the triangle inequality proves \eqref{newerr}.
\end{proof}

\section{Iteration on pairs of prime divisors}\label{sec:ascend}

For the construction we write $F=M$, $F_i=M_i$ at
integer indices. We use a prefix of the construction
to improve the precision available for removing the
remaining divisibility conditions. All lengths and
prime ranges here are taken \emph{inside one fixed ordinary
law}. There is no uniformity assertion for the original
cutoff at the enormous moduli used below.

Take $Q\to\infty$ through integers, $u=\log\log Q$,
$H_0=Q^2$, $T_0=Q$, $I_0=[1/100,1000]$. Define
\begin{equation}\label{A:rates}
     g_j=u^{19/10}(13/10)^j,\qquad \rho_j=e^{-g_j}.
\end{equation}
By Theorem~\ref{C:start}, along a sequence of $Q$ there are an
initial weight $W_0$, a random positive integer $d_0\in[Q,2Q)$
with a specified prior, and a cap $B_0$ satisfying
\begin{equation}\label{A:W0}
 0\le W_0\le\min(B_0,\E_{d_0}K_{d_0}),\quad
 \int W_0\,dz=1-o(1),\quad 1\le B_0\le\exp(e^{u/4}).
\end{equation}
The weight is determined by divisibilities by integers
at most $2Q$. There is a dictionary $\cW_0$ on $[H_0]$
and a measurable word $a^{(0)}(y)$ in it with
\begin{equation}\label{A:initial}
  \log(2|\cW_0|)\le H_0\rho_0/B_0,\qquad
  \int\E_{i\in[H_0]}W_0(z+i)|F_i-a^{(0)}_i|^2\,
                              d\mu_{T_0 I_0}=o(1).
\end{equation}
Indeed, first prescribe error $1/l$ in that theorem and obtain
$c_l>0$. Choose $Q=Q_l$ so large that $c_l u^2\ge g_0$,
the cap holds and the lost mass is at most $1/l$.
Thus no effective rate for approximating a conditional
expectation is required.

\subsection{Prime choices and weights}

Use
\[
 m=\lceil100u\rceil,\qquad h=\lceil100\log u\rceil,\qquad
 k=\lceil5\log u\rceil,\qquad n=mk,\qquad \Delta=n^{-2}.
\]
There are $m$ stages with $k$ slots each. Slots $1$ to $hk$
constitute the prefix. All later slots constitute the suffix.
For $1\le i\le n$ put
\[
 v_i=\begin{cases}(\log u)^{10}&i\le hk,\\ n^6&i>hk.\end{cases}
\]
Construct disjoint collections of prime intervals by starting
$X_0^*=2H_0$ and taking
\[
    A_i=(X_{i-1}^*)^4,\qquad
    Z_i=A_i^{\exp(2v_i)},\qquad X_i^*=X_{i-1}^* Z_i .
\]
Use consecutive full bins $J=[x_J,e^\Delta x_J)$ of primes
in $[A_i,Z_i]$. For large $Q$ the counts $m_J=|J|$ satisfy
uniformly
\[
            m_J\asymp \frac{x_J}{n^2\log x_J}.
\]
This follows from the prime number theorem with error
$O(x/\log^2 x)$ since $\log x_J\gg\log Q\gg n^2$.
By the reciprocal prime sum, the sum of $m_J/x_J$ exceeds
$v_i$ and each summand is $o(1)$. Take an initial segment
$\cJ_i$ with
\[
             V_i=\sum_{J\in\cJ_i}m_J/x_J\in[v_i,v_i+1].
\]
Draw $J_i$ independently with probability $m_J/(x_J V_i)$,
write $x_i=x_{J_i}$, and given the bins choose independent
uniform primes $r_i\in J_i$. All choices of ranges are
deterministic, including those of the suffix.

For a selected bin and a prime $r$ in it put
\begin{align}
 U_{J,r}(z)&=\frac1{m_J-1}\sum_{\substack{s\in J\\s\ne r}}
      K_s(z)\prod_{\ell\in J\setminus\{r,s\}}
                      \frac{\one_{\ell\nmid z}}{1-1/\ell},
                       \label{A:extra}\\
             L_J(z)&=\E_{r\in J}K_r(z)U_{J,r}(z).\nonumber
\end{align}
Both have Haar integral one by independence. $U_{J,r}$ uses
no data at $r$. For $L_J$ to be positive, exactly two distinct
primes in $J$ must divide $z$. Either can be $r$, and the
two terms have exactly the same weight. Prime powers give
no exception. For a sufficiently large absolute $C$ put
$R_i=C n^2\log X_i^*$. Then
\begin{equation}\label{A:cap}
       0\le U_{J_i,r_i}\le R_i,\qquad 0\le L_{J_i}\le R_i^2 .
\end{equation}
In fact the product in \eqref{A:extra} is bounded by
$\exp(O(\Delta/\log A_i))$, and at most one summand is
nonzero for fixed $r$.

\begin{lemma}\label{A:av}
For any set $E$ of slots, the product of the $U_{J_i,r_i}$
over $E$, averaged over the bins and their primes, has Haar
mean one and is at distance
\[
              O\left(\left(\sum_{i\in E}v_i^{-1}\right)^{1/2}\right)
\]
from the constant one in $L^2(dz)$. This also holds if
any of its factors are replaced by $K_{r_i}$.
\end{lemma}
\begin{proof}
The marginal prime $r$ in slot $i$ has atoms at most
$2/(r V_i)$. Since $\int K_r K_{r'}\,dz=\gcd(r,r')$,
the squared norm of its averaged $K_r$ is at most
$1+2/V_i$. Dropping the exclusions in \eqref{A:extra}
costs a factor $\exp(O(\Delta/\log A_i))$ and gives
the same marginal law for $s$. Thus either squared norm
is $1+O(1/v_i)$. Multiply over disjoint prime sets, using
$\sum_{i\le n}1/v_i=o(1)$, and subtract one.
\end{proof}

\subsection{The dictionaries}

Let $E_j$ denote the slots $(j-1)k+1,\ldots,jk$.
For the bins up to stage $j$ define
\begin{align}
  X(j)&=\prod_{i\in E_j}x_i,\qquad
  H_j=\lfloor X(j)H_{j-1}\rfloor,\qquad
  T_j=X(j)T_{j-1},\qquad I_j=[e^{jk\Delta}/100,1000],\nonumber\\
  W_j&=W_0\prod_{i\le jk} L_{J_i},\qquad
  B_j=B_0\prod_{i\le jk}R_i^2,\qquad R(j)=\prod_{i\in E_j}R_i .
                                                   \label{A:layers}
\end{align}
Thus $W_j\le B_j$, with integral $\int W_0\le1$.
It is invariant under multiplication by any integer
supported on future slots. We have, uniformly over all bins,
\begin{align}
 \log\log X_{hk}^*&\le u+O((\log u)^{12}),&
 \log\log X_n^*&=O(n^7),\label{A:sizes}\\
 \log B_m&\le e^{u/4}+O(n^8),&
 \max_{1\le j\le m}\frac{\log R(j)}{g_{j-1}}&=o(1).
                                                   \label{A:room}
\end{align}
Indeed each slot adds $2v_i+O(1)$ to the double logarithm.
The first $hk$ factors $R_i$ have logarithms $O(u)$,
hence cost $O(ku)$ per stage. Beyond that point even the
sum $O(n^8)$ of all logarithms is $o(g_h)$ since
$100\log(13/10)>26$. Also
\begin{equation}\label{A:lengths}
       2^{j}\log H_0\le\log H_j\le\log X_{jk}^*,\qquad
       H_j=(1+o(1))H_0\prod_{i\le jk}x_i .
\end{equation}
The lower bound follows from the first bin size in each
stage and holds despite rounding. Each rounding costs at
most a relative $1/H_0$, so the relative error in the
product is $o(1)$.

\begin{theorem}\label{A:dict}
For every $0\le j\le m$, for each tuple of the bins through
stage $j$ there is a dictionary $\cW_j$ on $[H_j]$
and a measurable choice $a^{(j)}$ with
\begin{equation}\label{A:budget}
            \log(2|\cW_j|)\le H_j\rho_j/B_j .
\end{equation}
Writing $\E_{\rm bins}$ for the stated independent choices,
the errors satisfy
\begin{equation}\label{A:err}
    \max_{0\le j\le m} e_j^2=o(1),\quad
    e_j^2=\E_{\rm bins}\int
       \E_{v\in[H_j]} W_j(z+v)|F_v-a^{(j)}_v|^2\,
                                           d\mu_{T_jI_j}.
\end{equation}
In particular choices at each stage are common to all
continuations of its bin tuple.
\end{theorem}

\begin{proof}
Start from \eqref{A:initial}. Fix a stage $j\ge1$ and the
bins through this stage. Abbreviate $H=H_{j-1}$ and
$N=H_j$. Take $y$ with law $\mu_{T_j I_j}$, residue
$\zeta$, and target $Y_v=F_v(y)$ for $v\in[N]$.
For each choice of the $k$ primes in $E_j$, put
\[
          d=\prod_{i\in E_j} r_i,\qquad
          U_d=\prod_{i\in E_j} U_{J_i,r_i},\qquad
          \eta_d=\prod_{i\in E_j}m_{J_i}^{-1}.
\]
By unique factorization these steps are all distinct. Use
one row per step and the step itself as its label. Give the
incidence $(v,d)$ mass
\begin{equation}\label{A:incidence}
    \pi(v,d)=\frac{\eta_d}{N}\,
       W_{j-1}(\zeta+v)\,K_d(\zeta+v)\,U_d(\zeta+v).
\end{equation}
Make public the residue modulo $\operatorname{lcm}(1,\ldots,2Q)$
and the residues at all primes in all selected bins through
this stage. This determines the array. The total mass at
$v$ is $W_j(\zeta+v)/N$. On its positive support the label
distribution is exactly uniform on $2^k$ possibilities by
the equal weights following \eqref{A:extra}. In particular
its largest atom is $\beta=2^{-k}$.

\paragraph{The words along a row.}
Put $b_d=[-\zeta]_d\in[d]$ and $y_d=D_d^{-1}S^{b_d}y$.
Every hit of $d$ is of the form $v=b_d+di$ with $i\in[H]$,
since $N\le dH$. Use the message $a^{(j-1)}(y_d)$,
reading $\la(d)$ times its $i$th entry there. Denote this
reading by $a_d(v)$. Conditional on $b_d$ the law of $y_d$
is $\mu_{(T_j/d)I_j}$. Indeed $S^{b_d}$ transports the
given residue class onto the slice $d\mid\zeta$, and
the dilation identity supplies the normalized divided law.
Also
\begin{equation}\label{A:window}
  (T_j/d)I_j\subset T_{j-1}I_{j-1},\qquad
  1\le dH/N\le1+O(k\Delta+1/H_0).
\end{equation}
For the inclusion, use $1\le d/X(j)\le e^{k\Delta}$.
Let $\ell_j$ be the logarithmic length of $I_j$.
Then $\ell_{j-1}/\ell_j=1+O(k\Delta)$.

Write $e_{\mathrm{in}}^2$ for the error
$\int\sum_{v,d}\pi(v,d)|Y_v-a_d(v)|^2\,d\mu_{T_jI_j}$
at these fixed bins. At a hit we have
$S^v y=D_dS^i y_d$. Both $W_{j-1}$ and $U_d$ depend only on
divisibility by integers coprime to $d$ and thus are
unchanged on multiplying the residue by $d$. Thus by \eqref{A:window} we may
extend each row to $[H]$ and its divided time to the
full preceding interval, giving
\begin{align}
 e_{\mathrm{in}}^2
 &\le (1+O(k\Delta+1/H_0))
       \int \E_{i\in[H]} W_{j-1}(z+i)
              \left(\sum_d\eta_d U_d(z+i)\right) \nonumber\\
 &\hspace{40mm}{}\cdot |F_i-a^{(j-1)}_i|^2\,
                          d\mu_{T_{j-1}I_{j-1}} .
                                                        \label{A:pull}
\end{align}
Here $z$ denotes the lower residue. Crucially the lower
message is the same function at every choice of the new
bins. On averaging those bins we can replace the parenthesis
by one, with additive error $O(\sqrt{k/v_{jk}})$ by
Lemma~\ref{A:av}. In this estimate bound the squared error by
four, and use that $W_{j-1}$ has integral at most one and
uses disjoint primes. No independence involving the letters
is needed. Therefore
\begin{equation}\label{A:in}
   \E_{\rm bins}e_{\mathrm{in}}^2
      \le (1+O(k\Delta+1/H_0))e_{j-1}^2+O(\sqrt{k/v_{jk}}).
\end{equation}

\paragraph{The entropy step.}
The expected total incidence mass is
$\int W_j\,dz\le1$. Use Lemma~\ref{entropy} with
$\theta=\rho_{j-1}^{1/2}$. To detail its numerical
input, for a fixed $d$ any other step $d'$ contains at
least one prime larger than $H$ and coprime to $d$.
Thus a $d$-row meets the support of the $d'$-row at most
once. At any such position the posterior probability
$q_{d'}(v)$ is at most $\beta$. Consequently
\[
  \max_{d'\ne d}\sum_v\pi(v,d)q_{d'}(v)
       \le \frac{\eta_d d}{N} B_{j-1} R(j)\beta .
\]
Every message has entropy at most $H\rho_{j-1}/B_{j-1}$
even given the public data. The information term of Lemma~\ref{entropy} is therefore
bounded by
\[
 J_{\rm err}
 \le (1+O(k\Delta+1/H_0))
       \beta\theta^{-1}\rho_{j-1} R(j)
 \le \exp(-2g_{j-1}/5)
\]
for large $Q$ by \eqref{A:room}. The lemma fixes a single
subset of messages for these bins and gives a word
in $[-1,1]^N$. Its
root mean square error with weight $W_j$, at the fixed
bins, is at most
\begin{equation}\label{A:one}
             e_{\mathrm{in}}+2\sqrt\beta+(8J_{\rm err})^{1/4}.
\end{equation}
This defines $a^{(j)}$. The cost of the retained messages
is at most
\[
    \theta\left(\prod_{i\in E_j}m_{J_i}\right)
                            \frac{H\rho_{j-1}}{B_{j-1}} .
\]
Use $\prod m_{J_i}\le X(j)$, since the bins have
relative width tending to zero. Dividing the last display
by $N\rho_j/B_j$ gives at most
\[
                2R(j)^2 e^{-g_{j-1}/5}=o(1).
\]
The public data cost $O(Q\log Q+\sum_{i\le jk}x_i)$ by the
prime number theorem. This is $O(n X(j))$ by the
separation of slots. After division by $N\rho_j/B_j$ the
ratio is $O(n B_j e^{g_j}/H)=o(1)$ uniformly, since
$\log H\ge2^{j-1}\log H_0$, $\log B_m=o(\log H_0)$ and
$g_j=o(2^{j-1}\log H_0)$ uniformly. Thus the output
dictionary satisfies \eqref{A:budget}, including the additive
$\log 2$. The retained subset is fixed before sampling.

\paragraph{Summing the errors.}
Take the root mean square over the bins in \eqref{A:one}
and use \eqref{A:in}. We obtain
\[
 e_j\le (1+O(k\Delta+1/H_0))e_{j-1}
       +O\left((k/v_{jk})^{1/4}+2^{-k/2}+e^{-g_{j-1}/10}\right).
\]
The multiplicative factors have product $1+o(1)$ since
$m k\Delta=1/n$ and $m/H_0=o(1)$. The additive losses
sum to
\[
 O\left(h\frac{k^{1/4}}{(\log u)^{5/2}}
       +m\frac{k^{1/4}}{n^{3/2}}+m2^{-k/2}+m e^{-g_0/10}\right)=o(1).
\]
Here $2^{-k/2}\le u^{-(5/2)\log 2}$. This proves \eqref{A:err} from \eqref{A:initial}.
\end{proof}

\subsection{The choice of the last prime scale}

For the prefix bins $b$ use $H_b=H_h$, $T_b=T_h$,
$W_b=W_h$, and write $H_*=\max_b H_b$. The suffix bins
$b'$ determine
\[
          X=\prod_{i>hk}x_i,\qquad
          P=2^{\lfloor\log_2 X\rfloor},\qquad N=P H_b .
\]
Here $P$ is independent of the prefix. This is important
when using a \emph{single} prime band with all earlier
dilations. In this notation $W_m$ is exactly
\[
        W_b \E_{\mathbf r\mid b'}
          K_{\prod_{i>hk}r_i}\prod_{i>hk} U_{J_i,r_i} .
\]
Call $A_{b,b'}(y)$ the first $N$ entries of the concatenation
of $a^{(m)}(y)$ and $a^{(m)}(S^{H_m}y)$.

\begin{corollary}\label{A:ready}
The dictionaries at $h$ and $m$ have all the following
properties. Uniformly,
\begin{align}
 H_b&\ge \max(Q^2,T_b),&\log H_*&\le e^{2u},\qquad
                 B_h=Q^{o(1)},\nonumber\\
 \rho_h\left(\prod_{i>hk}R_i+\log(16\max P)\right)&=o(1),&
 \log(2|\mathrm{range}(A_{b,b'})|)&=
                        o\left(\frac{P}{H_*^5\log P}\right).
                                                        \label{A:twocost}
\end{align}
Every suffix prime exceeds $H_*^3$, and
$\log x_n\gg\log P$. With the same notation for
entries of words, we have
\begin{align}
 \E_b\int\E_{i\in[H_b]}W_b(z+i)
        |F_i-a^{(h)}_i|^2\,d\mu_{T_b[1/4,128]}&=o(1),\nonumber\\
 \E_{b,b'}\int\E_{v\in[N]}W_m(z+v)
        |F_v-A_{b,b'}(y)_v|^2\,d\mu_{T_bP[1,32]}(y)&=o(1).
                                                        \label{A:twoerr}
\end{align}
\end{corollary}
\begin{proof}
The prefix bounds follow from \eqref{A:sizes}--\eqref{A:lengths}.
The suffix starts above $(X_{hk}^*)^3$, and $x_n$ exceeds
the product of all preceding lower endpoints, which gives
the two separation claims. The logarithms of the two terms
multiplying $\rho_h$ are $O(n^8)=o(g_h)$ by \eqref{A:sizes}.
The upper length satisfies
$H_m=(1+o(1))H_b X$ uniformly. Thus $N/2\le H_m\le2N$,
and the concatenation is defined. Its cost is at most
$2 H_m\rho_m/B_m$. We have
\[
      H_*^6\log(16\max P)\rho_m=o(1),
\]
since $6\log H_*\le6e^{2u}$, $\log\log(16\max P)=O(n^7)$,
and $g_m\ge e^{26u}$. This proves \eqref{A:twocost}.
The indicated time intervals are contained in the intervals
of Theorem~\ref{A:dict} with bounded ratios of logarithmic
lengths. Use that theorem and stationarity for the second
block to get \eqref{A:twoerr}.
\end{proof}

The first small quantity in \eqref{A:twocost} pays for
comparing distances between pairs of lower dictionary
words after changing the arithmetic weights. The second
allows concentration over the primes in $[P,2P)$ even
after collecting the descriptions for all the prefix
choices. The use of $P$ from the suffix is what makes
both inequalities available together.

\section{Fitting first the composite rows and then the prime rows}
\label{sec:late}

Use the prefix $b$ and suffix $b'$ of Corollary~\ref{A:ready}.
We will first remove the extra prime in each suffix pair.
This gives predictions wherever the selected composite
divisor occurs. Then fit a word on the row of a new prime,
using the composite predictions at intersections. Finally
combine those prime rows into one observation which can be
read without knowing the chosen prime.

\subsection{The two scales}
To shorten formulas in this section set
\[
 H=H_b,\quad W=W_b,\quad B=B_h,\quad
 I=[1,16],\qquad J=[1,32],\qquad J^+=[1/4,128].
\]
Relabel the $l=(m-h)k$ suffix slots as $1,\ldots,l$,
so $x_i,m_i,J_i,V_i$ below refer to the suffix.
Use $m_i=|J_i|$, $\delta=n^{-2}$ and set
\begin{align*}
 d&=\prod_{i=1}^l r_i,\quad
 U_r=\prod_{i=1}^l U_{J_i,r_i},\quad P\le d\le3P,\quad
 N=PH,\quad \cP=\{p\in[P,2P):p\text{ prime}\},\\
 R_*&=\log(16\max P),\qquad
 R=\prod_{i=1}^l (C n^2\max_{J_i}\log x_i) .
\end{align*}
The constant $C$ is fixed and sufficiently large. The
right sides in \eqref{A:cap} can use $Cn^2\log x_i$
in place of $R_i$ for an individual bin. In particular
$U_r\le R$, and $R_*+R+B=Q^{o(1)}$ uniformly.
The prime $p\in\cP$ exceeds all primes in the selected
bins by the separation and the number of suffix slots.
The invariances here are $W(pz)=W(dz)=W(z)$,
$U_r(dz)=U_r(z)$. The upper weight is
$W_m=W\,\E_{r\mid b'}K_d U_r$, with $r$ denoting the
tuple of chosen suffix primes.

For ease of reference let $a=a^{(h)}$, $\cW_b=\cW_h$,
$\rho=\rho_h$. By Theorem~\ref{A:dict} and
Corollary~\ref{A:ready} we have
\begin{align}
     \log(2|\cW_b|)&\le \rho H/B,\qquad
                      \rho(R+R_*)=o(1),\label{L:rho}\\
 \E_b\int\E_{i\in[H]}W_b(z+i)|a_i(x)-F_i(x)|^2
                \,d\mu_{T_bJ^+}(x)&=E_0=o(1),\label{L:e0}\\
 \E_{b,b'}\int\E_{v\in[N]}W_m(\zeta+v)
       |A_{b,b'}(y)_v-F_v(y)|^2\,d\mu_{T_b P J}(y)
                                     &= E_1=o(1).\label{L:e1}
\end{align}
Here $y$ is the upper sample and $\zeta$ its residue.
In particular, since $H_*=\max_b H_b$,
\begin{equation}\label{L:cost}
    L_{b,b'}=1+\log|\mathrm{range}(A_{b,b'})|
                  =o(P/(H_*^5\log P))
\end{equation}
uniformly in all parameters. In the proof below $M$
without a subscript will denote the number of primes
in $\cP$. The prediction is denoted by $F$ as above.

\begin{theorem}\label{L:main}
There is one suffix $b'$ with its scale $P$ for all $b$,
and for each $b$ there is an upper
observable $C_b$ of modulus at most one such that
\begin{equation}\label{L:conclusion}
   \E_b\E_{p\in\cP}
       \int_{t\in T_b I} W_b(z)|C_b(D_p x)+F(x)|^2
                     \,d\cM(x)\ll E_0+E_1+o(1),
\end{equation}
where $\cP$ is the list of primes in $[P,2P)$, sampled
uniformly. The implied constant is absolute.
On blocks of length $PH_b$ aligned by a fixed initial
residue modulo $PH_b$, the logarithm of the number of
possible words of $C_b$ is at most
\begin{equation}\label{L:outputsize}
    L_{b,b'}+O\big(P/H_*^{12}+H_b\log H_b+1\big).
\end{equation}
The alignment may depend on $b$. No value of $C_b$ uses
the sampled prime in its definition.
\end{theorem}

\subsection{Averages of prime marks}

For fixed $b'$ write
\[
    M=|\cP|\asymp P/\log P,\qquad
    \nu=\E_{p\in\cP}K_p,\qquad
    \nu^{(-p)}=\nu-K_p/M,\qquad V=\E_{r\mid b'} K_d.
\]
The letter $V$ without a subscript denotes this density.
For Haar $z$, $\int K_e K_{e'}=\gcd(e,e')$. Conditional
on a selected bin the prime is uniform there, so the
expected gcd of two independent draws is at most
$1+2x_i/m_i$. Increasing $C$ if necessary gives
\begin{equation}\label{L:G}
               \int V=1,\qquad \int V^2\le R
\end{equation}
at every fixed $b'$ by the disjointness of the bins.

Averaging over the bins gives
\begin{equation}\label{L:UI}
 \|\E_{b'}V-1\|_1+
 \|\E_{b',r}U_r-1\|_1+
 \|\E_{b'}\nu-1\|_1=o(1).
\end{equation}
Indeed the unconditional atom at a slot prime $r_i$ is
at most $2/(r_i V_i)$. Hence the squared $L^2$ norm
of $\E_{b'}V$ is at most
$\prod_i(1+2/V_i)=1+o(1)$. For $U_r$ omit every
exclusion. The product of normalizing factors is at
most $\exp(O(n\delta/\log H_*))=1+o(1)$. In each
slot the extra prime $s$, sampled uniformly in the
bin except for the already chosen $r_i$, has the
same marginal as $r_i$. Thus the identical bound up
to $1+o(1)$ holds for the second average, also of
mean one.

For the last assertion, condition on all but the final
bin. In order to obtain a given $P$, its left endpoint
must lie in a specific interval of multiplicative width
two. The bins there have total reciprocal mass
$O(1/\log P)$ by $\log x_l\gg\log P$ and the prime
number theorem. Thus the probability of this $P$
is $O(1/(V_l\log P))$. Every top prime $p$ belongs
to one dyadic interval, so its unconditional atom in
the mixture is $O(1/(p V_l))$. The gcd identity gives
a second moment $1+O(1/V_l)$ as required. All three
averaged weights in \eqref{L:UI} are independent of
$W_b$ on Haar residues.

\subsection{Row comparisons}

Use $k_e(v)=K_e(\zeta+v)$ and
$\cL_e(f)=\E_{v\in[N]} k_e(v) f(v)$. In this notation
weights on residues are evaluated at $\zeta+v$.
Write $Y(v)=F_v(y)$ and use $\EE$ for all relevant
averages over $b,b',r,p$ and $y\sim\mu_{T_bPJ}$.

For $e=d$ or $p$, let $b_e^*$ be the representative of
$-\zeta\bmod e$ in $[e]$ and let
$x_e=D_e^{-1}S^{b_e^*}y$. The hits on this row are
$v=b_e^*+ei$ for an initial segment of $[H]$, since
$P\le e\le3P$. There $Y(v)=\la(e)F_i(x_e)$ and
$\zeta+v=e(z(x_e)+i)$. Denote the entry
$\la(e)a_i(x_e)$ by $a_e(v)$.
Conditional on each $b_e^*$, the law of $x_e$ is
$\mu_{(T_bP/e)J}$ by the slice identity. This time
window is contained in $T_bJ^+$ with bounded change
of normalization. Consequently
\begin{align}
 \EE\cL_d\big(W(1+U_r+\nu)|Y-a_d|^2\big)
                  &\ll E_0+o(1),\label{L:trued}\\
 \EE\cL_p\big(W(1+V+\nu^{(-p)})|Y-a_p|^2\big)
                  &\ll E_0+o(1).\label{L:truep}
\end{align}
To check this, extend each nonnegative sum to all
$i\in[H]$ and to the full lower time window, at bounded
cost since $e/N\le3/H$. In the first display $U_r$ and
$\nu$ are unchanged by multiplication by $d$. In the
second, $V$ is unchanged by multiplication by $p$, and
after substituting one may bound $\nu^{(-p)}$ by the
full $\nu$ on the divided chart. The lower error is
now independent of the choice parameters $b',r,p$ in
its definition. Average the extra weights using
\eqref{L:UI}. The cost of replacing each by one is
$o(1)$, because the error is bounded by four and at
each $i$ the expected absolute discrepancy multiplied
by $W(z+i)$ factors on Haar residues. This does not
require any independence of the error from the residues.

\paragraph{Concentration for dictionary pairs.}
For $e=d,p$ let $f$ vary over the squared pair
distances of two dictionary words on this row.
There are at most $|\cW_b|^2$ such tests and they lie
in $[0,4]$. We claim
\begin{align}
   \EE\max_f|\cL_d(W(U_r-1)f)|&=o(1),\label{L:Ud}\\
   \EE\max_f\big(\cL_p(W(1-V)f)\big)_+&=o(1),\label{L:Vp}\\
   \EE\max_f|\cL_d(W(\nu-1)f)|
   +\EE\max_f|\cL_p(W(\nu^{(-p)}-1)f)|&=o(1).
                                                   \label{L:prime}
\end{align}
For \eqref{L:Ud} and \eqref{L:Vp}, condition on the row
residue $b_e^*$ and the primes of $W$. All primes
in the extra weight are coprime to $e$, independent
of these data and larger than $H^3$. At each such
prime $\ell$ the flag vector on this row either
has one hit or is empty, with probability $1/\ell$
for each singleton. Its total variation distance to
independent Bernoulli flags is $O(H^2/\ell^2)$ by
comparing the empty and singleton probabilities and
the multiple-hit probability. Coupling over these primes
costs $O(1/H)$ in total probability.

In \eqref{L:Vp} decrease $V$ to $\min(V,gR)$, with
$g\to\infty$ so slowly that $g=Q^{o(1)}$ and
$\rho g R=o(1)$. This is valid for the indicated
one-sided comparison. Its lost mean is at most $1/g$
by \eqref{L:G}. The expected weighted cost is $O(1/g)$
since $\E_y\cL_e(W)\le1$ for fixed parameters.
The coupling now costs $O(BgR/H)=o(1)$ in both
comparisons. In the coupled model, after centering,
the summands for a fixed test are independent with
absolute bound $O(B gR/H)$ and variance sum
$O(B gR\,\cL_e(W)/H)$ by the bound on their first
absolute moments. Bernstein and a union bound over the
dictionary pairs give conditional expected maximum
\[
        O\big(\sqrt{\rho g R\,\cL_e(W)}+\rho g R\big).
\]
Averaging proves both comparisons. Here one may obtain
the expected maximum by using the exponential tail
bound with parameter $2\log(2|\cW_b|)+s$ and integrating
over $s\ge0$.

For \eqref{L:prime} use independence across the included
top primes directly under the same conditioning.
Each prime meets the row at most once, so the
contributions are bounded by $O(B R_*/H)$ and the
variance sum by $O(B R_*\,\cL_e(W)/H)$. The same
argument with $R_*$ in place of $g R$ suffices.
The omitted $p$ changes the mean by $1/M$.

\subsection{Fitting the rows}

At each $b,b'$ form a record $Z$ of the word
$A_{b,b'}$ and the residue data for $W$ and the bins.
The public cost in \eqref{L:outputsize} suffices. Indeed
the residue table for $W$ costs $O(H_b\log H_b)$.
Each prime of a selected bin is at most $P/H_*^{12}$
since there are at least five other bins with primes
above $H_*^3$. All such residues have total logarithmic
cost $O(P/H_*^{12})$ by the prime number theorem.

For each $r$ choose $\widetilde a_d$ in
$\la(d)\cW_b$ minimizing
\[
               \cL_d(WU_r|w-A_{b,b'}|^2)
\]
with fixed tie rules. This uses only $Z$ and the
parameters. The value of the objective at $Y$, averaged
over all choices, is at most $E_1$ by \eqref{L:e1}.
Testing $a_d$ and using \eqref{L:trued} thus gives
\[
        \EE\cL_d(WU_r|\widetilde a_d-a_d|^2)
                    \ll E_0+E_1+o(1).
\]
Apply \eqref{L:Ud} and \eqref{L:prime} to this pair of
dictionary words, then compare with $Y$ again using
\eqref{L:trued}. This gives
\begin{equation}\label{L:insert}
         \EE\cL_d(W\nu|\widetilde a_d-Y|^2)
                        \ll E_0+E_1+o(1).
\end{equation}
The single prime has now been inserted.

For each $p\in\cP$ choose $\widetilde a_p$ from
$\la(p)\cW_b$ minimizing
\[
              \cL_p\left(W\,\E_{r\mid b'}
                                 k_d|w-\widetilde a_d|^2\right).
\]
This uses only $Z$, $p$ and $b_p^*$. By switching the
two averages, \eqref{L:insert} bounds the average value
at $Y$. Testing $a_p$ and using \eqref{L:truep} proves
\[
         \EE\cL_p(WV|\widetilde a_p-a_p|^2)
                         \ll E_0+E_1+o(1).
\]
On the resulting pair of dictionary words use the
one-sided comparison \eqref{L:Vp} and then \eqref{L:prime}
to insert the other prime marks. By \eqref{L:truep}
this proves
\begin{equation}\label{L:before}
  \EE\cL_p\big(W(1+\nu^{(-p)})|\widetilde a_p-Y|^2\big)
                           \ll E_0+E_1+o(1).
\end{equation}
We can now fix a single $b'$ by averaging, still retaining
the average over $b$. This fixes $P$ and the top prime
list independently of $b$.

\subsection{Combining the prime rows}

For each $b$ choose a starting residue modulo $N$ by
averaging \eqref{L:before} in that residue. Work with
upper samples conditioned on that residue. The top
residues remain independent uniform since $p>H$ and
$P$ is a power of two. We may also condition temporarily
on the public data, meaning just the residue data for
$W$ and the bins. These do not use any top prime.
The upper word $A_{b,b'}$ may depend on every top residue
and remains random under this conditioning.
In what follows all estimates of concentration are
uniform in $b$ and the public data.

For a possible record $\sigma$ define $A_p^\sigma(v)$
as the entry of the reconstructed row for
$b_p^*=v\bmod p$, taking
the value zero on impossible input data. Let $C_\sigma(v)=\E_p A_p^\sigma(v)$.
For fixed $\sigma$ set
\[
 B_\sigma=M^{-2}\sum_{p\ne p'\in\cP}
        \E_{v\in[N]} k_p k_{p'}W
                    |A_p^\sigma-A_{p'}^\sigma|^2 .
\]
For each hypothetical record, the row at $v$ is looked up
with the prescribed start $v\bmod p$, independently of
the actual top residues. Its expectation $B_\sigma^0$
over fresh independent uniform top residues therefore omits
both marks. We have not conditioned on the record being used. To see the concentration at the
record budget, first use the event on which
\[
          \cL_p(\nu^{(-p)})\le3\qquad (p\in\cP).
\]
For fixed $p$ and its residue the contributions of the
other top primes are independent, their sum has mean
at most $1+2/H$ and each is at most $O(R_*/H)$.
Bernstein gives failure probability
$O(M\exp(-cH/R_*))$ for the event, negligible even
after multiplication by $O(BP^2)$ by the parameter
bounds.

On this event $B_\sigma$ takes values in $[0,12B]$
and is $48B/M$-Lipschitz in Hamming distance on the
vector of prime residues. This follows by counting
all edges incident to changed primes at the two
inputs. Extend from the event with this Lipschitz
constant by the infimum formula and clip to $[0,12B]$.
The expectation changes by $o(1)$ uniformly. Bounded
differences gives tails $2\exp(-c s^2 M/B^2)$ at
tolerance $s$. The record has logarithmic count
$L'$ bounded by \eqref{L:outputsize}. Thus the expected
maximum deviation for the extended functions is
$O(B\sqrt{(1+L')/M})=o(1)$ by \eqref{L:cost},
\eqref{L:outputsize}, $\log P\le R_*=Q^{o(1)}$,
$B=Q^{o(1)}$ and $Q^2\le H_*=P^{o(1)}$.
The exceptional event is common to all records at the
given public data. Returning to the original functions
and averaging gives
\[
                   \E_y\max_\sigma |B_\sigma-B_\sigma^0|
                                                       =o(1).
\]

By comparison through $Y$ and \eqref{L:before},
$\E_b\E_y B_Z\ll E_0+E_1+o(1)$. Use the last
concentration bound and the variance identity in
$B_Z^0$ to obtain
\[
       \E_b\E_y\E_p\E_{v\in[N]}
               W|C_Z-A_p^Z|^2\ll E_0+E_1+o(1).
\]
Inserting $k_p$ in this display preserves the bound.
Indeed for fixed $\sigma$ the prime summands with
the mark are independent over $p$ and bounded by
$4B(1+2/H)$, with the unmarked expectations. Use
Hoeffding and the same bound on the record count.
At the hits $A_p^Z$ is the actual reconstructed word,
so another use of \eqref{L:before} gives
\[
        \E_b\E_y\E_p\cL_p(W|C_Z-Y|^2)
                                  \ll E_0+E_1+o(1).
\]

Set $C_b(S^v y)=C_Z(v)$ on the aligned starts and
$v\in[N]$, with zero off $T_b P J$ in upper time.
This is well-defined since the $N$ translates of
the start domain partition the system there.
The count \eqref{L:outputsize} follows from the record.
Averaging over these translates restores the original
upper law. Substitute $y=D_p x$ in the resulting
marked integral. One has $W(pz)=W(z)$ and
$F(D_p x)=-F(x)$, while $pt\in T_b P J$ for
$t\in T_b I$. Restriction to this last low interval
and removal of the fixed normalization give
\eqref{L:conclusion}.
\hfill$\square$

\section{Removing the prefix weights}\label{sec:prefix}

\begin{proof}[Proof of Proposition~\ref{recovery}]
Fix the common suffix and the associated $P$ supplied by
Theorem~\ref{L:main}. Use the full prefix notation of
Section~\ref{sec:ascend}. The prime $p$ is uniform on
$\cP$, independently of the prefix. Draw $d_0$ with
the prior in \eqref{A:W0}, independently of all bins
and primes, and put
\[
 d=d_0\prod_{i\le hk} r_i,\quad
 U_{b,r}=\prod_{i\le hk} U_{J_i,r_i},\quad
 R(z)=\E_{b,r}U_{b,r}(z),\qquad T_b\le d\le3T_b .
\]
By Lemma~\ref{A:av}, $\|R-1\|_{L^2(dz)}=o(1)$.
The condition $d\mid z$ is independent of $U_{b,r}$
under Haar measure for each fixed choice, and
$U_{b,r}(dz)=U_{b,r}(pz)=U_{b,r}(z)$.

Replace $W_0$ within $W_b$ by $\E_{d_0}K_{d_0}$ in
\eqref{L:conclusion}. The change is $o(1)$ since the
squared error is at most four and the lost mass in
\eqref{A:W0} is $o(1)$ independently of all the other
prime sets. The substituted weight at fixed $b$ equals
$\E_{d_0,r\mid b}K_d U_{b,r}$. Restrict the integral
for each choice to $[d,5d]\subset[T_b,16T_b]$.
Substituting $x=D_d x'$ and suppressing the prime
on the variable afterwards gives
\begin{equation}\label{prefixfit}
 \E_{p,b,d_0,r}\int_{1\le t\le5}U_{b,r}(z)
       |-\la(d) C_b(D_dD_p x)-M(x)|^2\,d\cM(x)=o(1).
\end{equation}
Here $M=M_0$ again denotes the prediction. Define
\[
  C_P(y)=
  \frac{\E_{b,d_0,r}\left[-\la(d)U_{b,r}(z(y))C_b(D_d y)\right]}
       {\max(1,R(z(y)))} .
\]
This observation has modulus at most one and is defined
independently of the prime $p$ to be sampled. At $D_p x$
the extra weights take their values at $x$. When $R<1$,
regard the missing weight as assigned to the zero prediction.
Jensen's inequality gives \eqref{agrees} from \eqref{prefixfit},
with additional error at most $(\log5)\int(1-R)_+\,dz=o(1)$.

It remains to count the words. The prefix tuple $b$
has at most $H_*$ possibilities since the number of
bins in a slot is $O(n^2\log X_i^*)$, whose product
over the prefix is $\exp(O(hku))=Q^{o(1)}$ by
\eqref{A:sizes}. Each prefix prime belongs to some
choice of bins, hence is $\le3H_*$ by \eqref{A:lengths}.
We can store the residues of all prefix primes at
logarithmic cost $O(H_*\log(2H_*))$. This determines
all weights along the interval. For each $b$ there
are at most $3H_*$ choices of $d$. For each $b,d$,
the values $C_b(D_d S^v y)$, $v\in[P]$, are read
at step $d$ in length at most $3PH_b$ at $D_d y$.
Four aligned words and one offset suffice, also if
several choices give the same $b,d$. Absolute continuity
under the maps justifies the almost sure dictionary bounds.
The logarithmic size of the resulting sliding dictionary
is therefore
\[
 \ll H_*^2\left(\max_b L_{b,b'}+P/H_*^{12}
            +H_*\log(2H_*)+\log(2 P H_*)\right)
                         =o(P/\log P).
\]
We used \eqref{L:outputsize}, \eqref{L:cost} and
$\log P\le R_*=Q^{o(1)}$ with $H_*\ge Q^2$.
Also $H_*=P^{o(1)}$ since the suffix has a growing
number of slots all above $H_*^3$.
This is $o(m_P)$ by the prime number theorem.
\end{proof}

\clearpage
\part{Keeping a prime divisor through one change of length}
\label{part:local}

\section{Local tests and their cube estimates}\label{sec:weighted}

We prove Proposition~\ref{marked} from \eqref{local}. In this
part the letter $H$ denotes the length and also the size of
the primes in the weight. The letters $P,p$ will be reused
for the size and elements of a different, much smaller
band of primes.

\paragraph{Waves.}
Fix a finite list of nilmanifolds $G/\Gamma$ with $G$
a connected simply connected nilpotent Lie group and
$\Gamma$ a discrete cocompact subgroup. Use rational
filtrations
$G=G_0=G_1\supset G_2\supset\cdots\supset G_{d+1}=\{1\}$
of degree $d\le s_0-1$ by connected closed subgroups with
$[G_i,G_j]\subset G_{i+j}$ and $\Gamma\cap G_j$ cocompact
in $G_j$. Later levels are trivial. Use any fixed smooth
Riemannian metrics on the compact quotients. A fixed
complexity bound means such a list and fixed Lipschitz
bounds. We use
\[
       w(n)=\one_{I}(n)F(g(n)\Gamma),
                \qquad |F|\le1,\quad \Lip(F)\le C ,
\]
where $I$ is an interval and $g$ is polynomial for the
filtration. Allow the zero word, arbitrary constant phases
and conjugation. Throughout, words are in relative block
coordinates. Cost $K$ on a block means membership in
$K$ times the closed convex hull of the waves there,
including zero. We allow different choices on different
blocks.

Here are the polynomial conventions used in this argument.
In exponential coordinates $\log g(n)$ is a polynomial
with the coefficient of order $j$ in $\log G_j$. Products
and integer affine substitutions preserve this condition
by the filtration and the finite Baker--Campbell--Hausdorff
formula. Equivalently
\[
               g(n)=\prod_{j=0}^d a_j^{\binom nj},\qquad
                                      a_j\in G_j
\]
in increasing order. In fact remove the factors successively
on the left. At stage $j$ the logarithm of the remaining
sequence vanishes at $0,\dots,j-1$, so its value at $j$
is in $\log G_j$ by finite differences. At the end the
remainder is identically zero in logarithmic coordinates.
These conventions include the sequences $g^n x$ of
\cite{GTZ}, with the lower central series filtration. A product
of boundedly many waves is again a wave on a product
manifold with fixed bounds. The same applies to a
Lipschitz function of finitely many uncut words, with
its corresponding bounds.

The inverse theorem \cite[Conjecture 1.2 and Theorem 1.3]{GTZ} says that if $|f|\le1$ on
$[L]$ and $\|f\|_{U^s[L]}\ge\delta$, with $s\ge2$ and
$\delta>0$ fixed, then $f$ has correlation bounded away
from zero with an uncut wave of filtration degree at most $s-1$ and
fixed complexity depending only on $s,\delta$. In this section norms of words and
pairings on intervals use probability measure.

\subsection{Approximation for primes smaller than every power of the length}
\label{sec:smallprime}

Suppose $P\to\infty$, $\log P=o(\log H)$ and $N=PH$.
The primes $p$ in $[P,2P)$ have nonnegative weights $w_p$
summing to one with $\max_p w_p=o(1)$. Write $[L]=\{0,\ldots,L-1\}$.
Fix a class of waves of bounded complexity as above, allowing
restriction to subintervals. Let
\[
             C(x)=\sum_p w_p C_p(x)\quad (x\in[N]),
\]
where on each progression $b+pi\in[N]$, $b\in[p]$, the word
$C_p(b+pi)$ in $i$ belongs to the closed convex hull of the
waves and zero. The choices can differ for every $p,b$.

\begin{lemma}\label{small:approx}
For each fixed $\epsilon>0$ and all sufficiently large $H$,
$C$ has a polynomial nilsequence approximant $C'$ on $[N]$
of filtration degree at most $s_0-1$
with $|C'|\le1$ and
$\E_{x\in[N]}|C(x)-C'(x)|^2\le\epsilon^2$.
Its complexity is bounded solely in terms of the initial
class and $\epsilon$.
\end{lemma}

\begin{proof}
We compare estimates on individual subgroups with
estimates on the whole group. For more general concatenation
arguments see \cite[Section 6]{KKL}. In this special setting
we can keep the order of the norm fixed.

\paragraph{The box inequality.}
For a tuple $\mathcal H=(H_1,\ldots,H_s)$
of subgroups in a finite abelian group $G$, use the notation
\[
 B_{\mathcal H}(g)=
 \E_{x\in G,\ h_a\in H_a}
     \prod_{\omega\in\{0,1\}^s}
            \mathfrak C^{|\omega|}g(x+\omega\cdot h),\qquad
 \Delta_u g(x)=g(x)\overline{g(x+u)},
\]
where $\mathfrak C$ is conjugation and all draws are independent
and uniform. Repetition in a tuple is denoted by a superscript.
For $s\ge1$ the average is nonnegative by taking the last
step on its cosets. With different functions of modulus
at most one at the vertices, the absolute average is bounded
by $B_{\mathcal H}(g)^{1/2^s}$ when $g$ occupies one specified
vertex. Indeed the vertices have the same law as
$x+\sum_a u_a^{\omega_a}$ for independent uniform draws
$u_a^0,u_a^1\in H_a$ and $x\in G$. Their differences are uniform
steps independent of the new origin. For the specified vertex
zero apply Cauchy--Schwarz successively to remove the factors
using $u_a^1$, doubling $u_a^0$ at step $a$. Interchanging the
two draws in any direction allows any specified vertex.

\paragraph{The direct cube estimate.}
We recall the fixed-complexity argument. Let $s\ge2$ exceed
the filtration degree of the waves. For $|f|\le1$ on $[L]$,
correlation at least $\delta>0$ with one wave implies
$\|f\|_{U^s([L])}\gg_\delta1$, uniformly in $L$ at the fixed
complexity. It suffices to work on one of the finitely many
nilmanifold models $G_0/\Gamma$.

For a polynomial orbit $g(n)\Gamma$, on each integer
$s$-cube the last vertex of the orbit is a continuous
function of the other vertices on a common compact set
of such configurations. To see this, in the product of
$2^s$ copies of $G_0$ take the subgroup generated by the
upper face configurations. For a subset $A$ of the $s$
directions these equal an element of the filtration group
of level $|A|$ on the vertices containing $A$ and the
identity elsewhere. The empty subset is allowed. Every
product can be ordered by increasing cardinality, with one
factor per subset, since commutators are supported on the
union of the two faces' index sets at the required level.
Equivalently, in exponential coordinates the span of the
corresponding face subspaces is a Lie algebra and the
factorization in this order is triangular. Polynomial
orbits give such configurations, as one sees by expanding
the logarithmic coordinate polynomial on the Boolean cube.
The coefficient of the squarefree monomial with index $A$
lies in the Lie algebra of level $|A|$ by the filtration
rule. The image of the subgroup in $(G_0/\Gamma)^{2^s}$
is compact. Indeed one can reduce the factors in order
by right multiplication by lattice face elements, using
cocompactness at each filtration level and leaving earlier
factors fixed. If two configurations agree in the quotient
at all but the last vertex, their group quotient has lattice
coordinates at all these vertices. Thus every proper face
factor belongs to the lattice, successively. The full
face factor is trivial since the level $s$ group is trivial.
This proves uniqueness, and compactness gives continuity.

Consequently the test function at the last vertex can be
approximated to $\delta/10$ on such cubes by a bounded number
of products of functions of the other vertices separately,
all bounded by one. Partition the nilmanifold into cells of
sufficiently small diameter and use one completion value
for each occupied tuple of cells. The fixed Lipschitz bound
makes the number uniform.

To apply this approximation, use the cyclic group of order
$10L$ and extend $f$ by zero. Use the last vertex $x$ as
free uniform variable. Average independently in each step
over differences of uniform draws from $[R]$, where
$R=\max(1,\lfloor\delta L/(100s)\rfloor)$. For $x\in[L]$
the other vertices have integer representatives in $[-L,2L]$,
so the completion applies without a boundary error.
Replace the subinterval cutoff at $x$ by its average over
$[R]$ translates, costing at most $2(R-1)/L$ on $[L]$.
The sum of absolute Fourier coefficients of each step
density is $10L/R$ by positivity, and that of the averaged
cutoff is at most $\sqrt{L/R}$ by Parseval and
Cauchy--Schwarz. Expand them in characters and put the
step characters on the origin and singleton vertices.
By the one-vertex inequality at the last vertex, every
resulting average is at most $\|f\|_{U^s([L])}$ in
absolute value. Indeed a linear twist leaves the norm
unchanged for $s\ge2$, and normalization from the cyclic
group to the interval only increases the norm. All losses,
including the factor ten from the group size, are bounded
in terms of $\delta$ and the fixed complexity. This gives
the direct estimate.

We give an elementary comparison for the subgroups that
arise here. Let $J\ge2$, $T=J^s$ and let
$H_i=p_iG$ for $T$ distinct primes dividing the order of
a cyclic group $G$. For $|g|\le1$ we have
\begin{equation}\label{small:bound}
       \frac1T\sum_i B_{H_i^s}(g)
          \le \|g\|_{U^s(G)}^{2^s}+s/J .
\end{equation}
To see this, keep all increments but one fixed in a box
average. Averaging in that one direction along $H$ and
over the origin gives $\|P_H f\|_2^2$, where $f$ is the
iterated difference of $g$ in the fixed steps and $P_H$
is the orthogonal projection given by averaging shifts in
$H$. In particular, shrinking any subgroup can only increase
the average. Also, if $H_1,\ldots,H_J$ have pairwise coprime
indices, then $P_{H_i}P_{H_j}=P_G$ for $i\ne j$.
Thus $P_{H_i}-P_G$ are mutually orthogonal projections, and
\[
       \frac1J\sum_{i=1}^J\|P_{H_i}f\|_2^2
                   \le \|P_Gf\|_2^2+\frac1J
                         \qquad(|f|\le1).
\]
Group the $T$ indices into batches of $J$. Within each
batch, shrink the last $s-1$ subgroups in every term to
the intersection $K$ of the subgroups in that batch.
Use the projection bound in the first direction with the
remaining increments fixed. This replaces the batch average
by an upper bound $B_{G,K^{s-1}}(g)+1/J$. The new subgroups
$K$ again have pairwise coprime indices, since each index
is the product of the primes in its own batch. Repeat on
the remaining directions, keeping all previously obtained
$G$ directions. This proves \eqref{small:bound}.

\paragraph{Detection.}
Suppose $|f|\le1$ on $[N]$ and
$|\E_{x\in[N]} f(x)\overline{C(x)}|\ge\delta>0$ fixed.
There is a set of primes of total weight $\gg_\delta1$
such that for each of them a fraction $\gg_\delta1$
of residues $b\in[p]$ have correlation $\gg_\delta1$
with some wave on the corresponding progression in the
variable $i$. This follows by two averages, convexity
and the fact that all progression lengths are comparable
to $H$. For $s=s_0$ the direct cube estimate
for bounded-complexity waves gives
\[
       \|i\mapsto f(b+pi)\|_{U^s([L_{p,b}])}\gg_\delta1,
       \qquad L_{p,b}=\#\{i\ge0:b+pi<N\},
\]
on those residues. Constants here and below may depend
also on the original complexity bound.

Take $T=J^s$ distinct primes $p_i$ from this set with $J$
a sufficiently large constant to be chosen. This is
possible by the bound on the largest weight.
Since $(2P)^T=H^{o(1)}$, we may choose an integer $L$
in $[10N,11N]$ divisible by all of them. Use
$G=\Z/L\Z$, $J_i=p_iG$. The sum of any two different
subgroups is $G$ by coprimality. Extend $f$ by zero.
On each coset for $p=p_i$ the cyclic variable has order
$L/p>3L_{p,b}$ for large $H$, and
$L_{p,b}/(L/p)$ is bounded below. Supported cubes there
are exactly the integer cubes on $[L_{p,b}]$, since each
face identity holds over the integers if it holds modulo
$L/p$. The count of these cubes is
$\asymp_s L_{p,b}^{s+1}$. Averaging over the cosets gives
$B_{J_i^s}(f)\gg_\delta1$, independently of $T$.
Choose $J$ large enough in \eqref{small:bound}. This gives
\[
                  \|f\|_{U^s([N])}\ge\|f\|_{U^s(G)}
                                      \gg_\delta 1 .
\]
Use the interval inverse theorem \cite{GTZ} and a constant phase
to obtain a polynomial nilsequence $V$ bounded by one,
of fixed complexity depending on $\delta$ and the original
class, with $\Re\E f\overline V\gg_\delta1$.

\paragraph{Approximation.}
Start with $C'=0$. While $R=C-C'$ has mean square
greater than $\epsilon^2$, either
$\Re\E R\overline C>\epsilon^2/2$ or
$\Re\E R\overline{(-C')}>\epsilon^2/2$.
In the first case apply detection to $R/2$ and in the
second take $V=-C'$. Thus in either case
$\Re\E R\overline V\ge\eta$ for a common fixed
$\eta>0$ depending only on the initial class and $\epsilon$.
Replace $C'$ by the nearest-point projection of
$C'+\eta V$ onto the closed unit disk, pointwise.
This lowers the mean square error by at least $\eta^2$
by expansion and nonexpansiveness of projection.
The new approximant is still a polynomial nilsequence
of bounded complexity, by products of nilmanifolds and
the Lipschitz property of projection. After at most
$\lceil\eta^{-2}\rceil$ updates the desired bound holds.
\end{proof}

\section{A single weighted change of length}
\renewcommand{\ip}[2]{\langle #1,#2\rangle_W}
Take $H$ a large power of two and a set $\cR$ of primes
in $[H,2H)$ of cardinality at least $c H/\log H$, for fixed
$c>0$. Put
\[
       W(z)=\E_{r\in\cR}K_r(z),\qquad
       I(B,s)=\{t>0:|\log_2(t/B)|\le s\}.
\]
\begin{theorem}\label{B:main}
Assume \eqref{local} at $s=s_0$. For every fixed positive integer $L$
and fixed wave complexity, uniformly over the
ordinary laws, $B>0$ and the indicated prime sets, as $H\to\infty$,
\[
 \int_{I(B,1)}\sup_{w\ {\rm wave}}
   \left|\frac1{LH}\sum_{i\in[LH]} W(z+i)X_i\overline{w(i)}\right|
                                                  d\cM=o(1).
\]
\end{theorem}
The choice of a wave may use the whole sample. The conclusion
also holds for sums of a bounded number of such waves and
for fixed-modulus progression cutoffs by finite Fourier
expansion (add circle factors).

For a test $A$ supported on $I(B,s)$ write
\[
 \ip CD=\int W(z)C\overline D\,d\cM,\qquad
 \|C\|_W^2=\ip CC,\qquad
 b_W(B,h,s)=\sup_A\Re\ip{X_0}A .
\]
The supremum uses cost one on aligned blocks of length $h$.
In general cost $K$ means that for almost every block start
$y$ with $z(y)=0\bmod h$ the word $(A(S^iy))_{i\in[h]}$
belongs to $K$ times the closed convex hull of the waves and
zero. Choices at starts can be arbitrary measurable functions.
On a fixed window the unweighted law is its mass times the
average of the $h$ shifts of the normalized law on starts.
Thus $b_W$ equals the window mass times the mean of the
maximal absolute weighted block pairing on starts. This
follows by measurable choice using a countable dense list,
with phases. We always sample starts with \emph{unweighted}
measure, retaining $W$ at the tested sites.

An interval of length $LH$ meets at most $L+1$ aligned
$H$-blocks. Splitting at the boundaries and averaging the
initial offset gives an upper bound $(1+1/L)b_W(B,H,1)$
for the integral in the theorem. Each covering block start
has the normalized start law, by stationarity. In the reverse
direction for $L=1$, cover each aligned interval by two
sliding intervals using a uniform offset, again retaining
subinterval cutoffs. This bounds $b_W(B,H,1)$ by twice
the sliding integral. The comparisons apply to other widths
and also to $W=1$.

\paragraph{Unweighted input.}
For every fixed list and any fixed $s$, uniformly in the
ordinary law and $B>0$,
\begin{equation}\label{B:unweighted}
             b_1(B,h,s)=o(1)\qquad (h\to\infty).
\end{equation}
To see this, at fixed $h$ the sliding integrand depends
only on the finite sign word. For each law and each $B$,
take the limit along the defining subsequence. The window
has null boundary. Divide it into $O_s(1)$ dyadic intervals,
using larger ones at the ends, and compare harmonic and
arithmetic weights on each. This bounds the sliding integral
by a constant depending only on $s$ times
\[
 \limsup_{x\to\infty} \frac1x\sum_{x\le n<2x}
       \sup_w\left|\E_{i\in[h]}\lambda(n+i)\overline{w(i)}\right|.
\]
The upper bound is independent of both the law and $B$.
At each fixed threshold, the direct cube estimate in
Section~\ref{sec:smallprime} bounds the proportion above
that threshold by a constant times the corresponding mean
of the Gowers norm of order $s_0$. Thus \eqref{local} makes the
display tend to zero as $h\to\infty$. Use the reverse
block comparison to get \eqref{B:unweighted}.

\section{The two bands}
Suppose along a sequence that $b_W(B,H,1)\ge\delta$ for a
sufficiently small fixed $\delta>0$. Set
\[
 Z=\delta^{-100},\quad \eta=\delta^4,\quad
 \ell=\lfloor(\log H)^{1/5}\rfloor,\qquad
 H'=2^\ell H,\quad B'=2^\ell B.
\]
All little-oh errors are as $H\to\infty$ with $\delta$ and
the wave complexity bounds fixed. They are uniform in the
law and $B$. We may use any fixed enlargement of the wave
bounds in the estimates below. For integers $k$ with
\[
             (\log H)^{3/10}\le k\log 2\le(\log H)^{1/2}
\]
take $j=k,k-\ell$ and
\[
 \cP_j=\{p\ {\rm prime}:2^j\le p<2^{j+\eta}\},\qquad
 V_j=\sum_{p\in\cP_j}\frac1p,\quad
 w_{j,p}=\frac1{pV_j},\quad
 \nu_j(z)=\sum_{p\in\cP_j}w_{j,p} K_p(z).
\]
These primes are $H^{o(1)}$ and coprime to every $r\in\cR$.
The prime number theorem gives
$V_j\asymp\eta/k$, $w_{j,p}\asymp1/|\cP_j|$ and
$\sum_k V_k\asymp\eta\log\log H\to\infty$.
The least band size exceeds every fixed power of $\log H$.
Put $P=2^k$, $N=PH$. Both lower levels $(B,H)$ and $(B',H')$
go up to $(PB,N)$ with their respective bands. Write
\[
                 U_j C=-\sum_{p\in\cP_j}w_{j,p} C\circ D_p.
\]
Restriction of a cost $K$ upper test gives cost at most $3K$
at the corresponding lower length, by affine reparametrization
and splitting across at most three blocks. The support width
increases by at most $\eta$. We use $\int W\,dz=1$ and
$W(pz)=W(z)$ for the auxiliary primes.

\paragraph{Wave nets.}
On relative coordinates $[h]$ for any $h=H^{1+o(1)}$ the
waves admit nets of size $H^{O(1)}$ in supremum norm with
error $o(1)$. Here and below we include conjugates and products
of two waves, using the corresponding product manifolds.
On each of the finitely many models take a net in each compact Lipschitz ball at tolerance tending
to zero sufficiently slowly that it has size at most $H$.
To mesh the polynomial coefficients, reduce their ascending
Taylor expansion at zero successively to fixed compact
fundamental sets. At order $j$ multiply on the right by
$\gamma_j^{\binom nj}$ with $\gamma_j\in\Gamma\cap G_j$.
This does not change the orbit modulo the lattice. It fixes
earlier coefficients and multiplies the $j$-th one on the
right by $\gamma_j$, as seen at $0,\ldots,j$.
In the resulting bounded coordinates the group operations,
polynomial powers and their first derivatives on $[h]$ have
bounds by a fixed power of $h$ by nilpotence. The quotient
distance obeys the same bound by the right-invariant group
metric. Thus an inverse polynomial mesh suffices. Include
the phase and the two endpoints of an interval cutoff.

\paragraph{Removing $W$ from a bounded test.}
Write $\langle f,g\rangle=\int f\overline g\,d\cM$ and
$\|f\|_2^2=\langle f,f\rangle$ for the unweighted forms.
For a dyadic $h=H^{1+o(1)}$, a cost one test $D$ supported
on any window of bounded logarithmic length, and
$G=1,\nu_j$ or $\nu_i\nu_j$ with disjoint bands, we have
\begin{equation}\label{B:old}
                   \int (W-1)G D\,d\cM=o(1).
\end{equation}
Use the normalized unweighted law of starts in the window.
Condition on the residues in the auxiliary bands. For one
fixed wave $v$ the variables
\[
    \frac1h\sum_{x\in[h]}(K_r(z+x)-1)G(z+x)v(x),
                             \qquad r\in\cR,
\]
are independent centered under these conditional laws.
Indeed the initial congruence at a power of two is independent
of all the odd prime residues. The displayed variables are
bounded by $(2+2H/h)\|G\|_\infty=H^{o(1)}$ by counting the
hits of $r$ and using the sizes of the auxiliary primes.
At tolerance $1/\log H$ Hoeffding applied to their mean has
tail at most $4\exp(-H^{1-o(1)})$. A union bound over the
wave net still gives vanishing expected maximum. The mesh
error is bounded by its tolerance times the block average
of $(W+1)G$, of expectation two by independence at each
site. This proves \eqref{B:old} after restoring the window
mass and using convexity. The tests themselves may depend
on every residue.

\begin{lemma}\label{B:rem}
One can select $k$ so that on each lower level $(B_*,h)$,
for either of the two selected bands $j$,
\[
             |\ip{X_0(\nu_j-1)}D|=o(1)K
\]
for every cost $K$ test $D$ supported on $I(B_*,4)$. In
particular every upper test $C$ of cost $K$ on $I(PB,3)$
satisfies
\begin{equation}\label{B:match}
           |\ip{X_0}{U_k C}-\ip{X_0}{U_{k-\ell} C}|=o(1)K.
\end{equation}
\end{lemma}
\begin{proof}
Fix one lower level and one of the choices $j=k$ or $k-\ell$.
Its bands are disjoint as $k$ varies. For distinct $i,j$ in
this family and every cost one test $D$ on the indicated window,
\begin{equation}\label{B:gram}
 \left|\int W(\nu_j-1)D\,d\cM\right|
 +\left|\int W(\nu_i\nu_j-1)D\,d\cM\right|=o(1).
\end{equation}
By \eqref{B:old} we can omit $W$ in these integrals.
For a fixed wave $v$ on a block the means of $(\nu_j-1)v$
and $(\nu_i\nu_j-1)v$ over $[h]$ are centered functions
of the independent prime residues at the start. For every
choice of residues and primes $p,q$ from distinct bands,
\[
 \frac1h\sum_{x\in[h]} K_p(z+x)K_q(z+x)
                       \le 1+pq/h\le 2
\]
by the Chinese remainder theorem, since $pq=H^{o(1)}$.
The analogous single-prime bound holds as well. Hence
changing one $p$-residue in band $j$ changes either mean
by at most $4 w_{j,p}$, and similarly in band $i$.
The sum of squared oscillations is
$O(1/|\cP_i|+1/|\cP_j|)$. The bounded differences inequality
at tolerance $1/\log H$ thus beats the polynomial wave net.
The net error is $o(1)$ by the deterministic mass bounds.
Averaging the blockwise maxima proves \eqref{B:gram}.

In the weighted Hilbert space the vectors
$\sqrt{V_j}(\nu_j-1)D_j$, for arbitrary cost one tests, have
bounded squared norms by independence of $W$ and the band
and $\int(\nu_j-1)^2\,dz\le1/V_j$. The off-diagonal inner
products are $o(1)\sqrt{V_iV_j}$ by \eqref{B:gram} applied
to products. Pairing with $X_0$ on the window and applying
the Gram bound to near maximizers gives
\[
  \sum_k V_j e_j^2\ll1+o(1)\sum_kV_j,\qquad
  e_j=\sup_D|\ip{X_0(\nu_j-1)}D|.
\]
Since $V_{k-\ell}\asymp V_k$, the four errors can all be
made $o(1)$ with one $k$. For this choice the exact identity
\[
 \ip{X_0\nu_{k-\ell}}{U_k C}
       =\ip{X_0\nu_k\nu_{k-\ell}}{C}
       =\ip{X_0\nu_k}{U_{k-\ell} C}
\]
follows by the slice formula, disjointness and $W(pz)=W(z)$.
This proves \eqref{B:match}.
\end{proof}

\section{Unweighted conditioning on upper blocks}
Fix the selected $k$ and abbreviate $\cP=\cP_k$, $\nu=\nu_k$,
$w_p=w_{k,p}$ and $M=|\cP|$. For a lower test $A$ of cost
$1\le K\le e^{\sqrt Z}$ supported on $I(B,s)$,
$1\le s\le5/2$, put
\[
 B_p=-K_p(z)A\circ D_p^{-1},\qquad
 B^*=\sum_{p\in\cP}w_p B_p,\qquad
 DA=-\sum_{p\in\cP} w_p A\circ D_p .
\]
An inverse on a slice is used only on that slice. By the
slice identity we have
\begin{equation}\label{B:adj}
 \langle A,U_k C\rangle=\langle B^*,C\rangle,\qquad
 \langle B_p,B_q\rangle=\langle A\circ D_q,A\circ D_p\rangle
                                               \quad(p\ne q).
\end{equation}
The second identity is substitution of $D_{pq}$. We also have
\begin{equation}\label{B:lower}
 \ip{X_0}{DA}=\ip{X_0\nu}A,\qquad
                 \|DA\|_W^2=\|DA\|_2^2+o(1).
\end{equation}
The first identity uses $W(pz)=W(z)$. For the second,
take the dyadic length $h=H/(2P)=H^{1+o(1)}$.
As $ph\le H$, the image of an aligned block for this length
meets at most two blocks of length $H$. Thus $DA$ has
cost at most $2K$ at length $h$, and its support lies in
$I(B/P,s+\eta)$. Apply \eqref{B:old} with $G=1$ to its
squared modulus, using the product class. In particular,
if $\Re\ip{X_0}A\ge\delta/2$, Lemma~\ref{B:rem} gives
\begin{equation}\label{B:large}
                   \|DA\|_2^2\ge\delta^2/54-o(1).
\end{equation}
Indeed the weighted pairing with $DA$ is at least $\delta/3$
in real part and its support has $W$-mass at most six.
All the conditioning below uses the unweighted law.

Use the upper window $\mathcal I=I(PB,s+\eta)$ and
normalized starts there, with $z=0\bmod N$.
\begin{lemma}\label{B:round}
There is an upper test $C$ on $\mathcal I$, bounded by $2K$,
such that
\begin{equation}\label{B:off}
 \|C\|_2^2=\|DA\|_2^2+o(1),\qquad
 \langle B^*,C\rangle=\|C\|_2^2+o(1).
\end{equation}
At starts in relative coordinates $x\in[N]$, it is a sum
$\sum_p w_p C_p(x)$ where each progression word
$C_p(b+pi)$, over its valid indices $i$, has cost at most
$2K$. The whole block is determined by a finite label $\omega$.
Every bounded word $E$ on $\mathcal I$ determined at starts
by this same label and relative coordinates satisfies
\begin{equation}\label{B:extra}
         \int (\nu-1) E\,d\cM=o(1)\|E\|_\infty .
\end{equation}
\end{lemma}
\begin{proof}
On each lower block approximate $A$ uniformly within $o(1)$
by a cost $K$ word from a common dictionary of logarithmic
size at most $(\log H)^5/10$. Indeed sample
$O(K^2(\log H)^3)$ waves in the mixture to achieve error
$1/\log H$ by Hoeffding at the $H$ sites. Use the wave
net above, costing $O(\log H)$ per wave. The resulting
uniform error is $o(1)$, and the choice may be made
measurably by finite search. Keep zero outside the support.
The error in \eqref{B:off} upon restoring the original $A$
is $o(1)$ by $\int \nu\,dz=1$, bounded window masses,
$|C|\le2K$ and the uniform error for $DA$.

Using the rounded lower test, define on an upper start $y$
the label $Y_p=(b_p,a_p)$ by
\[
 b_p=-z\bmod p\in[p],\qquad
 a_p(i)=-A(S^i D_p^{-1} S^{b_p}y)\quad(i\in[H]).
\]
The word uses at most two lower blocks and one offset.
It has cost at most $2K$ and the \emph{whole label}, including
$b_p$, has logarithmic alphabet size at most $D_0=(\log H)^5$.
We have
\[
 B_p(S^x y)=p\one_{x\equiv b_p\bmod p}\,a_p(\lfloor x/p\rfloor).
\]
The residues $b_p$ are independent uniform under the
start law since $N$ is a power of two.

Take $J=\lfloor\sqrt M\rfloor$. There is a deterministic
set $S_0$ of at most $J$ primes such that with
$\omega=(Y_p)_{p\in S_0}$,
\begin{align}
 \sum_{p\notin S_0}w_p \E_\omega
   \KL(\Law(b_p\mid\omega)\Vert{\rm Unif}_p)
     &\ll JD_0/M=o(1),\label{B:res}\\
 \sum_{\substack{p,q\notin S_0\\p\ne q}}
       w_pw_q\MI(Y_p;Y_q\mid\omega)
     &\ll D_0/J=o(1).\label{B:pair}
\end{align}
The first bound holds for any such set. The sum of the
unweighted marginal entropy deficits is at most the drop
of the joint residue entropy by conditional subadditivity
and original independence. This drop is at most
$\Ent(\omega)\le JD_0$. For the second bound, choose $S_0$ minimizing
\[
        \sum_p w_p\Ent(Y_p\mid Y_{S_0})+\frac{D_0}J|S_0|.
\]
Comparison with the empty set gives $|S_0|\le J$.
Comparison with $S_0\cup\{q\}$ gives
$\sum_p w_p\MI(Y_p;Y_q\mid\omega)\le D_0/J$ for every $q$.
Average in $q$ to get \eqref{B:pair}.

Conditional on $\omega$, discard $S_0$ and independently
sample all remaining labels with uniform residues and
their actual conditional word kernels given $\omega,b_p$,
using zero on null events. By \eqref{B:res} and Pinsker's
inequality the mean total variation change for a single
retained label with weights $w_p$ is $o(1)$. For distinct
retained labels the corresponding mean with weights $w_pw_q$
is also $o(1)$ by first passing to the product of the two
conditional marginals using \eqref{B:pair} and Pinsker, then
replacing each marginal. The discarded weight is $O(J/M)$.

The conditional mean of $B^*$ in this experiment is
\[
 C_\omega(x)=\sum_{p\notin S_0}w_p
 \E[a_p(\lfloor x/p\rfloor)\mid\omega,\ b_p=x\bmod p].
\]
Use this word at each actual start. This gives the stated
row cost by convexity, with zero for discarded primes.
For arbitrary residues and $p\ne q$,
\begin{align*}
 \frac pN\#\{x\in[N]:x\equiv b_p\bmod p\}&\le 1+p/N\le2,\\
 \frac{pq}{N}\#\{x\in[N]:x\equiv b_p\bmod p,\
                          x\equiv b_q\bmod q\}&\le 1+pq/N\le2.
\end{align*}
Indeed $pq\le4P^2=o(N)$. Thus the total variation estimates
apply to normalized block pairings after the divisibility
multipliers have been included. Restoring the window mass,
the single-label replacement against any $\omega$-determined
bounded test gives \eqref{B:extra}, and against $C_\omega$
itself gives the second assertion of \eqref{B:off}.

For distinct labels, independence in the auxiliary law
makes the expected pairings factor given $\omega$.
Their weighted sum is $\|C\|_2^2$ up to a diagonal of
conditional means of size $O(K^2/M)$. The actual sum
is $\|DA\|_2^2$ up to its lower-level diagonal, also
$O(K^2/M)$ by \eqref{B:adj} and bounded support mass for
$A\circ D_p$. The distinct-label replacement has error
$o(1)$ by the second counting bound. This proves the
first assertion of \eqref{B:off}.
\end{proof}

\paragraph{Approximation of the upper word.}
Apply Lemma~\ref{small:approx} with $\epsilon=e^{-Z}$
to each word $C_\omega/(2K)$ separately. Since the label
set is finite, choose the approximants as functions of
the label. After multiplying back by $2K$ we obtain an
upper test $C'$ of cost $2K$, possibly at increased but
fixed complexity. We have $\|C-C'\|_2^2\ll K^2e^{-2Z}$
on the bounded upper window. Apply \eqref{B:extra} to
both squared moduli below to get
\begin{equation}\label{B:smooth}
 \int \nu |C-C'|^2\,d\cM\ll K^2e^{-2Z}+o(1),\qquad
 \int \nu |C'|^2\,d\cM=\|C'\|_2^2+o(1).
\end{equation}
The constants multiplying $K^2e^{-2Z}$ here are absolute.

We use this approximation at most $\lceil600\delta^{-2}\rceil$
times. Starting with the initial list, enlarge it successively
for the fixed number of steps, allowing products, affine
restrictions and the bounds of Lemma~\ref{small:approx} at
each step. The enlarged lists are determined by the initial
bounds and $\delta$ alone. Products, clipping and affine
restrictions preserve the upper bound on degree, and the
inverse theorem used here is at order $s_0$ throughout.
Take their union for the estimates
requiring a common $k$, in particular Lemma~\ref{B:rem}.
Thus a single $k$ works throughout.
\section{Returning to an unweighted longer word}\label{sec:exit}
\begin{proof}[Proof of Theorem~\ref{B:main}]
Keep the putative lower bound $\delta$. At the longer length
we have, uniformly in $B'$,
\begin{equation}\label{B:exit}
                    b_W(B',H',3)=o(1).
\end{equation}
Indeed, for a cost one test $D$ there, substitution of $D_r$
gives
\[
 \ip{X_0}D=-\E_{r\in\cR}\int X_0\overline{D\circ D_r}\,d\cM.
\]
The test $D\circ D_r$ has support in $I(B'/r,3)$ and cost
at most two on aligned blocks of length $\lfloor H'/r\rfloor$.
The image of a block fits in two upper blocks and affine
restriction preserves the class. The shortest of these
lengths tends to infinity, so \eqref{B:unweighted} applies
uniformly. This is the only change of length needed here.

For any current lower test $A$ use the approximant above
and put $B_0=U_k C'$, $B_1=U_{k-\ell}C'$. Each has cost at
most $6K$ at its corresponding length, and support width
at most $s+2\eta$. By \eqref{B:adj}, \eqref{B:off}, \eqref{B:smooth}
and $|B^*|\le K\nu$,
\begin{align*}
       \Re\langle A,B_0\rangle&=\|DA\|_2^2+O(K^2e^{-Z})+o(1),\\
       \|B_0\|_2^2&\le\|DA\|_2^2+O(K^2e^{-Z})+o(1).
\end{align*}
Indeed the first estimate replaces $C'$ by $C$ in
$\langle B^*,C'\rangle$ using Cauchy--Schwarz with
measure $\nu\,d\cM$ on the upper window. For the second,
Jensen gives the bound $\int \nu |C'|^2\,d\cM$ and we
use $\|C'-C\|_2\ll Ke^{-Z}$. The implied constants on the
exponential errors are absolute. In the weighted pairing,
\eqref{B:match} and \eqref{B:exit} give
$|\ip{X_0}{B_0}|\le|\ip{X_0}{B_1}|+o(1)=o(1)$.

Start with weighted pairing $\ge0.99\delta$ in real part at
cost one and width one, with \emph{unweighted} squared norm
$\le5$. Replace $A$ by $A-B_0$ successively for
$\lceil600\delta^{-2}\rceil$ steps. Since this number is fixed,
the weighted pairing remains $\ge\delta/2$ in real part for
large $H$. The cost is at most
$7^{\lceil600\delta^{-2}\rceil}\le e^{\sqrt Z}$, and the
width never exceeds $1+2\eta\lceil600\delta^{-2}\rceil<5/2$
for small enough $\delta$. Thus \eqref{B:large} and the last
two norm estimates force a decrease of at least $\delta^2/100$
in squared norm per step, since $K^2 e^{-Z}\le e^{2\sqrt Z-Z}$.
This would give a negative squared norm. The contradiction
proves the theorem.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{marked}]
Apply Theorem~\ref{B:main} with $H=P$, $L=1$,
$B=3P$ and $\cR$ all primes in $[P,2P)$.
Then $[2P,5P]\subset I(3P,1)$. Complex conjugation
preserves the class of waves. This gives \eqref{wavebound}
and completes the proof of Theorem~\ref{criterion}.
\end{proof}

\phantomsection\label{ded:main}
\begin{proof}[Proof of Theorem~\ref{main}]
By Theorem~\ref{app:localmain} of Appendix A, the mean in \eqref{local} tends to
zero whenever $H\to\infty$, $x\to\infty$ and $H\le x$.
If \eqref{local} failed for some $s$, one could find
$H_j\to\infty$ and, for each $j$, arbitrarily large
$x_j\ge H_j$ with the mean bounded below by a fixed
positive constant. This contradicts that theorem. Apply
Theorem~\ref{criterion}.
\end{proof}

\clearpage
\addtocontents{toc}{\protect\appendixcontents}
\phantomsection\label{appendix}
\addcontentsline{toc}{part}{Appendix A. Local Gowers uniformity of Liouville}
\righthead{Appendix A\enspace\textperiodcentered\enspace Local Gowers uniformity}
\renewcommand{\ip}[2]{\langle #1,#2\rangle}
\renewcommand{\T}{\mathbb T}
\renewcommand{\Re}{\operatorname{Re}}
\setcounter{part}{0}
\setcounter{section}{0}
\setcounter{subsection}{0}
\setcounter{equation}{0}
\setcounter{theorem}{0}
\renewcommand{\thepart}{A.\Roman{part}}
\renewcommand{\thesection}{A.\arabic{section}}
\renewcommand{\theequation}{A.\arabic{equation}}
\renewcommand{\thetheorem}{A.\arabic{theorem}}
\providecommand{\theHpart}{}
\providecommand{\theHsection}{}
\providecommand{\theHequation}{}
\providecommand{\theHtheorem}{}
\renewcommand{\theHpart}{appendix.\arabic{part}}
\renewcommand{\theHsection}{appendix.\arabic{section}}
\renewcommand{\theHequation}{appendix.\arabic{equation}}
\renewcommand{\theHtheorem}{appendix.\arabic{theorem}}
\makeatletter\renewcommand*\toclevel@part{0}\makeatother

{\noindent\large\sffamily\bfseries\color{sea}Appendix A\par}
\vspace{.6em}
{\noindent\LARGE\bfseries\color{ink}Local Gowers uniformity of Liouville\\
at every growing length\par}
\vspace{1em}
\noindent
This appendix is independent of the preceding reduction.
We write $\lambda(n)=(-1)^{\Omega(n)}$ for positive integers
and $\lambda(n)=0$ otherwise. The specific use of the Dirichlet
case of the zero theorem in \cite{D} is the prime sum bound in
Section~\ref{app:G:ex}, which enters the last two parts.

\begin{theorem}\label{app:localmain}
For every fixed integer $s\ge2$, whenever $H=H(X)\to\infty$
and $H\le X$,
\[
 \frac1X\sum_{X\le u<2X}\|\lambda\|_{U^s([u,u+H))}=o(1).
\]
The same holds with the norm replaced by
\[
 \frac1H\sup_{J,g,F,G/\Gamma}
      \left|\sum_{n\in J}\lambda(n)F(g(n)\Gamma)\right|
\]
over subintervals $J\subset[u,u+H)$ and polynomial nilsequences
of any fixed bounded complexity. All choices can depend on $u$.
\end{theorem}

\noindent
Here $U^s$ uses the uniform mean over integer cubes contained in
the interval. Complexity bounds the filtration degree, dimension,
rationality of an adapted Mal'cev basis and Lipschitz norm of $F$,
with no size restriction on the coefficients of $g$.
We take the Lipschitz norm to be the larger of the supremum
norm and the Lipschitz constant. Passing to the sum convention
in a cited result costs at most a factor of two.

\section*{Strategy of the appendix}
The conclusion is uniform over all growing lengths, including
lengths which increase arbitrarily slowly. It supplies the iterated
limit \eqref{local} of Theorem~\ref{criterion} by the
diagonal argument on page~\pageref{ded:main}.
For the link with logarithmic correlations see \cite[Proposition 1.7]{M}.

At very short lengths there is room for prime divisors
from many scales individually much larger than the interval.
Using these divisors, we change the length of the interval
without increasing the class of test functions. We then
use much smaller divisors to transfer a correlation to a
length where prime averages can detect the geometry of
polynomial orbits.

\begin{itemize}
\item Part~\ref{app:part:B} transfers a large correlation on blocks of
length $H$ to longer blocks with the same polynomial
nilmanifolds and observables. For two bands of primes, the
shorter and longer blocks have a common scale after dilation.
One finite observation obtained by minimizing a weighted
sum of entropies suffices to estimate overlaps between
rows of the array of prime multiples. A
repeated subtraction then lowers the squared norm of a test
unless the correlation has transferred. The number of scale
changes can grow without bound.
\item Parts~\ref{app:part:C} and~\ref{app:part:D} justify the approximation needed for
this subtraction. A higher Gowers norm first detects a large
average of tests on prime progressions. A convex separation
argument reduces approximation by the original tests to
extending a polynomial sequence over a fixed projected
trajectory. The extension proceeds by induction on the
dimension of the kernel. The dimension of the base may grow.
\item Part~\ref{app:part:E} uses two additional ranges of prime divisors.
A fixed number of further levels suffice to reach a large
power of $\log X$. If a suitably normalized correlation
does not increase on passing to either neighbouring level,
a subtraction increases it on the same level. This uses the
same conditioning estimate as in Part~\ref{app:part:B}.
\item Parts~\ref{app:part:G} and~\ref{app:part:H} prove cancellation at the last level.
We develop the configuration method of
Walsh \cite{Wa} and Pilatte \cite{P} for polynomial and then nonabelian
nilsequences. A spectral estimate ensures paths of bounded
length between large sets even at small densities.
Lifting the congruences in the center leads to a real
differential equation incompatible with the distribution of
prime ratios.
\end{itemize}
Each part has its own notation. The scale hypotheses needed
at changes of notation are given with the applications.

\subsection*{Dependencies in the proof of Theorem~\ref{app:localmain}}\label{app:how}

The proof of Theorem~\ref{app:localmain} is in Part~\ref{app:part:E}. It uses
three assertions.
\begin{enumerate}
\item Theorem~\ref{app:B:step} takes an arbitrary growing length
up to $H\asymp(\log\log X)^{12}$ by iteration. The inputs
on the arithmetic sequence are only its norm on a bounded
ratio of scales and its behaviour at small primes.
\item Lemma~\ref{app:B:raise} is used both in that theorem and
after the iteration. Given $A$ and the prime average
$U A(n)=-\sum_p w_p A(pn)$, it produces a test $C$ on
longer blocks with
\[
  \|C\|^2\simeq\Re\langle A,UC\rangle\simeq \|UA\|^2,\qquad
  \|UC\|^2\le\|UA\|^2+\text{small error}.
\]
The error is specified in \eqref{app:B:raisebound}.
The approximation that keeps $C$ in the original class
is Theorem~\ref{app:D:main}. This is the sole input from Parts~\ref{app:part:C}--\ref{app:part:D} in Part~\ref{app:part:B}.
\item Theorem~\ref{app:H:thm} bounds the pairing at the largest
length, where a prime divisor count is still present.
Part~\ref{app:part:H} reduces a nonabelian obstruction to one with a
one-dimensional commutator subgroup. Theorems~\ref{app:G:main} and
\ref{app:G:t:pol} synchronize the scalar coefficients. The
geometric assertion for the center is Theorem~\ref{app:H:geom}.
\end{enumerate}

\clearpage
\righthead{Appendix\enspace\textperiodcentered\enspace Part \thepart}
\part{Changing length while keeping the original tests}\label{app:part:B}
Here we prove the main change of length using the approximation
theorem of Parts~\ref{app:part:C}--\ref{app:part:D}. Part~\ref{app:part:E} uses this change to prove
Theorem~\ref{app:localmain}. The number of
changes of scale can tend to infinity. At each new scale we
begin again with the original wave class, the same
arithmetic sequence and a fresh lower bound on the correlation.

\section{Setting and inputs}

Write $L=\log X$, $R=\log L$.
Use natural logarithms except in expressions with a base
specified. The Gowers norm is the usual mean over cubes
contained in the interval, with the $2^d$-th root taken.
For finitely supported tests use
\[
        \ip{A}{B}=\sum_{n\ge1} A(n)\overline{B(n)}/n ,
\]
also allowing one of the two entries to be any sequence
$f$ on the positive integers. Write $\|A\|^2=\ip A A$ and put $I(Z,s)=\{n\ge1:|\log_2(n/Z)|\le s\}$.

Fix finitely many filtered nilmanifolds $G/\Gamma$ of fixed
degree. Here $G$ is a connected simply connected nilpotent Lie
group, $\Gamma$ is a discrete cocompact subgroup and
$G=G_0=G_1\supseteq\cdots\supseteq G_{d+1}=\{1\}$ is a
filtration by connected closed subgroups with
$[G_i,G_j]\subseteq G_{i+j}$ and $G_j\cap\Gamma$ cocompact
in $G_j$. Levels after $d$ are trivial. Use adapted bases
and right-invariant group metrics as in \cite{LSS}. We use
the Taylor and logarithmic descriptions of polynomial
sequences in Section~\ref{app:D:conventions}. Fix a finite list
of fixed Lipschitz observables $F$ on each, with $|F|\le1$.
Partition the positive integers into aligned intervals of $h$
integers. A wave on one interval is
\[
                \one_J(n) F(g(n)\Gamma),
\]
where $J$ is a subinterval, $g$ is any polynomial sequence
for the chosen filtration, and $F$ is chosen from the list.
We allow an arbitrary constant phase multiplying a wave.
A sequence has cost $K$ at length $h$ if, on each interval
of the partition, it belongs to $K$ times the closed convex
hull of the waves and zero. The combinations may be chosen
independently. Define
\[
             b_f(Z,h,s)=\sup_A \Re\ip{f}{A},
\]
where $A$ has cost one and is supported on $I(Z,s)$.
One can equivalently take a supremum over single waves on
each block, since all the waves can be cut to the support.

Two elementary properties will be used. Affine restriction
to an arithmetic progression preserves the wave class in
the new variable, by the polynomial property. At length $h$,
the waves have nets in supremum norm of size $h^{O(1)}$
for any fixed inverse polynomial tolerance. To see this,
work in relative block coordinates, translating the polynomial
parameter first. Reduce the Taylor coefficients successively to compact
sets, multiplying on the right by lattice polynomials.
At index $j$ use $\gamma_j^{\binom nj}$ with
$\gamma_j\in G_j\cap\Gamma$. It leaves lower coefficients
unchanged and multiplies the coefficient of index $j$
on the right by $\gamma_j$. Cocompactness in $G_j$ allows
the reduction. In these bounded coordinates the finite
nilpotent group law and the polynomial powers have derivatives
bounded by a fixed power of $h$ on the range, also in the
quotient by right invariance and compactness. Thus one can
use a mesh of inverse polynomial size. 

\paragraph{Approximation.}
We use Theorem~\ref{app:D:main} in Part~\ref{app:part:D}. Write $H$ for
a base length, $h=HP^i$ for the current length with $i\ge0$
a bounded integer and $N=Ph$. Here $P,H$ are integers,
$H^{1/20}\le\log P\le H^{1/10}$ and $H\to\infty$. With
$2\le z\le(\log\log\log H)^a$ for some fixed $a>0$ consider
\[
       C(x)=\sum_{P\le p<2P} w_p C_p(x)\qquad (x\in[N]),
\]
where $[N]=\{0,\ldots,N-1\}$, the weights are nonnegative
and sum to one over primes, and the maximum weight is
at most $e^z$ divided by the number of primes in the band.
If each $C_p(b+pt)$ has cost one in $t$ on its indicated
range, $C$ has a cost one approximant on $[N]$ with normalized
$L^2$ error at most $e^{-z}$. This preserves the original
manifolds and observables. In Parts~\ref{app:part:C}--\ref{app:part:D} the two lengths
$H,h$ here are denoted by $H_0,H$.

\section{Parameters and one change of scale}

Choose a fixed $0<c<\min(1/10,a)$ and put
\[
  \kappa=c/100,\qquad z=(\log\log\log H)^c,\qquad
  \delta=\delta(H)=(\log\log\log H)^{-\kappa},\qquad \eta=\delta^4 .
\]
Thus $z=\delta^{-100}$. Suppose
\begin{equation}\label{app:B:small}
 H\le 2R^{12},\qquad
 \tfrac12 H^{1/15}\le\ell\le 3H^{1/15},\qquad
 \mathcal K=[H^{29/400},H^{19/240}]\cap\Z
\end{equation}
with $\ell$ an integer. Put $H'=2^\ell H$, $X'=2^\ell X$.

The argument works for a sequence $f$ satisfying
\begin{equation}\label{app:B:f}
 \|\one_{I(Z,4)} f\|\le 10\quad (Z\ge1),\qquad
 f(pn)=-f(n)\quad(p\le\exp(R^{.97}),\ n\ge1)
\end{equation}
where $p$ denotes a prime. This permits marking some larger
prime divisors at the outset. We specify these marks in
Part~\ref{app:part:E}.

\begin{theorem}\label{app:B:step}
For $f$ as in \eqref{app:B:f} and $1\le s\le2$, uniformly as
$H\to\infty$,
\begin{equation}\label{app:B:step1}
 b_f(X,H,s)\ge\delta
 \quad\Longrightarrow\quad
 b_f(X',H',s+10^5\delta^2)\ge e^{-z/2}\ge\delta(H').
\end{equation}
\end{theorem}

\section{Two bands and simultaneous removal of their marks}

Take $k\in\mathcal K$ and use the two bands $j=k,k-\ell$.
Put
\[
 \cP_j=\{p\in\mathbb P:2^j\le p<2^{j+\eta}\},\qquad
 V_j=\sum_{p\in\cP_j}1/p,\qquad w_{j,p}=\frac1{pV_j},\qquad
 \nu_j(n)=V_j^{-1}\sum_{p\in\cP_j}\one_{p\mid n}.
\]
Here $\ell=o(k)$, $H^{1/20}\le\log P\le H^{1/10}$
for $P=2^k$, and both bands lie below
$\exp(R^{.97})<\sqrt L$ eventually since $k\ll R^{19/20}$.
All prime residues used below fit in a product of size
$X^{o(1)}$. By the prime number theorem with its classical error, $V_j\asymp\eta/k$
uniformly and $V_j\ge H^{-1/10}$. Write
\[
  S_0=\eta\sum_{k\in\mathcal K}\frac1k .
\]
We have $S_0\asymp\eta\log H$, so
\begin{equation}\label{app:B:available}
                  S_0\ge e^{10z}
\end{equation}
eventually.
For a sequence $C$ write
\[
        U_j C(m)=-\sum_{p\in\cP_j}w_{j,p}C(pm).
\]
The upper level $(Y,N)=(2^k X,2^k H)$ is common to the
two lower levels $(X,H)$ and $(X',H')$. The appropriate
$U_j$ takes an upper test of cost $K$ to a lower test
of cost at most $3K$ since the image of a lower block meets
at most three upper blocks. A support in $I(Y,s)$ goes to
$I(X,s+\eta)$ or $I(X',s+\eta)$, respectively.

\begin{lemma}\label{app:B:remove}
There is a $k$ in the indicated range such that for
$j=k,k-\ell$ at either lower level $(Z,h)$ and every
cost $K$ test $D$ there supported on $I(Z,4)$,
\[
     |\ip{f(\nu_j-1)}{D}|\le KS_0^{-1/4}.
\]
In particular for any upper test $C$ of cost $K$ supported
on $I(Y,3)$,
\begin{equation}\label{app:B:match}
  |\ip{f}{U_k C}-\ip{f}{U_{k-\ell} C}|
                 \le 6KS_0^{-1/4}.
\end{equation}
\end{lemma}

\begin{proof}
For each fixed lower level and either choice $j=k$ or $k-\ell$,
the bands as $k$ varies are disjoint. We give quantitative
details of the large sieve argument. Uniformly for cost one
tests $D$ on these supports and distinct bands $i,j$ of this
family,
\begin{equation}\label{app:B:single}
 \left|\sum_n(\nu_j(n)-1) D(n)/n\right|
 +\left|\sum_n(\nu_j(n)\nu_i(n)-1)D(n)/n\right|\ll H^{-1/10}.
\end{equation}
Indeed, on an aligned block $u+[h]$ the residues
$r_p=-u\bmod p$ can be replaced together by independent uniform
ones when sampling the blocks with probability proportional to
$h/u$. This holds with pointwise density error $X^{-1+o(1)}$
by the Chinese remainder theorem and partial summation, since
$h$ is smaller than all the primes. We can freeze $1/n$ at
$1/u$ with a negligible error using the total masses of the
weights. Put $B_j(x)=\sum_{p\in\cP_j}\one_{r_p=x}$ for $x<h$.
In the independent model each prime puts at most one point in
the block and $\E B_j(x)=V_j$. Except with probability
$O(h^{-20})$ the mass is $\le 2hV_j$ and
$\max_x B_j(x)\le 100\log h$, by the Bernoulli tail bounds.
For a fixed $|v|\le1$, Bernstein's inequality at tolerance
$H^{-1/8}$ for the normalized sum
$\sum_x v(x) B_j(x)/(h V_j)$ gives an exponential tail in
$H^{-1/4}hV_j$. Conditional on a first band on the indicated
event, repeat this for an independent second band with
coefficients $v(x)B_j(x)$. Their bound is $100\log h$ and
the total variance is $O(h V_j V_i\log h)$. At the same
tolerance for the double average this gives an exponential
tail in $H^{-1/4}h V_j V_i/\log h$.
These estimates allow all waves at once using their polynomial
nets of mesh $h^{-2}$ in supremum norm. The normalized masses
have bounded second moments since
$\E B_j(x)B_j(y)\le V_j^2+\one_{x=y}V_j$ with independence
between bands. Hence the estimates pass to mean bounds on
the maxima, and then to all cost one tests by linearity.
This proves \eqref{app:B:single}.

Let $e_j$ be the supremum in the lemma for cost one.
Choose maximizing tests $D_j$. The vectors
$\sqrt{V_j}(\nu_j-1)D_j$ have bounded squared norms by counting
multiples, and pairwise inner products
$O(H^{-1/10}\sqrt{V_iV_j})$ by \eqref{app:B:single}
applied to the fixed list of products of two waves, allowing
conjugation. These products have the same net property on
product manifolds and the mixtures still have cost at most one. Put
$S=\sum_k V_j\asymp S_0$. The Gram matrix bound gives
\[
               \sum_k V_j e_j^2\ll 1+H^{-1/10} S .
\]
Here we pair with $f$ restricted to $I(Z,4)$.
The weights for the two choices of $j$ are comparable.
Thus one can select $k$ satisfying the four bounds. Finally
the disjointness of the two selected bands gives the exact identity
\[
       \ip{f\nu_{k-\ell}}{U_k C}
       =\ip{f\nu_k\nu_{k-\ell}}{C}
       =\ip{f\nu_{k}}{U_{k-\ell} C}
\]
by substitution and \eqref{app:B:f}. Apply the four bounds to obtain \eqref{app:B:match}.
\end{proof}

\section{Conditioning a family of prime rows}\label{app:sec:condition}

We give the probabilistic argument in a form that applies
both here and in Part~\ref{app:part:E}. At the shortest lengths a typical
pair of rows has no intersection. When they do intersect,
the normalization of their inner product can be large.
We keep that factor in the information estimate.

Let $N\ge P\ge2$. Take a set $\mathcal P$ of $M$ primes
in $[P,2P)$ with nonnegative weights $w_p\ll 1/M$ of sum
one. On a finite probability space let
$Y_p=(b_p,a_p)$ be a label consisting of a residue
$b_p\in[p]$ and a complex word $a_p$ indexed by $[\,\lceil N/p\rceil\,]$,
with entries of modulus at most $K$. Suppose the joint
law of all $b_p$ has density between $1-\chi$ and $1+\chi$
against independent uniform residues. No hypothesis of
independence is made on the words. All entropies are in nats.
Suppose $\Ent(Y_p)\le D_0$ with $D_0\ge1$. On $[N]$ put
\[
 \begin{aligned}
 K_p(x)&=p\one_{x\equiv b_p\bmod p},&
 B_p(x)&=K_p(x)a_p(\lfloor x/p\rfloor),\\
 \nu&=\sum_p w_p K_p ,&
 B&=\sum_p w_p B_p .
 \end{aligned}
\]
Here $\langle\ ,\ \rangle_N$ and $\|\cdot\|_N$ denote
the pairing and the $L^2$ norm with uniform measure on
$[N]$. Set
\[
              A_*=1+4P^2/N,\qquad
              \varepsilon=D_0\sqrt{A_*/M}+\chi .
\]

\begin{lemma}\label{app:B:rows}
Suppose $\varepsilon\le1$. There is a finite label $\omega$
such that, putting
\begin{equation}\label{app:B:conditional}
 C(x)=\sum_p w_p C_p(x),\qquad
 C_p(x)=\E[a_p(\lfloor x/p\rfloor)\mid
                  \omega,\, b_p=x\bmod p]
\end{equation}
with zero on null events, we have
\begin{align}
 \E\|C\|_N^2
  &=\sum_{p\ne q}w_pw_q \E\langle B_p,B_q\rangle_N
                 +O(K^2\varepsilon^{1/4}), \label{app:B:rowpairs}\\
 |\E\langle B-C,Z\rangle_N|
  &\ll K\|Z\|_\infty\sqrt\varepsilon,\label{app:B:rowadj}\\
 |\E\langle\nu-1,Z\rangle_N|
  &\ll \|Z\|_\infty\sqrt\varepsilon. \label{app:B:rowmark}
\end{align}
The last two estimates hold simultaneously for all random
words $Z$ on $[N]$ with $\Ent(Z\mid\omega)\le D_0$.
In particular they hold for every function of $\omega$,
and for every word of entropy at most $D_0$ chosen after
the conditioning label is fixed.
\end{lemma}

\begin{proof}
Choose $\omega$ to minimize
\[
       \sum_p w_p\Ent(Y_p\mid\omega)+\theta\Ent(\omega),
                     \qquad \theta=(MA_*)^{-1/2}
\]
over all partitions of the probability space. Comparison
with the trivial label gives $\Ent(\omega)\le D_0/\theta$.
Comparison with the joint label $(\omega,Z)$ gives
\begin{equation}\label{app:B:infodrop}
          \sum_p w_p I(Y_p;Z\mid\omega)
                               \le\theta\Ent(Z\mid\omega)
\end{equation}
for every finite observation $Z$, where $I$ denotes
conditional mutual information. In particular,
\begin{align}
 \sum_p w_p\E_\omega
      \KL(\mathcal L(b_p\mid\omega)\Vert{\rm Unif}_p)
        &\ll\varepsilon,\label{app:B:res}\\
 A_*\sum_{p,q}w_pw_q I(Y_p;Y_q\mid\omega)
        &\le\varepsilon.\label{app:B:pair}
\end{align}
For \eqref{app:B:res}, the sum without weights is at most
the joint entropy deficit by conditional subadditivity.
The original joint deficit is $\le\log(1+\chi)$ by the
density bound. Conditioning adds at most $\Ent(\omega)$.
Now use $w_p\ll1/M$. For \eqref{app:B:pair} use
\eqref{app:B:infodrop} with $Z=Y_q$.

For each $\omega$ consider an auxiliary sampling of
independent labels. Use a uniform residue for each, then
the actual conditional word law given $\omega,b_p$,
using the zero word on a null event. The mean of $B_p$
is now precisely $C_p$ and the mean of $K_p$ is one.
For each fixed row, the mass $\E_{x\in[N]}K_p(x)$
is at most $1+p/N\le3$ for every residue. Thus a change
in label law of total variation $v$ costs
$O(K\|Z\|_\infty v)$ in the pairing against a fixed $Z$.
Conditional on $\omega$, first make $Y_p$ independent
of the test word $Z$ using its actual conditional marginal,
then replace its residue distribution by the uniform one.
The mean total variation costs, averaged also over $p$,
are $O(\sqrt{\theta D_0})$ and $O(\sqrt\varepsilon)$
by \eqref{app:B:infodrop}, \eqref{app:B:res} and Pinsker's
inequality. This proves \eqref{app:B:rowadj} and, with
unit entries in the row, \eqref{app:B:rowmark}.

It remains to compare pairs of distinct rows. For arbitrary
residues the normalized overlap satisfies
\[
      L_{pq}=\E_{x\in[N]} K_p(x)K_q(x)
                  \le1+pq/N\le A_* \quad(p\ne q).
\]
Its expectation in either uniform residue with the other
one fixed is at most three. Furthermore
\[
       \E\left(\sum_{q\ne p}w_q L_{pq}\right)^2
                                      \ll 1+A_*/M\ll1 .
\]
Indeed use the joint density bound and condition on $b_p$
in the uniform model. For the diagonal use
$L_{pq}^2\le A_*L_{pq}$, and for the other terms use
conditional independence.

At fixed $\omega$ call a residue bad if its conditional
probability exceeds $2/p$. The mean probability of bad
residues under the original and auxiliary marginals is
$O(\sqrt\varepsilon)$ by \eqref{app:B:res} and Pinsker.
In the original law all terms incident to such residues
cost $O(K^2\varepsilon^{1/4})$ by Cauchy--Schwarz and
the last second moment estimate. In the auxiliary law
the single-row mean bound suffices.

For $p\ne q$, let $\mu$ be the joint distribution given
$\omega$ and $\rho$ the product of the two actual conditional
marginals. On the set $E$ of two good residues,
Cauchy--Schwarz and the squared Hellinger distance bound give
\[
 \int_E L_{pq}|d\mu-d\rho|
 \le
 \left(\int_E L_{pq}\,d(\mu+\rho)\right)^{1/2}
             \big(2A_*\,\KL(\mu\Vert\rho)\big)^{1/2}.
\]
Indeed factor the difference of densities into the sum
and difference of their square roots. The first squared
factor has bounded mean over $\omega,p,q$, since on the
good residues the product density is at most four times
the uniform one. The second has mean square
$O(\varepsilon)$ by \eqref{app:B:pair}. Finally replace
each retained marginal by the corresponding uniform-residue
law. The mean cost with weight $L_{pq}$ is
$O(\sqrt\varepsilon)$ by \eqref{app:B:res}, using the
single-row mean bound and the density bound two on the
other residue. Hence the entire off-diagonal sum changes
by $O(K^2\varepsilon^{1/4})$. In the auxiliary law the
pairings factor given $\omega$, so adding the diagonal
of the conditional means costs $O(K^2/M)$ and gives
$\E\|C\|_N^2$. This proves \eqref{app:B:rowpairs}.
\end{proof}

\section{A single estimate for raising the length}\label{app:sec:raise}

We keep the base length $H\to\infty$ and allow the current
length to be $h=HP^i$ for any bounded integer $i\ge0$.
Here $P$ is an integer with
\[
    H^{1/20}\le\log P\le H^{1/10},\qquad
    P\le\sqrt{\log Z}.
\]
Take $N=Ph$, $Y=PZ$, and a set $\cP$ of $M$ primes in
$(P,2^\xi P)$ with $e^{-z/2}\le\xi\le1$. Use nonnegative
weights $w_p$ of sum one with $w_p\ll 1/M$ and
$w_p\le e^z/\#\{p\in[P,2P):p\text{ prime}\}$. Write
\[
     U A(m)=-\sum_{p\in\cP}w_p A(pm),\qquad
            \nu(n)=\sum_{p\in\cP} w_p p\one_{p\mid n}.
\]
Use harmonic norms $\|\cdot\|$ on sequences.
The same operation $U$ is applied to tests at both lengths.
It takes upper tests of cost $K$ at length $N$ to lower
tests of cost at most $3K$ at length $h$, by the block
splitting argument above.

\begin{lemma}\label{app:B:raise}
Let $A$ have cost $K$ at length $h$, $1\le K\le e^{\sqrt z}$,
and support in $I(Z,s)$, $1\le s\le 3$. Put $v=\|U A\|$.
There is a $C$ of cost at most $2K$ at length $N$,
supported in $I(Y,s+2\xi)$, such that
\begin{equation}\label{app:B:raisebound}
 \left|\|C\|^2-v^2\right|
 +\left|\ip{A}{U C}-v^2\right|
 +\max(0,\|U C\|^2-v^2)\le e^{-z/2}.
\end{equation}
In particular $v\le\|A\|+O(e^{-z/4})$.
\end{lemma}

\begin{proof}
Set
\[
  B_p(n)=-p\one_{p\mid n}A(n/p),\qquad B=\sum_p w_p B_p .
\]
In harmonic measure, substitution gives
\begin{equation}\label{app:B:off}
  \ip A{UC}=\ip B C,\qquad
  \ip{B_p}{B_q}=\sum_{m\ge1} A(qm)\overline{A(pm)}/m
                       \quad(p\ne q).
\end{equation}
Consequently the sum of the second pairings with weights
$w_pw_q$ is $v^2+O(K^2/M)$ since only the diagonal of
$\|U A\|^2$ is missing. Each term on its diagonal before
weighting is $O(K^2)$ by the bounded harmonic mass of the support.

First round $A$ within $H^{-1/100}$ in supremum norm on
each lower block, preserving the cost and support. We can use
a single dictionary with logarithmic size at most $H^{23/100}$.
Indeed sample $O(K^2 H^{1/50}\log(2h))$ waves or zeros
from the mixture for $A/K$ and use Hoeffding's inequality
at the $h$ points. Use a wave net of mesh $h^{-3}$ and
include all interval cuts. The logarithm of its size is
$O(\log(2h))=O(H^{1/10})$. This gives the claimed bound
since $K=H^{o(1)}$. The rounding changes $v^2$ and the
first pairing in \eqref{app:B:off} with any $C$ of the claimed
cost and support by $O(K H^{-1/100})$. Hence use this rounded
$A$ until the end of the proof.

Sample all aligned upper block starts $y$ such that
$y+[N]$ meets $I(Y,s+\xi)$, with probabilities proportional
to $N/y$. These blocks contain the support of $B$ and lie
in $I(Y,s+2\xi)$ since $h/Z=o(\xi)$. The weight sum
$\sum_y N/y$ is bounded above and below by positive constants.
Freezing $1/n$ at $1/y$ on each block costs $Z^{-1+o(1)}$ in
the pairings here, since $P,N,K=Z^{o(1)}$. Thus we can use
uniform averages on each block and restore the weight sum.
Use the labels
\[
   b_p=-y\bmod p\in[p],\qquad
   a_p(t)=-A((y+b_p)/p+t)\quad(0\le t<\lceil N/p\rceil).
\]
Then $B_p(y+x)=p\one_{x\equiv b_p\bmod p}\,a_p(\lfloor x/p\rfloor)$.
Each row meets at most two lower blocks, so it has cost
at most $2K$ and the whole label including offset and residue
has entropy at most $D_0=H^{24/100}$. All $p\in\cP$ are
coprime to $N=HP^{i+1}$, since $p>P>H$. The joint residue
law has density $1+O(Z^{-1+o(1)})$ against independent uniforms
by the Chinese remainder theorem and partial summation, since
$\prod_{p\in\cP} p=Z^{o(1)}$.

Apply Lemma~\ref{app:B:rows}. We have $M\gg e^{-z}P/\log P$
and $A_*\le 1+4P/H$, so $\varepsilon\ll H^{-1/5}$.
Write $C_0$ for its conditional mean on the sampled blocks,
zero elsewhere. Restoring the harmonic mass in
\eqref{app:B:rowpairs} gives
\[
    \|C_0\|^2=v^2+O(K^2\varepsilon^{1/4}+K^2/M+Z^{-1+o(1)}).
\]
Each $C_{0,p}(b+pt)$ in the representation \eqref{app:B:conditional}
has cost at most $2K$ by convexity on the indicated range of $t$.
Use the approximation input with base length $H$ and current
length $h$ on $C_0/(2K)$, once for each conditioning label.
After rescaling we obtain $C$ of cost at most $2K$ with
$\|C-C_0\|\ll K e^{-z}$. Use zero on the other blocks.
Both $C$ and $|C|^2$ in block coordinates are determined by
the label. Thus \eqref{app:B:rowadj} and \eqref{app:B:rowmark} give
\[
  \ip{B}{C}=\ip{C_0}{C}+O(E),\qquad
  \|UC\|^2\le\sum_n\nu(n)|C(n)|^2/n=\|C\|^2+O(E)
\]
with $E=K^2\sqrt\varepsilon+Z^{-1+o(1)}$.
Here the inequality is Jensen's inequality followed by substitution.
These estimates give \eqref{app:B:raisebound} after undoing the rounding.
Finally \eqref{app:B:raisebound} gives
$0\le\|A-UC\|^2\le\|A\|^2-v^2+O(e^{-z/2})$,
proving the last assertion.
\end{proof}

\section{Keeping a correlation while decreasing the norm}

\begin{proof}[Proof of Theorem~\ref{app:B:step}]
Fix $k$ given by Lemma~\ref{app:B:remove}. Take $P=2^k$,
$\xi=\eta$, $Z=X$, $\cP=\cP_k$ and $U=U_k$. These weights
satisfy the hypotheses in Section~\ref{app:sec:raise} since
their maximum is $O(1/\eta)$ times the uniform weight on
the full dyadic band. Here $h=H$.

Start with a test $A$ of cost one, supported on $I(X,s)$,
with $\Re\ip f A\ge.99\delta$. We have $\|A\|^2\le5$.
Suppose for contradiction the lower bound at length $H'$
fails. We work at length $H$, maintaining
\[
   \Re\ip f A\ge\delta/2,\qquad
   K\le e^{\sqrt z},\qquad
   \operatorname{supp}(A)\subseteq I(X,s_0),\quad s_0\le5/2 .
\]
Then by \eqref{app:B:f} and Lemma~\ref{app:B:remove},
\[
   \Re\ip f{UA}=\Re\ip{f\nu_k}A\ge\delta/3.
\]
The support of $UA$ is contained in $I(X/P,4)$, so
$\|UA\|\ge\delta/30$. Take $C$ given by Lemma~\ref{app:B:raise}
and replace $A$ by $A-UC$. Its squared norm decreases
by at least $\delta^2/1000$, by \eqref{app:B:raisebound}.
As long as $s_0+3\eta\le s+10^5\delta^2$, $U_{k-\ell} C$
is supported in the target range at length $H'$. Since
its cost there is at most $6K$, \eqref{app:B:match} and the
assumed failure give
\[
  |\ip f{UC}|\le|\ip f{U_{k-\ell}C}|+12K S_0^{-1/4}
                   \le 6K e^{-z/2}+12K S_0^{-1/4}\le e^{-z/3}.
\]
Thus we can perform $\lceil 6000\delta^{-2}\rceil$ steps.
Indeed each one increases the support radius by at most
$3\eta$, multiplies the cost bound by at most seven, and
changes the pairing by at most $e^{-z/3}$. The cumulative
support enlargement is $\le 10^5\delta^2$, the logarithmic cost
is $O(\delta^{-2})=o(\sqrt z)$ and the loss in pairing is
$o(\delta)$. The squared norm would now be negative.
Finally $z=o(\log\log\log\log H')$ since
$\log H'\gg H^{1/15}$, proving the last inequality of
\eqref{app:B:step1}.
\end{proof}

\clearpage
\part{Detecting a large average on prime progressions}\label{app:part:C}
Write $[m]=\{0,\ldots,m-1\}$, $N=PH$ and
$\cP=[P,2P)\cap\mathbb P$. For integers $P,H_0,j_0$ use
\begin{equation}\label{app:C:sizes}
 H=H_0P^{j_0},\quad j_0\ge0,\quad
 H_0^{1/20}\le\log P\le H_0^{1/5},\quad H_0\to\infty .
\end{equation}
Norms and pairings on intervals use probability
measure. We need a test of possibly high but fixed degree
which detects a large average of local nilsequences. The
degree in this intermediate step may be very large.
Part~\ref{app:part:D} returns to the original manifolds and bounds.

A word of degree $d$ and parameter $r$ is $F(g(i)\Gamma)$,
where $G/\Gamma$ is a filtered nilmanifold of degree at
most $d$, dimension at most $r$ and complexity at most $e^r$
in the conventions of \cite{LSS}, $g$ is a polynomial sequence
for this filtration, $|F|\le1$ and $\Lip(F)\le e^r$.
Throughout $d\ge1$ is fixed.
Call $C:[N]\to\mathbb C$ an average of local words if
\begin{equation}\label{app:C:type}
   C(n)=\E_{p\in\cP} C_p(n),\qquad
   C_p(b+pi)=\sum_\nu a_{p,b,\nu}\one_{I_{p,b,\nu}}(i)
                                      U_{p,b,\nu}(i)
\end{equation}
for $b\in[p]$, $0\le b+pi<N$. The $U_{p,b,\nu}$ are words
of degree $d$ and parameter $r$, the $I_{p,b,\nu}$ are
intervals, and $\sum_\nu |a_{p,b,\nu}|\le1$ separately
for every $p,b$. Integral mixtures are permitted. Neither
the nilmanifold nor the polynomial sequence need be shared
among the words.

\paragraph{Quantitative conventions.}
For $u=r\ge2$ let $\qbig$ mean a
quantity bounded by $u^{O(1)}$ and $\qcost$ one bounded
by $\exp(u^{O(1)})$. Bounds of either type may vary at
each occurrence. The exponents may depend on fixed degrees.
Dimension bounds are of type $\qbig$, and complexity, height,
Lipschitz and inverse correlation bounds are of type
$\qcost$. The relation $\qcost^{\qbig}\le\qcost$ is used
with this convention. In all applications $u\le(\log\log H_0)^c$
for a sufficiently small fixed $c$ and every bound of type
$\qcost$ used satisfies $\qcost\le(\log H_0)^{o(1)}$.

We will use repeatedly the rationality and metric estimates
of \cite[Appendix B]{L} and \cite[Section 3]{LSS}. With these bounds,
products of a fixed number of groups, rational subgroups,
quotients by rational normal subgroups and changes between
Mal'cev and exponential coordinates preserve the bounds
of the indicated types. For the subgroups and quotients
the defining rational spaces must have heights $\le\qcost$.
For clarity, rational linear operations in dimension
$\le\qbig$, including intersections, images and rational
sections, have this cost by minors and clearing denominators.
In a fixed degree, the Baker--Campbell--Hausdorff formula
has bounded length and each coordinate polynomial has at
most $\qbig$ coefficients. Thus the resulting rational
coordinate polynomials have a common denominator $\le\qcost$.
Within this part all uses of these rules involve a bounded number of successive
operations depending only on the fixed degrees.

\section{Two elementary consequences of prime uniformity}

For $w\ge2$ use
$\Lambda_w(n)=\prod_{p<w}(1-1/p)^{-1}\one_{(n,\prod_{p<w}p)=1}$.
Here and below the products are over primes. For each fixed
$s\ge2$, \cite[Theorem 1.4]{TT} gives
\begin{equation}\label{app:C:prime}
 \|\Lambda-\Lambda_w\|_{U^s([P,2P))}
                  \ll_s(\log\log P)^{-c_s}+w^{-c_s},
            \qquad 2\le w\le\exp((\log(P/2))^{1/10}).
\end{equation}
Use the two corresponding prefix
estimates, zero extended to a common cyclic group of order
a sufficiently large fixed multiple of $P$, and subtract.
The interval Gowers norm is the norm after zero extension
divided by the norm of the interval indicator. The latter
norm is bounded below for intervals of fixed positive
proportion when the group is sufficiently large to avoid
wraparound of supported cubes.

The error in \eqref{app:C:prime} can be taken smaller than any
specified $\exp(-r^C)$ for fixed $C$ by choosing $w$ of
type $\qcost$ sufficiently large and decreasing $c$.
Indeed $\log\log P\gg\log H_0$, and
$\exp(r^C)=(\log H_0)^{o(1)}$ once $cC<1$. We
use $\Lambda_w\ll\log(2w)$ by Mertens' theorem. In bounded
averages the normalized prime sum can be replaced by
$P^{-1}\sum_{P\le n<2P}\Lambda(n)$ with error
$O(1/\log P)$ by the prime number theorem. In particular
all the losses of type $\qcost$ in this replacement are harmless.

\begin{lemma}\label{app:C:prime-recurrence}
Let $j\ge1$ be fixed. If
\[
          \|\alpha p^j\|_\T\le \eta
   \quad\text{for a fraction at least }\zeta\text{ of }\cP,
   \qquad \zeta\ge\qcost^{-1},\qquad 0<\eta\le H^{-1/2},
\]
then there is an integer $1\le b\le\qcost$ such that
$\|b\alpha\|_\T\le\qcost\,\eta/P^j$.
\end{lemma}
\begin{proof}
Decrease $\zeta$ if needed so $\zeta\le1/4$.
Use \eqref{app:C:prime} with $s=j+1$ and $w$ so the error is
at most $\zeta/100$. Take a triangular cutoff
$\Phi(t)=(1-\|t\|_\T/u)_+$ with
$u=c\zeta^2/\log(2w)$ and sufficiently small absolute $c$.
It is at least $1/2$ when $\|t\|_\T\le\eta$ for large $H$.
Its Fourier coefficients are nonnegative with sum one.
The normalized pairing of $\Lambda-\Lambda_w$ with each
$e(k\alpha n^j)$ is bounded by a fixed constant depending
only on $j$ times the error in \eqref{app:C:prime}. For this,
multiply the zero extension of $\Lambda-\Lambda_w$ by the
polynomial phase on its support. Supported cubes of dimension
$j+1$ have unchanged products, so the mean bound follows
from the Gowers norm. Increase $w$ in the initial choice
for this fixed constant. It follows that
\[
        \frac1P\sum_{P\le n<2P}\Lambda_w(n)\Phi(\alpha n^j)
                 \gg\zeta.
\]
Thus $\|\alpha n^j\|_\T\le u$ for a fraction
$\gg\zeta/\log(2w)$ of the integers there. By the choice
of $c$, on the prefix of length $2P$ the arc has length
$2u$ at most half the guaranteed fraction of visits.
Thus \cite[Lemma 4.5]{GT} applies. Taking the leading coefficient, and clearing $j!$
if necessary, gives $1\le b\le\qcost$ with
$t=P^j(b\alpha-a_0)$ of size $\le\qcost$ for some integer $a_0$.

If $t\ne0$, the subset of $[1,2]$ on which
$\|t x^j\|_\T\le b\eta$ consists of $O_j(1+|t|)$ intervals
of total length $O_j(b\eta(1+1/|t|))$, by monotonicity
and the derivative lower bound. The prime number theorem
on $[P,2P]$, with the usual error $O(P/(\log P)^3)$ on
each subinterval, shows that
$\zeta\ll_j b\eta(1+1/|t|)+o(\zeta)$.
Indeed the total number of intervals is at most $\qcost$.
This gives $|t|\le\qcost\eta$, also valid for $t=0$.
\end{proof}

\section{A witness of bounded degree}

In this section take $u=r$. We need the following elementary
quantitative direction of the inverse theorem.

\begin{lemma}\label{app:C:direct}
Let $U$ be a word of fixed degree $d$ and parameter at most
$\qbig$, and $I\subset[m]$ an interval. If $|v|\le1$ and
$|\ip{v}{\one_I U}|\ge\delta\ge\qcost^{-1}$ on $[m]$,
then $\|v\|_{U^{d+1}([m])}\ge\qcost^{-1}$.
\end{lemma}
\begin{proof}
Write $s=d+1$. We give details on the dependence of cube
completion on dimension. View a cube of $G$ as a tuple
$(x_\omega)_{\omega\in\{0,1\}^s}$. The filtered cube subgroup
is generated by configurations taking a value $a_S\in G_{|S|}$
on the upper face $\omega_i=1$ for $i\in S$, and the identity
elsewhere, for all $S\subseteq\{1,\ldots,s\}$. This includes
the whole cube for $S=\varnothing$. Each element is a product
of these face configurations in a fixed order of increasing
cardinality, with unique $a_S$. Indeed two face factors have
commutator on the face indexed by their union, with the
required filtration level. Equivalently in logarithmic
coordinates the sum of the corresponding face subspaces
is a Lie subalgebra, and solving for the factors in order
of increasing cardinality is triangular. The factor on
the full set is trivial since $G_s=1$.
The cubes $(g(x+\omega\cdot h))_\omega$ of any polynomial
sequence belong to this subgroup. For example expand
$\log g(t)$ as a polynomial with coefficient of order $j$
in $\log G_j$. The coefficient of the squarefree monomial
$\prod_{i\in S}\omega_i$ on the Boolean cube then lies in
$\log G_{|S|}$.

Delete the last vertex $(1,\ldots,1)$. The projection is an
isomorphism to a rational subgroup of $G^{2^s-1}$ by the same
triangular description, with rational data of height
$\le\qcost$. Moreover a tuple of lattice elements there
lifts to a tuple of lattice elements, by solving each
$a_S$ as a product of lattice elements. The map restoring
the last coordinate is therefore well defined on this
subgroup modulo its ambient lattice. Its Lipschitz constant
in the ambient product metric is $\le\qcost$. Indeed it
is induced by a group homomorphism with rational differential
of height $\le\qcost$ on the projected subgroup.
Here are details of the quotient metric comparison
(cf.\ \cite[Lemma B.9]{L}). Choose representatives $x,y$ in a
fundamental region of the projected subgroup, with coordinates
bounded by $\qcost$. For ambient quotient distance less than
$\epsilon$ choose a lattice element $\gamma$ of the ambient
product with $d(x,y\gamma)<2\epsilon$. The coordinate
bounds show that $\log\gamma$ is within $\qcost\epsilon$
of $\log(y^{-1}x)$, which belongs to the rational Lie
subspace of the subgroup. Apply defining integral linear
forms of height $\le\qcost$. Their values on $\log\gamma$
have denominators $\le\qcost$ by the lattice coordinate formulas.
For $\epsilon$ below a suitable inverse bound they must vanish.
Thus $\gamma$ is in the subgroup lattice. The restoring
homomorphism takes it to a lattice element and is Lipschitz
with the required bound on these bounded coordinates. Larger
distances are handled by the diameter bound. This proves
the required quantitative cube completion.

Partition $G/\Gamma$ into at most $\qcost$ cells of diameter
$\le \delta/(100 L_0)$ with $L_0\ge1$ an upper bound of
type $\qcost$ for the Lipschitz constant of the completion
followed by $F$. Such a partition follows by meshing a
bounded Mal'cev fundamental domain and using \cite[Appendix B]{L}.
Thus $U(x+\sum h_i)$, on cubes of the polynomial orbit, is
approximated to $\delta/50$ by a sum of $\le\qcost$ products
of $1$-bounded functions of the other vertices separately.
Choose one completion value for each occupied tuple of cells
and multiply by its cell indicators.

To apply Gowers--Cauchy--Schwarz, work on a cyclic group of
order $L=2^{s+5}m$ and zero extend $v$. Use the last vertex
as the free variable, taking each $h_i$ as the difference
of two independent uniform integers in $[m_0]$ with
$m_0=\max(1,\lfloor\delta m/(100s)\rfloor)$.
On the support of $v$ all other vertices then have integer
representatives in $[-m,2m]$. Use the orbit at those
representatives, so completion is valid also near the
endpoints. The step densities have Fourier $\ell^1$ norm
$L/m_0\le\qcost$. Replace $\one_I$ at the last vertex by
its average under translations in $[m_0]$, costing at most
$\delta/30$ on $[m]$. The averaged indicator has Fourier
$\ell^1$ norm $\le (m/m_0)^{1/2}$ by Parseval and
Cauchy--Schwarz. Expand these densities and the indicator
in characters. Each character can be placed as linear
twists on cube vertices, and such twists do not change
the $U^s$ norm. Applying Gowers--Cauchy--Schwarz to every
product gives $\delta\ll_s\qcost\|v\|_{U^s([m])}$, as claimed.
\end{proof}

\clearpage
\section{Combining coprime progression steps}\label{app:sec:combine}

We give a direct proof of the following concatenation estimate,
in the spirit of \cite[Section 6]{KKL}. We use it for the original
prime steps when $j_0\ge1$. When $j_0=0$, we first interchange
two families of primes and apply the lemma to the auxiliary steps.

\begin{lemma}\label{app:join}
Fix $s\ge2$ and put $D=2^s-1$. Let $\mathcal P$ consist
of $M$ pairwise coprime integers in $[P,2P)$, $P\ge2$,
and let $N\ge4P$. For $p\in\mathcal P$ and $a\in[p]$ put
$L_{p,a}=\#\{i\ge0:a+pi<N\}$.
If $|f|\le1$ on $[N]$, then for some $C_s>0$,
\begin{equation}\label{app:join:eq}
 \left(\E_{p\in\mathcal P}\E_{a\in[p]}
       \|i\mapsto f(a+pi)\|_{U^s([L_{p,a}])}^{2^s}\right)^{C_s}
   \ll_s \|f\|_{U^D([N])}^{2^D}+\frac{1}{M}+\frac{P^2}{N}.
\end{equation}
\end{lemma}
\begin{proof}
Write $\delta$ for the average in parentheses, which we
may suppose positive. Take $G=\Z/L\Z$ with $L=\lceil AN\rceil$,
where $A\ge10$ will be a sufficiently large constant depending
on $s$ times $\delta^{-1}$. Extend $f$ by zero.
For $p\in\mathcal P$ write $Q_p$ for the elements whose
representatives in $[L]$ are multiples of $p$. Let $\mu_p$
be the law of the difference of two independent uniform
draws from $Q_p$. For $p\ne q$,
\begin{equation}\label{app:join:crt}
          (\mu_p*\mu_q)(t)=\frac{1+O(P^2/L)}{L}
                    \qquad(t\in G).
\end{equation}
Indeed, fix $t\in[L]$ and count representatives
$x\in Q_p$ with $x-t\bmod L$ in $Q_q$. Split at $t$.
In each of the two intervals the count is its length
divided by $pq$, up to $O(1)$, by coprimality.
Since $|Q_p|=L/p+O(1)$, the difference of one sample
from $Q_p$ and one from $Q_q$ already has the asserted
density. Convolution with its reflection preserves the
estimate.

For a tuple $\mathcal H$ of symbols $p$ or $G$, let
$B_{\mathcal H}(g)$ denote the alternating cube average
of $g$ with uniform origin in $G$ and independent steps
with laws $\mu_p$ or uniform on $G$, respectively.
Superscripts denote repetition. Each average is nonnegative,
by averaging one step as a difference of two independent
draws. For functions of modulus at most one at the vertices
of a $t$-cube, the absolute average is at most
$B_{\mathcal H}(g)^{1/2^t}$ when $g$ occupies the origin.
Indeed, take the vertices in the form
$x+\sum_j v_j^{\omega_j}$ for independent uniform
$v_j^0,v_j^1$ in the corresponding sets $Q_p$ or $G$
and an independent uniform $x$. Apply Cauchy--Schwarz
in succession to remove the factors using $v_j^1$,
doubling $v_j^0$ at step $j$.

Let $D_s(v)$ be the unnormalized sum over integer
$s$-cubes of the alternating products of a finitely
supported $v$. Define $f_{p,a}(i)=f(a+pi)$ for
$i\in[L_{p,a}]$ and $f_{p,a}(i)=0$ elsewhere on $\Z$.
Then
\[
 B_{p^s}(f)=
 \frac1L\left(\frac pL\right)^s
       \sum_{a<p}D_s(f_{p,a})
                   +O_s\big((N/L)^{s+2}\big).
\]
Indeed only steps with centered representatives $|h|<N$
can occur on supported cubes. On this range $\mu_p(h)$
is the sum of the probability of a difference $h$
in the integers and that of a difference wrapping by
$\pm L$. The first is
$(p/L)\one_{p\mid h}(1+O(N/L))$ by counting pairs.
The second has total mass $O((N/L)^2)$ on the range,
as the two draws must be near opposite ends of $[L]$.
The total mass on the range is $O(N/L)$.
The origin costs another $N/L$, giving the stated error.
On supported cubes the face identities hold in the integers
since $L\ge10N$. As
$D_s(\one_{[L_{p,a}]})\asymp_s (N/p)^{s+1}$, our choice
of $A$ gives $\E_p B_{p^s}(f)\gg_s\delta^{s+2}$.

For $|g|\le1$ and $t\ge1$ we claim
\begin{equation}\label{app:join:merge}
 \left(\E_p B_{p^t}(g)\right)^{2^{2t-1}}
       \le \E_{p,q}B_{p^{t-1},q^{t-1},G}(g)
                  +O(P^2/L+1/M).
\end{equation}
Here $p,q$ are independent and uniform on $\mathcal P$.
Apply Cauchy--Schwarz in the origin to remove $g(x)$,
doubling the label and all steps. For fixed $p,q$ and
fixed last steps $h,h'$ from $\mu_p,\mu_q$ the resulting
expression is a mixed cube average on the two remaining
families of $t-1$ steps. At the origin its function is
$\overline{g(x+h)}g(x+h')$. The other functions on vertices
using just one family are $\Delta_h g$ and
$\overline{\Delta_{h'} g}$, respectively, with
$\Delta_v g(x)=g(x)\overline{g(x+v)}$. Mixed vertices
carry the constant one. Apply the one-vertex inequality
and Jensen. Translating the origin by $h$ and using
invariance of the box average under conjugation gives
\[
 \left(\E_p B_{p^t}(g)\right)^{2^{2t-1}}
   \le \E_{p,q,h,h'}B_{p^{t-1},q^{t-1}}
                         (\Delta_{h'-h}g).
\]
For $t=1$ this follows directly after Cauchy--Schwarz,
interpreting the empty cube average as the mean and
taking the conjugate of the real expectation. The law
of $h'-h$ satisfies \eqref{app:join:crt} for $p\ne q$. The
probability of $p=q$ is $1/M$, proving \eqref{app:join:merge}.

The same replacement works in the presence of other
independent directions. Fix their labels and steps, apply
\eqref{app:join:merge} to their iterated difference of $f$,
then average back by Jensen. Thus each family of $t$
steps with the same label is replaced by two independent
families of $t-1$ steps and one uniform direction.
After $2^s-1$ replacements all the directions are uniform.
The exponents multiply and the errors add with bounded
factors depending only on $s$, since the averages are
in $[0,1]$. We obtain \eqref{app:join:eq} using
$\|f\|_{U^D(G)}\le\|f\|_{U^D([N])}$ by zero extension.
\end{proof}

\section{The witness on the full interval}
\begin{lemma}\label{app:C:high}
Let $|B|\le1$ on $[N]$ and suppose
$|\ip{B}{C}|\ge \qcost^{-1}$ for $C$ as in \eqref{app:C:type}.
Put $m=2^{d+1}$, and take $D=2^m-1$ if $j_0=0$ or
$D=m-1$ if $j_0\ge1$. Then
$\|B\|_{U^D([N])}\ge\qcost^{-1}$.
In particular $B$ correlates at level $\ge\qcost^{-1}$
with a word of degree at most $D-1$ and parameter $\le\qbig$.
\end{lemma}
\begin{proof}
By expanding $C$ and using $pH/N\le2$, a fraction
$\gg\eta$ of $(p,b)$ have a correlation of size $\ge\eta$
on $[H]$ between $i\mapsto B(b+pi)$ (zero extended) and
one local word times an interval, where $\eta\ge\qcost^{-1}$.
When $j_0\ge1$, Lemma~\ref{app:C:direct} already gives a
$U^{d+1}$ norm $\ge\qcost^{-1}$ on these progressions.
Restricting to their actual lengths can only increase the
normalized norms since the omitted entries vanish.
Apply Lemma~\ref{app:join} with $s=d+1$ to the given primes.
The errors are negligible since $P^2/N\le1/H_0$ and
$|\cP|\gg P/\log P$. This proves the claimed norm bound
in this case, and the final inverse theorem step below
gives the word.

Suppose now that $j_0=0$, so $H=H_0$.
Average on progressions $i=i_0+jt$ with $t\in[K]$,
$i_0\in[H]$, $j$ uniform over primes in $[J,2J)$ and $J=\lfloor\eta H/(20K)\rfloor$.
For any fixed $j$ this changes the average of the product
by at most $2jK/H\le\eta/5$, by zero extension.
For a fraction $\gg\eta$ of starts the correlation on
$[K]$ is $\ge\eta/2$. The word on $t$ is still of the same
degree and parameter. By Lemma~\ref{app:C:direct} and the
injection $(b,i_0)\mapsto x=b+pi_0$ for fixed $p$, this gives
\[
   \E_{p,j}\frac1N\sum_{x\in\Z}
       \|t\mapsto B(x+pjt)\|_{U^{d+1}([K])}^{m}\ge\qcost^{-1}.
\]
The lower bound is independent of $K$. Choose $K\le\qcost$
large enough that the proportion $O_d(1/K)$ of cubes having
a repeated vertex can be discarded. Thus there is a
pattern of $m$ distinct translates by multiples of $pj$
whose product average has magnitude $\ge\qcost^{-1}$.

To spell this out, the normalized Gowers power is the mean
over cubes contained in $[K]$, independent of $p,j,x$. On
expanding and choosing a cube with distinct vertices, translate
$x$ so the smallest vertex is zero. Thus for $m$ distinct
integers $c_i\in[K]$, one zero, and functions $f_i$ equal
to $f=B$ or its conjugate,
\begin{equation}\label{app:C:pattern}
 \left|\E_{p,j}\frac1N\sum_{x\in\Z}
                 \prod_{i=1}^m f_i(x+c_i pj)\right|\ge\qcost^{-1}.
\end{equation}
All terms here use zero extension of $B$.

\paragraph{Interchanging the auxiliary step and the prime.}
Set $M=\lceil N/J\rceil$, so $M/P\le\qcost$ and
$M\ge 20KP$. Write $x=b+j y$ with $b\in[j]$. Put
$v_{j,b}(y)=f(b+jy)$, supported in $[M]$, with $v_{j,b,i}$
defined from $f_i$ analogously. In \eqref{app:C:pattern} the inner
expression for fixed $j$ becomes $jM/N$ times the mean
over $b\in[j]$ of
\begin{equation}\label{app:C:linear}
       \E_{p\in\cP}\frac1M\sum_{y\in\Z}
                           \prod_i v_{j,b,i}(y+c_i p).
\end{equation}
Here $1\le jM/N\le3$.
Replace the prime average by the $\Lambda$ sum, then by
the $\Lambda_w$ sum, both divided by $P$ and restricted to
$[P,2P)$. The latter replacement costs
\[
 \ll (M/P)\|\Lambda-\Lambda_w\|_{U^m([P,2P))}.
\]
Indeed embed $p,y$ in a cyclic group of prime order
between $100M$ and $200M$, extending all functions by zero.
There is no wraparound since one $c_i=0$ and $2KP<M$.
The forms $p,y+c_1p,\ldots,y+c_mp$ are pairwise independent
over this field. The generalized von Neumann inequality by
$m$ Cauchy--Schwarz steps bounds the normalized two-variable
average by the $U^m$ norm of the function on $p$. The other
$m$ functions have supremum at most one. This argument
does not require a supremum bound on the distinguished
function. The normalization costs $O(M/P)$, and the cyclic
norm is at most its interval-normalized counterpart.
Choose $w\le\qcost$ so the errors are sufficiently small
compared to the lower bound in \eqref{app:C:pattern}, using \eqref{app:C:prime}.

Apply the same inequality to the $\Lambda_w$ expression
with one of the $m$ other forms distinguished, obtaining
the bound $\ll(M/P)\log(2w)\|v_{j,b}\|_{U^m([M])}$.
Averaging and taking powers gives
\begin{equation}\label{app:C:Um}
      \E_j\E_{b<j}\|v_{j,b}\|_{U^m([M])}^{2^m}\ge\qcost^{-1}.
\end{equation}

\paragraph{Combining the resulting progressions.}
Apply Lemma~\ref{app:join} with $s=m$ and the primes $j$ in
$[J,2J)$. Restricting $v_{j,b}$ from $[M]$ to its actual
progression interval can only increase the normalized norm
since the omitted values are zero. There are $H^{1-o(1)}$
such primes by the prime number theorem, and $J^2/N\le H/P$.
Thus both error terms are negligible compared to any fixed
power of the lower bound in \eqref{app:C:Um}. We obtain
$\|B\|_{U^D([N])}\ge\qcost^{-1}$.

Apply \cite[Theorem 1.2]{LSS} and rescale the observable to
modulus at most one to get the stated word.
\end{proof}

\clearpage
\part{Approximation on the original nilmanifolds}\label{app:part:D}
A local word on each residue class of each large prime may have its
own polynomial sequence and observable. We show that their average
can be approximated by a convex combination of words from exactly
the original list of filtered nilmanifolds, with the original
bounds on the observables. The main argument compares one local
word with a global word in the presence of a fixed test on a
possibly much larger nilmanifold. We induct on the dimension of
the kernel of the projection onto that larger group.

\section{Statement}

Write $[m]=\{0,\ldots,m-1\}$, $N=PH$ for integers $P,H$, and
$\cP=[P,2P)\cap\mathbb P$. In this part
\begin{equation}\label{app:D:sizes}
 H=H_0P^{j_0},\quad j_0\ge0,\quad
 H_0^{1/20}\le\log P\le H_0^{1/5},\quad H_0\to\infty
\end{equation}
with $H_0,j_0$ integers, as in \eqref{app:C:sizes}.
Give $[N]$ the uniform probability measure. Fix a finite list
of filtered nilmanifolds $G/\Gamma$ of bounded degree as in
\cite{LSS}. Each $G$ is connected and simply connected
and its filtration subgroups are connected.
Fix a common bound on the Lipschitz norms of the observables,
whose supremum norms we take to be at most one. A wave is
\[
           \one_I(n) F(g(n)\Gamma),
\]
where $I$ is an interval, $g$ is any polynomial sequence for the
given filtration and $F$ is one of the allowed observables.
The observable families may be arbitrary subsets of the indicated
Lipschitz balls. We allow constant phases multiplying the waves.
An average of cost $K$ is an element of $K$ times the closed
convex hull of waves and zero.

\begin{theorem}\label{app:D:main}
There is $c>0$ depending only on the fixed data such that the
following holds if $2\le r\le(\log\log\log H_0)^c$. Suppose
\[
    C(n)=\sum_{p\in\cP} w_p C_p(n),\qquad w_p\ge0,\quad
               \sum_p w_p=1,\qquad \max_p w_p\le e^r/|\cP|.
\]
For each $p$ and $b\in[p]$ the word $C_p(b+pi)$, on the
$i$ for which $b+pi\in[N]$, is an average of cost one in the
variable $i$. Then there is a global average $C'$ of cost
one on $[N]$ with
\[
                       \|C-C'\|_2\le e^{-r}.
\]
In particular all the global waves can use the same list of
manifolds, filtrations and observables as the local waves.
\end{theorem}

We use two results from Part~\ref{app:part:C}. The first
is that for $R=C-C'$ with $C'$ any such global average,
\begin{equation}\label{app:D:witness}
 \|R\|_2>e^{-r}\quad\Longrightarrow\quad
     |\ip R W|\ge e^{-r^A}
\end{equation}
for some nilsequence $W$ of fixed bounded degree, dimension
$\le r^A$, and complexity and Lipschitz norm $\le e^{r^A}$,
with $|W|\le1$. Here $A$ is fixed. Indeed $R$ is an average
of the form used in Part~\ref{app:part:C} after changing to uniform prime weights and paying
cost at most $e^r+1$. The restriction of a global wave to a
prime progression is an allowed local wave. Apply Lemma~\ref{app:C:high} in Part~\ref{app:part:C} to $R/2$ tested
against $R/(e^r+1)$, increasing $A$ to absorb the rescaling
and fixed data. For a closed mixture take a finite
approximation losing at most half the pairing, which
before approximation exceeds $e^{-2r}/(2(e^r+1))$. One
may increase the parameter in Part~\ref{app:part:C} by a fixed constant
for the original list. The degree of $W$ need not be
the degree of the local manifolds.

The second input concerns recurrence of polynomial
coefficients on primes. We record its precise use below.
We also use the central factorization
theorem \cite[Theorem 5.4]{LSS}.

\section{Quantitative conventions}\label{app:D:conventions}

The filtration degrees and the dimension of the original local
manifolds are fixed throughout. We will bound dimensions by
numbers of the form
\[
               \exp(r^{O(1)})
\]
and heights, complexities, Lipschitz bounds, inverse tolerances
and list sizes by numbers of the form
\begin{equation}\label{app:D:bound}
                        \exp(\exp(r^{O(1)})).
\end{equation}
Call these last bounds admissible. They may be enlarged a
bounded number of times depending only on the fixed data.
In particular if $Q$ is admissible and $D$ has the dimension
bound, $Q^{(D+\log(2Q))^{O(1)}}$ is admissible. By choosing
$c$ sufficiently small at the end, every admissible bound
used in the argument is $(\log H_0)^{o(1)}$, and the logarithm
of each such bound is below any prescribed fixed positive
power of $\log\log H_0$. In selecting exceptional sets, a union over
an admissible list can have total relative measure smaller
than any specified inverse admissible bound by asking for
that much accuracy divided by the list size before the union.

We recall the quantitative coordinate facts used below.
For a filtered group $B$ write $\mathfrak b_j=\Lie(B_j)$,
where $B_0=B_1=B$. In logarithmic coordinates the group of
one-variable polynomial sequences is
\begin{equation}\label{app:D:polys}
   \Poly(B)=\left\{\exp\left(\sum_{j=0}^s u_j n^j\right):
                          u_j\in\mathfrak b_j\right\}.
\end{equation}
Indeed the Taylor expansion in binomial powers, the filtration
rule for brackets, and the finite Baker--Campbell--Hausdorff
formula give this description in both directions. For the
converse one may use the triangular Taylor expansion, or
multiply the exponential polynomial by its inverse Taylor
terms in order and use that a polynomial vanishing at the
first $j$ integers has every coefficient in $\mathfrak b_j$
when its coefficients of orders $\ge j$ do. The sequences
extend uniquely to real arguments. They are closed under
pointwise product and affine reparametrization with real
coefficients. A filtered surjection $\pi:H_1\to B$ with
$\pi((H_1)_j)=B_j$ at every level has a rational linear
section in logarithmic coordinates preserving the filtration
when the data are rational. Choose bases compatible with the
nested spaces and lift each basis vector at its deepest level.
Thus all polynomial sequences in $B$ lift to polynomial
sequences in $H_1$, without a homomorphism section being needed.

For a scale $M$ call an element of \eqref{app:D:polys} smooth at
scale $M$ when $M^j|u_j|$ is admissibly bounded for every
$j$, in fixed rational coordinates. Call it rational when its
coefficients have a common denominator admissibly bounded,
with no bound on their numerators. The products and inverses
of smooth sequences are smooth, and the same is true for the
rational class. The bounds follow by the fixed degree of the
group law. These conventions include the smooth and rational
outputs of \cite[Theorem 5.4]{LSS}. For smoothness use the metric
bound on a whole interval of size $M$, the metric and coordinate
comparison of \cite[Appendix B]{L}, and interpolation of the
logarithm at a fixed number of separated points. In
\cite[Definition 3.16]{LSS} the step bound may start at $n=1$.
The logarithm of the right increment
$\epsilon(n+1)\epsilon(n)^{-1}$ is a polynomial of bounded
degree with coordinates bounded by an admissible constant
times $1/M$ at the first several positive integers. Interpolation
gives the same bound at zero. Together with the bound at
$\epsilon(0)$ this controls the entire interval.
For rationality,
\cite[Definition 3.16]{LSS} gives a common bounded denominator
in Mal'cev coordinates. Alternatively it suffices to bound
the denominators at $s+1$ consecutive arguments. At each
such argument a power $\rho(n)^{m_n}\in\Gamma$ with $m_n$
bounded implies the denominator bound on
$\log\rho(n)=m_n^{-1}\log(\rho(n)^{m_n})$ by the coordinate
law. Interpolate at those fixed integers, multiplying only
a fixed number of denominators. This does not require a
common denominator for all rational points of bounded height. Conversely a
sequence smooth at scale $M$ varies by at most an admissible
constant times $|t-t'|$ in group distance between $Mt$ and
$Mt'$ in a bounded range. A rational sequence $\rho$ has
periodic cosets modulo the lattice with admissibly bounded
period. In fact the second-kind coordinates of
$\rho(n)^{-1}\rho(n+t)$ are rational polynomials with
admissibly bounded common denominator, vanishing at $t=0$.
Choosing $t$ equal to that denominator suffices.

We use Mal'cev data, heights and the right-invariant metrics
of \cite[Section 2]{L}. All rational groups and maps below have
admissible complexity or height, except that the coefficients
of a rational sequence are subject only to the denominator
bound above. Rational subgroups and quotients, filtered
linear sections, changes of rational bases, and bounds on
bounded left translations retain the stated types of bounds.
Here are details to clarify the dimension dependence. In
dimension $D$ there are at most $D^{O(1)}$ coefficients in
each group law, coordinate change and polynomial, since
the degree is fixed. Rational linear algebra, including
intersections and sections, uses heights at most
$Q^{D^{O(1)}}$ by clearing denominators and taking minors.
Use \cite[Appendix B, in particular Lemmas B.1--B.5 and
B.10--B.12]{L} and \cite[Section 3]{LSS} for the corresponding
Mal'cev bases, quotient and metric bounds. The same bounds
apply if a lattice is replaced by one containing the coordinate
multiples of an admissibly bounded integer and contained in
the original lattice, by the weak basis criterion there.
All this permits a bounded number of successive operations,
including applications of \cite[Theorem 5.4]{LSS} with its
$(M/\delta)^{O(D^{O(1)})}$ bounds.

Here is a direct justification of the weak basis step, also
used in Section~\ref{app:H:arithmetic}. Choose a
rational basis $Y_1,\ldots,Y_D$ adapted to the filtration,
with tails $U_i=\operatorname{span}(Y_i,\ldots,Y_D)$.
Then $[\mathfrak g,U_i]\subset U_{i+1}$.
Suppose in these coordinates that
$q\Z^D\subset\log\Gamma\subset q^{-1}\Z^D$,
as follows by clearing denominators in the coordinate
changes and group law. In $\Gamma\cap\exp U_i$ the leading
coordinate runs over a subgroup between $q\Z$ and $q^{-1}\Z$.
Lift its smallest positive generator to a lattice element.
In order $j=i+1,\ldots,D$, multiply this element on the right
by a suitable $\exp(k_j qY_j)$ to reduce coordinate $j$
of its logarithm into $[0,q)$. Earlier coordinates are
unchanged. The resulting logarithms have height polynomial
in $q$ and form a triangular basis. Eliminating leading
coordinates in order gives exactly the integer Mal'cev
parametrization of the lattice, including any tail terms
needed in the lifts. Taking minors gives the same height
bounds as above. For fixed dimension the argument has only
polynomial losses.

\section{Transporting a factorization on a progression}

For $p\in\cP$, $b\in[p]$, write $L_{p,b}g(i)=g(b+pi)$.
We first establish a fact on a fixed global trajectory.

\begin{lemma}\label{app:D:factor}
Fix a filtered group $B$ and polynomial sequence $g\in\Poly(B)$.
Let $P_0\le B$ be a connected rational subgroup with rational
filtration $(P_j)$ satisfying $P_j\subseteq B_j$. The filtration
may be smaller than the one induced by $B$. Let
$\sP=\Poly(P_0)\subseteq\sB=\Poly(B)$ for these filtrations.
Outside a set of primes of relative size smaller than a
prescribed inverse admissible bound, the following holds
simultaneously for all $b$ and all factorizations with prescribed
admissible bounds
\begin{equation}\label{app:D:progression}
       L_{p,b}g=a\,h\,\rho,\qquad
       a\text{ smooth at scale }H,\quad h\in\sP,\quad
       \rho\text{ rational}.
\end{equation}
There is a factorization
\begin{equation}\label{app:D:global}
       g=A\,g'\,R,\qquad
       A\text{ smooth at scale }N,\quad g'\in\sP,\quad
       R\text{ rational},
\end{equation}
with
\begin{equation}\label{app:D:residual}
           a^{-1}L_{p,b} A\in\sP,\qquad
           \rho(L_{p,b} R)^{-1}\in\sP.
\end{equation}
The triples $(A,g',R)$ can be taken from a list of admissible
size fixed before $p,b$ and the factorization \eqref{app:D:progression}
are given.
\end{lemma}

\begin{proof}
The scalar recurrence needed here is a consequence of
Lemma~\ref{app:C:prime-recurrence}. For a fixed real $\theta$,
fixed integer $d\ge1$ and fixed admissible positive bounds
$Q,T$, except for a fraction $\le1/T$ of primes,
\begin{equation}\label{app:D:prime}
 \|p^d\theta\|_\T\le Q H^{-d}
   \quad\Longrightarrow\quad
 \|m\theta\|_\T\le Q' N^{-d}
        \quad\text{for some }1\le m\le Q'.
\end{equation}
Here $Q'$ is admissible. Indeed if the left side holds for
at least that fraction, apply the cited lemma with parameter
at least $\log(2QT)$, which is allowed by \eqref{app:D:bound},
and with tolerance $QH^{-d}\le H^{-1/2}$ since $H\ge H_0$.
The last part of that lemma uses the prime number theorem with
additive error, uniformly even at these small tolerances.
Otherwise discard
those primes. The conclusion is valid for a fixed list
of admissible size, and for all integer multiples up to a
fixed admissible bound, by taking the exceptional fractions
accordingly.

The pointwise polynomial group $\sB$ has Lie algebra
$\bigoplus_{j=0}^s\mathfrak b_j z^j$, with the ordinary
pointwise bracket. Let $\sB_{(t)}$ denote its lower central
series and put
\[
            \sU_t=\sP\,\sB_{(t)},\qquad 1\le t\le s+1 .
\]
Thus $\sU_1=\sB$ and $\sU_{s+1}=\sP$. The associated Lie
spaces are rational and graded by powers of $z$, as are
the commutator spaces, by the bracket rule. They are
invariant under every affine reparametrization with nonzero
slope, since this holds for $\sP,\sB$ and their lower central
series. We have $[\sU_t,\sU_t]\subseteq\sU_{t+1}$, so
$\sU_{t+1}$ is normal in $\sU_t$ with vector space quotient
\[
            \sV=\sU_t/\sU_{t+1}=\bigoplus_j V_j z^j .
\]
The quotient map is linear on logarithms, with a rational
degree-preserving linear section of admissible height.
Writing $v_j$ for coordinates in $V_j$, the induced affine
action on the quotient is
\begin{equation}\label{app:D:triangular}
   (L_{p,b}v)_j
       =p^j\sum_{i\ge j}\binom ij b^{i-j} M_{ji} v_i ,
              \qquad M_{jj}=1 .
\end{equation}
The fixed rational maps $M_{ji}:V_i\to V_j$ for $i>j$
are well defined because the coefficient spaces of each
$\sU_t$ are nested. This nesting follows by translating
$z^i$ to $(z+1)^i$ and taking homogeneous components.
The dimensions are bounded by $(s+1)\dim B$ and the heights
by the coordinate estimates above.

At a given stage suppose $g,a,\rho$ are in $\sU_t$ in
\eqref{app:D:progression}. Project to $\sV$, obtaining
\[
                    L_{p,b}v=u+w
\]
where $v$ is fixed, $u$ is smooth and $w$ is rational.
We claim that $v=v^{\rm sm}+v^{\rm rat}$ with $v^{\rm sm}$
smooth at scale $N$ and $v^{\rm rat}$ rational, in such a
way that
\begin{equation}\label{app:D:exact}
        L_{p,b}v^{\rm sm}=u,\qquad L_{p,b}v^{\rm rat}=w.
\end{equation}
For each positive order $j$, descend from $s$. In the term
of highest order, clear the denominator of $w_j$ and use
\eqref{app:D:prime} in each coordinate, allowing all multipliers
up to the denominator bound. This expresses $v_j$ as a
rational vector of admissible denominator plus an error
$O(Q'N^{-j})$ for an admissible $Q'$. At the next order
clear also the denominators from the higher rational vectors
and the maps $M_{ji}$. The error from order $i>j$ in
\eqref{app:D:triangular} is bounded by an admissible multiple of
$P^j P^{i-j}N^{-i}\le H^{-j}$. The same argument gives
the decomposition at order $j$. All needed common denominators
are admissible, since the number of coordinates has the
dimension bound. At each positive order the difference
of the two rational expressions in \eqref{app:D:exact} is now
a rational vector with admissible denominator and size
$O(Q''H^{-j})$ for an admissible $Q''$. It must vanish.
At order zero choose the rational coefficient of $v^{\rm rat}$
to give exactly the constant term of $w$ after the indicated
translation. It is rational with admissible denominator
by integrality of $b$ and \eqref{app:D:triangular}. Its distance
from the fixed constant coefficient of $v$ is admissibly
bounded by the bound on $u_0$ and the other smooth terms.
This proves \eqref{app:D:exact}. Only an admissible number of choices
are possible, since each rational vector is within an admissible
distance of a fixed vector and has bounded denominator.

Lift the two parts by the graded linear section and exponentiate
to get $A_t,R_t\in\sU_t$. Then $A_t^{-1}g R_t^{-1}\in\sU_{t+1}$
and the new left and right factors on the progression are
$(L_{p,b}A_t)^{-1}a$ and $\rho(L_{p,b}R_t)^{-1}$, both in
$\sU_{t+1}$ by \eqref{app:D:exact}. They are still smooth and
rational, respectively. Continue this construction down the
chain. The accumulated left and right factors give
\eqref{app:D:global}--\eqref{app:D:residual}. At each stage we can list
all possible global sequences before choosing primes, using
the preceding finite count, and apply \eqref{app:D:prime} to the
whole list. There are at most $s$ stages. This proves the
lemma.
\end{proof}

\section{Comparing a local lift with a global lift}

To handle the smooth and periodic factors we allow extra
parameters in the test. Fix an admissible bound $Q$.
An allowed family $F_n$ of functions on a nilmanifold is
specified by a period $q\le Q$ and a partition of $[0,1]$
into at most $Q$ intervals. On each interval the function
$F_n(x)$ is a function of $n/N$, $n\bmod q$ and $x$,
bounded by one, and $Q$-Lipschitz jointly in the first and
last variables for each given residue. All these choices
can vary.

\begin{lemma}\label{app:D:lift}
Let $\pi:J\to B$ be a rational surjection of filtered groups
of bounded degree with $\pi(J_j)=B_j$, and let $J/\Gamma$
be a nilmanifold with the stated dimension and complexity
bounds. Suppose $\dim\ker\pi$ is bounded by a fixed constant.
Fix a polynomial sequence $g\in\Poly(B)$ and an admissible
inverse tolerance $T$. Except for a fraction $\le1/T$ of
pairs $(p,b)$ under uniform prime and uniform residue, the
following holds simultaneously for all allowed families
$F_n$ and all polynomial $h\in\Poly(J)$ with
\[
                         \pi h=L_{p,b}g .
\]
Writing $M_{p,b}=\#\{i\ge0:b+pi<N\}$, one has
\begin{equation}\label{app:D:sup}
 \Re \E_{i<M_{p,b}} F_{b+pi}(h(i)\Gamma)
 \ \le\
 \sup_{\substack{\widetilde h\in\Poly(J)\\\pi\widetilde h=g}}
       \Re \E_{n<N} F_n(\widetilde h(n)\Gamma)
       +1/T .
\end{equation}
The bound on the number of successive enlargements in
\eqref{app:D:bound} depends on the degree and the fixed kernel
dimension bound.
\end{lemma}

\begin{proof}
Induct on $\dim\ker\pi$.

\paragraph{Zero-dimensional kernel.}
Here the lift is unique and is a fixed global polynomial
sequence restricted to the progression. For any fixed complex
function $v$ of modulus at most one on $[N]$, the ordinary
large sieve for the distinct reduced fractions $a/p$ gives
\begin{align*}
 &\E_{p\in\cP}\E_{b<p}
 \left|\frac pN\sum_{\substack{n<N\\ n\equiv b\bmod p}}v(n)
                           -\E_{n<N}v(n)\right|^2\\
 &\qquad =
 \E_{p\in\cP}\sum_{1\le a<p}
    \left|\frac1N\sum_{n<N}v(n)e(an/p)\right|^2
 \ll\frac{N+P^2}{N|\cP|}
 \ll\frac{\log P}{P}+\frac{\log P}{H}\ll H_0^{-4/5}.
\end{align*}
One may also see the inequality directly by applying the
fundamental theorem of calculus to the squared trigonometric
polynomial on disjoint arcs of radius $1/(10P^2)$ and using
Parseval to bound the integral of its derivative by $O(N)$
times the integral of the square. The normalization $p/N$
differs from $1/M_{p,b}$ by a relative $O(1/H)$.

Partition the compact nilmanifold into sets of diameter
$\le 1/(100QT)$, using an admissible number of sets by
Mal'cev coordinates and the metric bounds in Section~\ref{app:D:conventions}.
Partition the real parameter into equal subintervals of length
at most $1/(1000Q^2 T)$ and, for each possible $q$, include
$n\bmod q$. Apply the estimate above to the indicators of
all these cells evaluated on the fixed lifted trajectory.
The total number of cells is admissible, so by
\eqref{app:D:sizes} all their frequencies agree between the
progression and the whole interval to within
$1/(100T)$ in total variation, outside a fraction
$\le1/T$ of pairs. Arbitrary endpoints in the definition
of $F_n$ only affect at most $2Q$ real cells, of total
mass $O(1/(QT))$ with the indicated small constant, plus
the discrepancy just bounded. Approximation by values on
cells proves \eqref{app:D:sup} uniformly.

\paragraph{A central direction.}
For positive kernel dimension, take a one-dimensional
rational central subgroup $Z\subset\ker\pi$ of admissible
height. Such a direction exists by taking the last nonzero
space obtained by repeatedly bracketing the kernel Lie
algebra with the full Lie algebra. These spaces are rational
of the required heights by the fixed step and rational
linear algebra. Average $F_n$ over the central circle
$Z/(Z\cap\Gamma)$ to obtain $\overline F_n$ on the quotient.
If the local mean on the left of \eqref{app:D:sup} changes by at
most $1/(4T)$, apply induction with increased accuracy to
$J/Z\to B$ and the induced filtration. Each resulting global
polynomial in $J/Z$ lifts to $J$ by a filtered linear section.
Its $\overline F_n$ average is an average of original $F_n$
averages over constant left translates in $Z$. This proves
\eqref{app:D:sup} in this case.

Otherwise a nonzero vertical frequency on that circle gives
a local correlation of size at least the reciprocal of an
admissible bound. More explicitly split the real parameter
into intervals on which $F_n$ can be frozen in that parameter
at error $1/(100T)$, keeping the residue parameter. Expand
on the central circle by a Fej\'er polynomial of admissible
order with the same error. This is possible by the
Lipschitz bound, including the length bound on the central
circle from the rational basis estimates. The constant
term is exactly the central mean with frozen parameter.
By the discrepancy, a nonzero frequency term on one of
these intervals and one residue class has mean contribution
of size at least the reciprocal of an admissible bound.
The contributing indices $i$ form an arithmetic progression
$i=i_0+qv$ of length at least $H/Q_1$ with $Q_1$ admissible,
since $p$ exceeds the period and the terms are bounded.
The selected observable is bounded Lipschitz with admissible
bound and has a nonzero $Z$-vertical frequency of admissible
height.

Apply \cite[Theorem 5.4]{LSS} to this correlation on $J/\Gamma$.
All its size hypotheses hold by \eqref{app:D:bound}. To arrange
the initial value, write $h(i_0)=a\gamma_0$ with $a$ in
a bounded fundamental region and $\gamma_0\in\Gamma$.
Replace the sequence by $a^{-1}h(i_0+qv)\gamma_0^{-1}$
and adjust the observable by left translation, which
preserves the central character. Restore $a,\gamma_0$
to the outer factors after the application. Use the parameter indexing that
progression by $1,\ldots,H'$ and $i_0$ the preceding index,
so $|i_0|\le H$ and $H'\ge H/Q_1$. The theorem gives a
rational connected subgroup $J'\le J$ with
$J'\cap Z=\{1\}$ and polynomial factors
\begin{equation}\label{app:D:jh}
                        h=\epsilon h'\gamma ,
\end{equation}
where $h'\in\Poly(J')$ for the induced filtration,
$\epsilon$ is smooth at scale $H$ and $\gamma$ rational.
Here we have made the substitution $v=(i-i_0)/q$ in
the polynomial identities. The new smooth bounds follow
from $|i_0|\le H$ and the lower bound for the length, and
the denominators remain admissible. The restored lattice
element changes no denominator bound except by the rational
group law. All structural parameters are admissible.
Here the middle polynomial has the induced filtration
because the outer factors are filtered polynomials, and
the coefficients of the middle logarithm belong to both
the corresponding filtration spaces and the Lie algebra
of the subgroup.

For clarity about filtration in the horizontal splittings
used in the proof of \cite[Theorem 5.4]{LSS}, one may perform
the linear algebra at each order inside its filtration space.
For a coefficient $t_j$ of $\binom nj$ in logarithmic
coordinates, let $A_j$ be the simultaneous horizontal map
restricted to $\mathfrak j_j$. Suppose $A_jt_j=k_j+e_j$
with $k_j$ integral and $|e_j|$ at most an admissible
constant times $(H')^{-j}$, $j\ge1$. The left kernel has
an integral spanning set of admissible height by minors.
Every such relation annihilates $k_j$ by integrality,
since $H'$ dominates the bounds. Thus $k_j$ and $e_j$
are separately in the image. A rational section on this
image lifts them inside $\mathfrak j_j$ with admissible
denominator and admissibly small size, respectively.
Exponentiating the resulting polynomials gives right
rational and left smooth factors. After removing them the
remaining polynomial is in the common horizontal kernel.
The same reasoning applies on the subsequent subgroups
and quotients.

\paragraph{Matching the projected factorization.}
Let $P_0=\pi J'$ and equip it with $P_j=\pi(J'\cap J_j)$.
This is a rational filtration. By Lemma~\ref{app:D:factor} applied
to the projection of \eqref{app:D:jh}, write $g=A g' R$ with
admissible data and $g'\in\Poly(P_0)$. In particular
\[
       a_1=(\pi\epsilon)^{-1}L_{p,b} A,\qquad
       r_1=(\pi\gamma)(L_{p,b} R)^{-1}
\]
are in $\Poly(P_0)$, respectively smooth and rational.
Lift them by a filtered linear section to $a_2,r_2\in\Poly(J')$,
retaining these bounds. Then
\begin{equation}\label{app:D:adjust}
 h=\epsilon_1 h_1\gamma_1,\quad
 \epsilon_1=\epsilon a_2,\quad h_1=a_2^{-1}h' r_2,\quad
 \gamma_1=r_2^{-1}\gamma .
\end{equation}
The projections of the three adjusted factors are exactly
$L_{p,b}A,L_{p,b}g',L_{p,b}R$.

We now extend the outer factors to the whole interval.
The smooth one extends as
$\widetilde\epsilon(n)=\epsilon_1((n-b)/p)$, which projects
to $A$ and is smooth at scale $N$. For the rational one,
choose a filtered rational linear lift $R_0\in\Poly(J)$ of
$R$ and write $\gamma_1=(L_{p,b}R_0)\tau$. The sequence
$\tau$ in $\ker\pi$ is rational, so $\tau(i)\Gamma$ has
an admissible period $q_0$. Choose $a_0p\equiv1\bmod q_0$,
which is possible since $p$ exceeds $q_0$. Put
\[
             \widetilde\gamma(n)=R_0(n)\tau(a_0(n-b)).
\]
This polynomial projects to $R$, is rational with admissible
denominator, and satisfies
$\widetilde\gamma(b+pi)\Gamma=\gamma_1(i)\Gamma$.
Using the inverse modulo the period here keeps the denominator
independent of $p$.

\paragraph{Induction on the new kernel.}
For $x\in J'$ put
\[
       F'_n(x)=F_n(\widetilde\epsilon(n)\,x\,
                                      \widetilde\gamma(n)\Gamma).
\]
These functions descend to a single compact quotient of $J'$
with admissible complexity. To check this, let $q_1$ be a
common admissible period of the cosets of $\widetilde\gamma$.
The functions are invariant on the right by the intersection
of $J'\cap\Gamma$ with
$\widetilde\gamma(n)\Gamma\widetilde\gamma(n)^{-1}$
over these finitely many residues. This lattice contains
all coordinate multiples of a single admissibly bounded
integer in $J'\cap\Gamma$. Indeed conjugation in exponential
coordinates is polynomial, and the denominators have a
\emph{common} admissible bound from the polynomial
$\widetilde\gamma(n)$ and the group law. Clearing this
denominator in the second-kind coordinates for the input
lattice makes the output integral, since the conjugation
polynomials have no constant term in the input. One may use
the subgroup of coordinate multiples of a further common
multiple, so the same clearing also makes it closed under
products and inverses. This argument incurs no product of
$q_1$ different denominators.

For the Lipschitz bound choose a bounded representative of
each coset of the right factor. Right translation in the
group is isometric. Left translation by the bounded smooth
factor and restriction to the subgroup cost admissible
constants by the metric estimates. The variation in $n/N$
on each residue class is controlled by right invariance
and smoothness of $\widetilde\epsilon$. More explicitly,
for the extended family on an interval of the real parameter
one evaluates this smooth polynomial at the corresponding
real argument and uses the chosen fixed right representative
for that residue. Thus $F'_n$ are allowed test families with
an enlarged admissible bound and period.

The new projection $J'\to P_0$ is filtered surjective and
its kernel has dimension at least one less, since $J'$
meets $Z$ trivially. Apply induction to $h_1$ with
$\pi h_1=L_{p,b}g'$. Any global polynomial $\widetilde h_1$
in the conclusion gives the allowed global lift
\[
              \widetilde h=\widetilde\epsilon\,
                                \widetilde h_1\,\widetilde\gamma
\]
of $g$. By \eqref{app:D:adjust} the local averages in this
application agree exactly with the original local averages.
This proves \eqref{app:D:sup}.

\paragraph{Uniformity of the exceptional set.}
For clarity, all the choices affecting the exceptional
sets in the preceding induction range over lists fixed
independently of $p,b,h$ and $F_n$. There are admissibly
many rational subgroup and filtration data at each stage,
by listing bases of bounded height. The new global trajectory
$g'$ comes from the list of Lemma~\ref{app:D:factor}. For the new
lattice we may choose the subgroup of coordinate multiples
just described, so only the integer giving the multiple
must be listed. The test families include all choices
of the remaining smooth factors and rational cosets
simultaneously. Take the exceptional fractions in the
recursive applications small enough for their sum over
the lists to be $\le1/T$. The list sizes in
Lemma~\ref{app:D:factor} can be fixed before choosing the
exceptional fractions for the \emph{next} stage, since
only the current prime recurrence affects the current
lists. One first reserves part of the exceptional budget
for the current recurrence, then proceeds through its
finite output list. The depth is at most the original
kernel dimension. This completes the induction.
\end{proof}

\section{A convex approximation on the original manifolds}

\begin{proof}[Proof of Theorem~\ref{app:D:main}]
Let $\cA$ be the closed convex hull of the global waves,
their constant phase multiples and zero. Use the real
pairing $\Re\ip{\cdot}{\cdot}$ on $\C^{[N]}$. Let
$\cW$ be the witness class in \eqref{app:D:witness}, including
constant phases. Write $\tau=e^{-r^A}$ for the witness
lower bound, decreasing it if necessary. It suffices to
show that there is $C'\in\cA$ with
\[
                 \sup_{W\in\cW}\Re\ip{C-C'}{W}<\tau .
\]
Otherwise finite-dimensional convex minimax applied to
$\cA$ and $\overline{\conv}\cW$ produces a convex combination
$W$ of witnesses such that
\begin{equation}\label{app:D:sep}
       \Re\ip C W\ge \sup_{V\in\cA}\Re\ip V W+\tau/2 .
\end{equation}
In fact one may take a mixture of $O(\tau^{-2})$ witnesses
by sampling in $L^2$. Their norms are at most one, and
the two sides before the additive margin are each
one-Lipschitz in $W$ for this norm. The closure causes
no difficulty by first approximating with a finite mixture.
The product of these witness nilmanifolds and the sum
of the observables realize $W(n)$ as a single global test
$W_0(g(n)\Gamma_B)$ of modulus at most one, with dimension
and complexity as in Section~\ref{app:D:conventions}.
Interleave the bases in order of filtration depth, preserving
each factor's order. The structure constants do not increase,
and each projection is $1$-Lipschitz for the right-invariant
chain metrics and hence for the quotient metrics.

For each original manifold $G/\Gamma_G$ apply
Lemma~\ref{app:D:lift} to $J=B\times G$ with its product lattice
and projection to $B$. The kernel dimension is fixed.
For a single local wave $\one_I(i)F(l(i)\Gamma_G)$ use the
joint lift $h=(L_{p,b}g,l)$ and the family
\[
          F_n(x,y)=\one_{I'}(n)\overline{W_0(x)} F(y),
\]
where $I'$ is an interval whose restriction to $b+p\Z$
has the prescribed indices $I$. This family is allowed,
with a partition into at most three pieces. Consequently
for every nonexceptional pair $(p,b)$ the real pairing of
this local wave with $W(b+pi)$ on the progression is at most
\[
                  \sup_{V\in\cA}\Re\ip V W+\tau/20
\]
in the local probability normalization. This is so because
each global lift in \eqref{app:D:sup} has first coordinate $g$
and second coordinate a polynomial for the original
filtration on $G$. The statement holds for all the local
words simultaneously, and hence for their cost one mixtures.
Use a sufficiently large admissible $T$ in the lemma so
the exceptional fraction after weighting by $w_p$ and
$M_{p,b}/N$ is at most $\tau/20$ over all the fixed
manifolds. This is possible since the density of these
weights against uniform primes and uniform residues is
at most $2e^r$. The absolute local pairings are at most
one. Averaging the inequalities now contradicts \eqref{app:D:sep}.
The desired approximation follows by \eqref{app:D:witness}.
\end{proof}

\clearpage

\part{From the last short length to a power of the logarithm}\label{app:part:E}

Here we complete the proof of Theorem~\ref{app:localmain} using
the marked estimate of Part~\ref{app:part:H}, Theorem~\ref{app:H:thm}.
The only length adjustment needed after Part~\ref{app:part:B} consists of
a fixed number of levels, depending on an assumed lower
bound for the initial correlation. We will use the same
norm estimate as in Part~\ref{app:part:B}, now with a single prime band
throughout. Retaining its divisor count makes the relation
between consecutive levels exact.

\section{Choosing the lengths and the two sets of primes}

It suffices to prove vanishing of the maximal normalized
correlation with waves for each fixed list of manifolds
and observables. For a fixed Lipschitz ball one can first
use a finite net at any fixed tolerance by compactness.
Fixed dimension, filtration degree and rational complexity
give finitely many models by the bounded rational structure
constants and the lattice convention. Fixed periodic factors
can be incorporated by taking a product with a circle rotation
and interpolating the finitely many values.
The assertion on Gowers norms follows by the inverse theorem
\cite{GTZ} at any fixed positive threshold. Indeed the norms are
bounded by one, and on each interval above that threshold
the theorem gives a uniform positive correlation with one
of a fixed list of nilmanifolds and uniformly bounded Lipschitz
norms.

Suppose the mean of the maximal normalized correlations with
waves stays bounded below by a positive constant along some
sequence $X\to\infty$ with original lengths $h_{\rm in}\to\infty$,
$h_{\rm in}\le X$. Write $L=\log X$, $R=\log L$.
Starting at $R^{12}$ prepend $(\log_2 T)^{15}$ whenever
the current first target $T$ exceeds $h_{\rm in}$. The process
stops since $(\log_2 T)^{15}<T/2$ for all sufficiently large
$T$. Number the list $T_0,\ldots,T_b=R^{12}$. We have
$\min\{R^{12},(\log_2 h_{\rm in})^{15}\}\le T_0\le h_{\rm in}$,
so $T_0\to\infty$. Take $H_0=\lfloor T_0\rfloor$ and
\[
 \ell_i=\lfloor\log_2(T_{i+1}/H_i)\rfloor,\qquad
 H_{i+1}=2^{\ell_i}H_i .
\]
Then $T_i/2<H_i\le T_i$. Put $H=H_b$ and use $z,\delta=\delta(H)$
as in Part~\ref{app:part:B} at this last length. In particular $H$ is between
$R^{12}/2$ and $R^{12}$.

Split each sliding test at the boundaries of aligned blocks
of length $H_0$. Each block is used for at most $2h_{\rm in}$
starts, so the sum of the block maxima on $[X,3X]$ is
$\gg X$, up to the two end blocks. At least one of $[X,2X]$
and $[2X,3X]$ retains a positive lower bound after normalization.
Freezing the harmonic weight on each block, for some fixed
$c_*>0$ this gives
\[
     b_\lambda(Z_0,H_0,1)\ge c_*,\qquad Z_0=X\ \text{or}\ 2X .
\]

Choose two fixed ranges of primes, with constants selected below,
\[
  \mathcal P_0:\ L^a\le p<L^{1/3},\qquad
  \mathcal Q_0:\ L^B\le q<L^{B'},\qquad
       0<a<1/3,\quad  B'>B>2B_0 .
\]
Here $B_0$ is the sufficiently large constant of Theorem~\ref{app:H:thm}.
In the first range use consecutive bands $[P,P')$ starting at the
first even integer $\ge L^a$ and ending at the greatest even
integer $P'\le 2^\xi P$, with $\xi=\delta^{10}$. Use consecutive
doubling bands $[Q,2Q)$ in the second range starting at $L^B$.
Retain only full bands in each range. The letters $\mathcal P_0,
\mathcal Q_0$ will denote the unions after this choice.
For any of these prime sets write
\[
   m(\mathcal A)=\sum_{p\in\mathcal A}1/p,\qquad
   M_{\mathcal A}(n)=m(\mathcal A)^{-1}
                            \sum_{p\in\mathcal A}\one_{p\mid n}.
\]
Write $\bar\nu=M_{\mathcal P_0}$, $\overline W=M_{\mathcal Q_0}$.
By Mertens' theorem the two masses tend to $\log(1/(3a))$
and $\log(B'/B)$, respectively. We can take both arbitrarily
large by fixing $a$ small and $B'$ large.

Let $f=\lambda\bar\nu\overline W$. We have
\[
   b_f(Z_0,H_0,1)\ge c_*/2,\qquad
                 \|\one_{I(Z,4)} f\|\le10 \quad(Z\ge1)
\]
for the above choices sufficiently large in mass.
Indeed on $I(Z_0,1)$ each $M_{\mathcal A}-1$ has squared
norm $O(1/m(\mathcal A))+o(1)$ by counting multiples and
pairs of multiples, since all primes are $X^{o(1)}$. Use
Cauchy--Schwarz on the product of the two errors. For the
uniform bound use $\sum_{n\in I(Z,4),\,d\mid n}1/n\le
(1+\log 256)/d$. On expanding the two squares, disjointness
of the ranges gives the upper bound
$(1+\log 256)(1+1/m(\mathcal P_0))(1+1/m(\mathcal Q_0))$
for the squared norm. This also bounds the corresponding
norm with either mark alone.

Put $Z_i=Z_0 H_i/H_0$. Throughout $\log\log Z_i=R+o(1)$,
so $f$ satisfies \eqref{app:B:f} at every reference point $Z_i$,
because all the marked primes exceed $\exp((R+o(1))^{.97})$.
For every $i<b$, \eqref{app:B:small} holds at $(Z_i,H_i)$ by
construction. Indeed $\ell_i=T_i^{1/15}-\log_2 H_i+O(1)$.
Uniformly $\delta(H_{i+1})\le\delta(H_i)/2$ eventually.
The support enlargements thus sum to $O(\delta(H_0)^2)=o(1)$.
Applying Theorem~\ref{app:B:step} at every stage gives
\begin{equation}\label{app:E:first}
                        b_f(Z_b,H,2)\ge\delta.
\end{equation}
This also holds when $b=0$.

\section{A finite family of levels}

By \eqref{app:E:first} there are a cost one test $D$ on the
blocks of length $H$, supported in $I(Z_b,2)$, and a single
band $\cP\subset\mathcal P_0$ with lower endpoint $P$ such that
\[
   \Re\ip{\lambda\overline W M_{\cP}}{D}\ge\delta/2 .
\]
Indeed $\bar\nu$ is a convex combination of the single-band
weights. Put $V_P=m(\cP)$, $w_p=1/(pV_P)$, $U A(n)=
-\sum_{p\in\cP}w_p A(pn)$. The prime number theorem with
its classical error gives $V_P\asymp \xi/\log P\gg R^{-2}$.
These weights are $O(1/|\cP|)$ and at most $O(1/\xi)$ times
the uniform weight on the full dyadic band. The latter ratio
is at most $e^z$ eventually.

Fix an integer $J\ge2$ with $(J-1)a\ge 30B'$. For $0\le j\le J$
let
\[
 \begin{aligned}
   Y_j&=Z_bP^{j-1},&
   \nu_j(n)&=V_P^{-j}\sum_{p_1,\ldots,p_j\in\cP}
                         \one_{p_1\cdots p_j\mid n},&
   F_j&=\lambda\overline W\nu_j .
 \end{aligned}
\]
The lists are ordered and allow repetitions, with the empty
list giving $\nu_0=1$. Removing the last prime in a list
by substitution gives
\begin{equation}\label{app:E:rec}
             \ip{F_j}{A}=\ip{F_{j-1}}{U A}\quad (j\ge1)
\end{equation}
for every finitely supported $A$, since $\overline W(pn)=
\overline W(n)$ for $p\in\cP$.

A level $j\ge1$ test uses aligned blocks of length $h_j=HP^{j-1}$
and has support in $I(Y_j,s)$, initially with $s=2$. Use $s\le3$
and costs $\le e^{\sqrt z}$ below. At level zero we only
impose the support condition. The initial test $A=D/4$ has
$\|A\|\le1$ and $\Re\ip{F_1}A\ge\delta/8$.
For $1\le j<J$, Lemma~\ref{app:B:raise} applies at $Z=Y_j$ and
$h=h_j$, since $aR\le\log P\le R/3$ and $H\asymp R^{12}$.
In particular, for $v=\|UA\|$ it gives an upper test $C$ with
\begin{equation}\label{app:E:tools}
 \|C\|^2=v^2+O(e^{-z/2}),\quad
 \Re\ip A{UC}=v^2+O(e^{-z/2}),\quad
 \|UC\|^2\le v^2+e^{-z/2}.
\end{equation}
The support radius increases by at most $2\xi$ on raising
and $\xi$ on lowering. The corresponding cost factors are
at most two and three whenever costs are needed.

At the two ends we have
\begin{align}
  |\ip{F_0}{A}|&\le 10\|A\|, \label{app:E:low}\\
  |\ip{F_J}{A}|&\ll \exp(-R^{1/2}) .
                       \label{app:E:end}
\end{align}
The first estimate uses just the bound for $\overline W$.
For the second use Theorem~\ref{app:H:thm} of Part~\ref{app:part:H} on each
doubling band in $\mathcal Q_0$, and then average with
its reciprocal mass as weight. For each band the theorem
applies on a bounded number of dyadic intervals covering the
support, with the base variable there comparable to $Y_J$
and the length there equal to $3h_J$. In fact
$\log\log Y_J=R+o(1)$, $j=J$ is fixed, $h_J\ge Q^{30}$,
$\log(3h_J)\ll R$ and $V_P\gg R^{-2}$. For each dyadic base $X'$
in this cover put $R'=\log\log X'=R+o(1)$. Eventually
$\log P\ge aR\ge R'/\log R'$ and $J\le\log R'$. The fixed waves
satisfy its complexity bounds since $P\to\infty$.
Each aligned block is contained in $\gg h_J$ sliding
intervals and each sliding interval contains at most three
aligned blocks. Enlarging the dyadic cover by a bounded factor
and using the allowed subinterval cuts gives the estimate
on aligned blocks. Partial summation inserts $1/n$.
By convexity and the cost bound this gives $O(e^{\sqrt z}P^{-c_1})$
for some fixed $c_1>0$, as required.

We also have
\begin{equation}\label{app:E:all}
                |\ip{F_j}A|\le 20
\end{equation}
for $1\le j<J$, $\|A\|\le1$, radius $\le5/2$ and cost
$\le e^{\sqrt z/2}$. Indeed apply \eqref{app:E:rec} down to
level zero. At each step $\|UA\|\le\|A\|+O(e^{-z/4})$ by
Lemma~\ref{app:B:raise}. There are at most $J$ steps, so the
support and cost conditions remain in force.

\section{Increasing the normalized correlation}

The two terms $\Re\ip A{UC}$ and $\|C\|^2$ in \eqref{app:E:tools}
have the same leading value. This lets us use the same
test $C$ either to go up one level or to improve the
correlation at the present level. We choose a normalization
whose consecutive ratios decrease slightly to ensure a
strict gain.

Set
\[
  q=\delta^2,\qquad \theta=1/(4J),\qquad
  d_j=q(1-2\theta)^{j-1},\qquad
  D_0=1,\quad D_j=d_j D_{j-1},\qquad
  g=\theta^2q^2/100 .
\]
Thus $q/2\le d_j\le q$ for $1\le j\le J$. For a test $A$
at level $j$ with $\|A\|\le1$ consider the number
\[
                         s_j(A)=\Re\ip{F_j}A/D_j .
\]
Initially $s_1(A)\ge\delta/(8q)\to\infty$. At either endpoint
this large a value is excluded by \eqref{app:E:low}--\eqref{app:E:end},
since $D_J\ge(q/2)^J$. We show that from any interior level
with $s=s_j(A)$ at least this initial bound, a test of norm
at most one with value $\ge(1+g)s$ can be found in one step.

Write $v=\|UA\|\le1+O(e^{-z/4})$. If
$v\le d_j/(1+g)$, use $(1+g)UA/d_j$ at level $j-1$.
This works by \eqref{app:E:rec}. Otherwise $v>q/3$.
Use $C$ from \eqref{app:E:tools} and set $\epsilon=e^{-z/4}$.
The test $C/(v+\epsilon)$ has norm at most one.
If its value at level $j+1$ is at least $(1+g)s$, use it.
If both options fail, then \eqref{app:E:rec} gives
\[
  \Re\ip{F_j}{UC}
   \le (1+g)sD_j(1-2\theta)d_j(v+\epsilon)
   \le (1-3\theta/2) v^2 sD_j ,
\]
using $d_j<(1+g)v$ and $g+\epsilon/v=o(\theta)$.
Now take at level $j$ the test
\[
                  A'=\frac{A-\theta UC}{1-\theta(1-\theta)v^2}.
\]
Its denominator is at least $1/2$, and \eqref{app:E:tools} gives
\[
   \|A-\theta UC\|^2
      \le 1-(2\theta-\theta^2)v^2+O(e^{-z/2})
      \le (1-\theta(1-\theta)v^2)^2 .
\]
The last inequality has room $\theta^2v^2$ before the error.
Moreover
\[
 s_j(A')\ge s\,\frac{1-\theta(1-3\theta/2)v^2}
                        {1-\theta(1-\theta)v^2}
          \ge s(1+\theta^2 v^2/2)\ge s(1+g).
\]
This proves the gain in all cases.

Each step enlarges the support radius by at most $3\xi$
and multiplies the cost bound by at most $20/q$. Through
$\lceil\delta^{-5}\rceil$ steps, including any intermediate
tests, the radius is at most $2+O(\delta^5)$ and the
logarithmic cost is $O(\delta^{-5}\log(1/\delta))=o(\sqrt z)$.
Thus \eqref{app:E:all} bounds every interior value by $20(2/q)^J$.
Yet $(1+g)^{\lceil\delta^{-5}\rceil}\ge\exp(c_J/\delta)$
for some fixed $c_J>0$. This contradiction proves
Theorem~\ref{app:localmain}.

\clearpage

\part{Synchronizing polynomial phases}\label{app:part:G}
We give a version of Pilatte's configuration theorem
\cite[Theorem A.6]{P} for frequencies multiplied by prime powers and for
prescribed edges, with losses polynomial in the reciprocal
of the density. The main step finds a subgraph with many paths
of length four between any two sufficiently large subsets
of a distinguished set of vertices.

Throughout $Y\to\infty$, $L=\log Y$, $\cP$ consists of the
primes in $[Q,2Q)$, $N=|\cP|$, $A\subset[Y,2Y)$ is a nonempty
$1$-separated set, and $\cE\subset A^2\times\cP^2$ is closed
under $(x,y,p,q)\mapsto(y,x,q,p)$ and satisfies
\begin{equation}\label{app:G:pos}
              |px-qy|\le Q/10,\qquad|\cE|\ge\delta |A|N^2.
\end{equation}
The first constraint holds on every edge. Here and below the notation $[t^i]$ extracts a polynomial coefficient.
We use only the given edges and may delete some of them.

\begin{theorem}\label{app:G:main}
There is a sufficiently large absolute $B$ with the following
property. Fix an integer $d\ge1$. Suppose
\[
       (\log Y)^B\le Q\le Y^{1/3},\qquad
       N^{-c_d}\le\delta\le1/2,\qquad H_0\ge Q^{3d},
\]
for sufficiently small fixed $c_d>0$ and large $Y$.
If $\alpha_x\in\T$ satisfy
$\|q^d\alpha_x-p^d\alpha_y\|_{\T}\le1/(10H_0)$ on $\cE$,
then on a set retaining $\gg_d\delta^{O_d(1)}YN^2$
of the prescribed edges one has
\[
 \alpha_x=\frac{a_x}{b}+\frac{\tau}{x^d}
     +O_d\left(\frac{\delta^{-O_d(1)}}{H_0 Q^d}\right)
                  \pmod1,\qquad
 |\tau|\ll_d\delta^{-O_d(1)}\frac{Y^{d+1}}{H_0Q^d}
\]
with integers $a_x$, $1\le b\ll_d\delta^{-O_d(1)}$.
\end{theorem}

\section{A logarithmic phase from scalar frequencies}
For each $x$ let $P_x(t)$ be a real polynomial of degree at most
$k$. For an edge, put $m_e$ equal to a nearest integer to $hx/q$.
An integer within $O(h/Q)$ of this point works equally well.

\begin{theorem}\label{app:G:t:pol}
Fix an integer $k\ge1$ and suppose $L^{B_0}\le Q\le Y^{1/3}$, with
$B_0$ sufficiently large and absolute. Suppose that
$N^{-c_k'}\le\delta\le1/2$ for sufficiently small
$c_k'>0$ depending on $k,C_0$.
Let $1\le b_0\le\delta^{-C_0}$ be integral for a fixed $C_0$ and let $E\ge1$, with
$h\ge Q^5 E$. Suppose for every edge, and $1\le i\le k$,
\begin{equation}\label{app:G:edgecondition}
   \left\|[u^i]\,b_0\big(P_x(q(m_e+u))-P_y(p(m_e+u))\big)
                                  \right\|_{\T}
              \le E (Q/h)^i .
\end{equation}
Here $\T=\R/\Z$. Then there is $A'\subset A$ with
$|\cE\cap ((A')^2\times\cP^2)|\gg\delta^{O(1)} YN^2$, an integer
$1\le b\ll\delta^{-O(1)}$, and a real number $T$ with $|T|\ll\delta^{-O(1)} E Y^{k+1}$
such that, for $x\in A'$,
\[
       P_x(t)=c_x+R_x(t)+T\log(t/(hx))+S_x(t).
\]
Here $c_x\in\R$, $bR_x\in\Z[t]$, $\deg R_x\le k$, and
on $|t-hx|\le Ch$ for every fixed $C>0$ and every $i\ge0$,
\[
                 h^i |S_x^{(i)}(t)|\ll_{C,i}\delta^{-O(1)} E .
\]
Implicit constants may depend on $k,C_0$.
\end{theorem}

The conclusion holds for any fixed finite number of coordinates
by successive restriction. No edges outside $\cE$ are needed.
Neither the edge sets nor the polynomials need be specified
independently of $Y$.

We deduce Theorem~\ref{app:G:t:pol} from Theorem~\ref{app:G:main}.
In this deduction a bounded quantity may have size
$O(\delta^{-O(1)})$ and a positive density means
$\gg\delta^{O(1)}$ in the original normalization.
Suppose the remaining degree is $d$, the denominator in
\eqref{app:G:edgecondition} is $b_1\ll\delta^{-O(1)}$ and the error parameter is
$E_1\ll\delta^{-O(1)}E$ with $E_1\ge1$. Take
\[
   \alpha_x=b_1[t^d]P_x,\qquad H_0=\frac{(h/Q)^d}{10 E_1}.
\]
Then $H_0\ge Q^{3d}$ for large $Y$ by the spare power
of $Q$ in the bound for $h$ and the choice of $c_k'$. Write the conclusion of Theorem~\ref{app:G:main} in
real numbers by changing $a_x$ by a multiple of $b$. Set
\[
          T_d=(-1)^{d-1}d\,\tau h^d/b_1 .
\]
The coefficient of $t^d$ in the order-$d$ Taylor polynomial
$J_x(t)$ of $T_d\log(t/(hx))$ about $hx$ is $\tau/(b_1 x^d)$.
Subtract from $P_x(t)$ the polynomial
\[
        \frac{a_x t^d}{bb_1}+J_x(t)+e_x(t-hx)^d
\]
with $e_x\ll\delta^{-O(1)} E h^{-d}$ chosen to cancel the leading coefficient
exactly. The Taylor remainder and its $i$th derivatives on
$|t-hx|\le Ch$ are $O_{C,i}(\delta^{-O(1)}Eh^{-i})$ by
$|T_d|\ll\delta^{-O(1)}E Y^{d+1}$.

On every retained edge the two logarithms after substitution differ
by a constant. The centers $qm_e,pm_e$ are $O(h)$ from $hx,hy$,
respectively. Therefore the coefficients of positive index $i$
in the resulting difference of the two Taylor polynomials are
$O(\delta^{-O(1)}E(Q/h)^i)$. The same holds for the terms with $e_x,e_y$.
The rational terms disappear modulo one upon multiplying by $bb_1$,
since $m_e$ is integral. This verifies \eqref{app:G:edgecondition} for
the reduced degree with a new bounded denominator and new error
parameter $\ll\delta^{-O(1)} E$. Iterating down to degree zero proves the theorem,
with $T=\sum_d T_d$, a common bounded denominator, and an adjusted
constant term. The retained edge density stays positive since the
number of steps is fixed.

At each step the new density is bounded below by a fixed
power of the original density times a constant. If necessary
decrease the density parameter at every step. Decreasing
$c_k'$ by a fixed factor accommodates all these losses.
The same argument covers any fixed finite number of
coordinates by decreasing $c_k'$ again.
\section{Expansion estimates}\label{app:G:ex}
We give the adjustment of \cite[Lemma A.1]{P} for the frequency power
$d$. For $S,T$ multisets in $[Y/10,10Y]$ with at most $M$
elements per unit interval, let the points carry arbitrary unit
residues $a_x\bmod b$, where $1\le b\le Y^{C_0}$ for fixed
$C_0$. Take $Y^{-1}\le\eps\le1$. The number of
$(x,y,p,q)\in S\times T\times\cP^2$ satisfying
\[
 |px-qy|\le\eps Q,\qquad q^d a_x\equiv p^d a_y\bmod b,
 \qquad (pq,b)=1,
\]
divided by $N^2$, is at most
\begin{equation}\label{app:G:mix}
 \ll M\left(N^{-c}\sqrt{|S||T|}
                +\frac{K_d(b)}{\phi(b)}
                             \frac{\eps|S||T|}{Y}\right),
 \quad K_d(b)=|\{\chi\bmod b:\chi^d=\chi_0\}|.
\end{equation}
Here $c>0$ is absolute, the implied constant can depend on $C_0,d$,
and $K_d(b)\le(2d)^{\omega(b)}=b^{o_d(1)}$ for large $b$
by the unit groups modulo prime powers. When $b=1$ all
constants are absolute.

We use the following elementary mean square estimate on
any real interval $I$,
\begin{equation}\label{app:G:separated}
  \int_I\left|\sum_{x\in S}c_x x^{it}\right|^2dt
                    \ll M(Y+|I|)\sum_{x\in S}|c_x|^2 .
\end{equation}
Split the multiset, in increasing order, into at most $2M$
classes separated by $1/2$. Within each class the frequencies
$Y\log x$ are separated by at least $1/20$. Rescale $t=2\pi Y u$.
Majorize each unit interval of $u$ by a translate of a fixed
multiple of a squared sinc whose Fourier transform is supported
inside $(-1/20,1/20)$. Only the diagonal terms of the square
remain in the integral against this majorant. Sum over the
unit intervals and use Cauchy--Schwarz across classes.

To prove \eqref{app:G:mix}, the location condition implies
$|\log(px/qy)|\ll\eps/Y$. Majorize the latter restriction by
a fixed multiple of a squared sinc function at scale $\eps/Y$,
whose Fourier transform is bounded by $O(\eps/Y)$ and supported
in $[-Y/\eps,Y/\eps]$. Orthogonality of the characters modulo
$b$ gives a bound, before division by $N^2$, of the form
\[
  \ll\frac{\eps}{Y\phi(b)}
       \sum_{\chi\bmod b}\int_{-Y/\eps}^{Y/\eps}
          |S_\chi(t)T_\chi(t)|\,|D_{\bar\chi^d}(t)|^2\,dt,
\]
where $S_\chi(t)=\sum_{x\in S}\chi(a_x)x^{it}$, analogously
for $T$, and $D_\psi(t)=\sum_{p\in\cP}\psi(p)p^{it}$.
The integral of $|S_\chi|^2$ on this range is
$O(MY|S|/\eps)$ by the separated frequency mean square bound,
splitting $S$ into $O(M)$ separated sets. The analogous
estimate holds for $T$.

For $|t|\le Y^2$ the prime estimate used in \cite[Lemma A.1]{P}
gives
\[
             |D_\psi(t)|
              \ll \mathbf1_{\psi=\chi_0}\frac{N}{1+|t|}
                            + N^{1-c/2}
\]
when $Q\ge L^{B_0}$ with $B_0$ sufficiently large.
Here are details of this estimate, valid also
for $|t|\le Y^{C_2}$ with any fixed $C_2>0$, with constants
depending on $C_2$. Take a smooth
function $W$ supported in $[1,2]$, equal to one except
within $Q^{-1/2}$ of the endpoints there, with derivatives
of order $j$ bounded by $O_j(Q^{j/2})$. Its Mellin transform
on $1/2\le\Re z\le 2$ is
$\ll_j (1+|z|)^{-1}(1+|z|/\sqrt Q)^{-j}$
by integration by parts. Mellin inversion of
$\sum_m\Lambda(m)\psi(m)m^{it} W(m/Q)$ uses
$-L'/L(z-it,\psi)$. For the primitive inducing character,
shift from $\Re z=2$ to $\Re z=1/2+1/\log(bYQ)$.
Off the pole at $z=1+it$ in the principal case, the usual
partial fraction formula over zeros within height one and
the $O(\log(b(2+|v|)))$ local zero count at height $v$
bound this logarithmic derivative on the new line by
$O(\log^2(bYQ(2+|\Im z|)))$ using \cite{D}. The new integral
is $O(\sqrt Q\log^3(bYQ))$. The residue is
$\int_Q^{2Q}u^{it} W(u/Q)\,du$ in the principal case.
Removing the smoothing and prime powers costs
$O(\sqrt Q\log^2 Q)$, and the same estimates hold for
every subinterval of $[Q,2Q]$ by smoothing its endpoints,
with intervals shorter than $2\sqrt Q$ treated trivially.
Partial summation gives the main term
$\int_Q^{2Q}u^{it}/\log u\,du$ in the principal case.
This integral is bounded by parts and removing primes
dividing $b$ costs $O(\log(2b))$.
The error term in the prime bound contributes the first term of
\eqref{app:G:mix} by Cauchy--Schwarz. For the main term use the
trivial bounds $|S|,|T|$ and integrate $(1+|t|)^{-2}$,
with just $K_d(b)$ characters contributing. This proves
\eqref{app:G:mix}.

For this display only let $e(S,T)$ denote the number of prescribed edges from $S$
to $T$. Applying \eqref{app:G:mix} with $b=1$, $\eps=1$ and
$M=2$ gives
\begin{equation}\label{app:G:mixbase}
  e(S,T)/N^2\le C\left(N^{-c}\sqrt{|S||T|}+|S||T|/Y\right).
\end{equation}
In particular if the density is
$\Delta=|\cE|/(|A|N^2)$ and $\Delta\ge C' N^{-c}$ for a
sufficiently large absolute $C'$, then $|A|\gg\Delta Y$.

\section{Geometry of the labelled points}\label{app:G:points}
We include details of the adaptation of \cite[Sections 6--8]{P} to
powers, using two thresholds for retaining edges. Write
\[
  D_{r,s}(x,y)=
       \max\big(|rx-sy|/Q,\ H_0\|s^d\alpha_x-r^d\alpha_y\|_{\T}\big).
\]
All edges satisfy $D_{p,q}\le1/10$. A cluster of diameter $C_1$
is a subset of $A\times\cP$ with $D_{r,s}(x,y)\le C_1$
for every pair $(x,r),(y,s)$ in the subset.
Every diameter used before a lift is bounded independently of $Y$.
Constants in the following local arguments can depend on these
fixed diameters and on $d$.

\subsection*{Geometry of clusters}
We record three facts and their proofs.
\begin{enumerate}
\item If $(x,p),(z,r)$ have two common neighbours $(y_i,q_i)$
of distinct prime labels at diameter $C_1$, then
$D_{p,r}(x,z)\ll_d C_1$. The location estimate is immediate.
For $F=r^d\alpha_x-p^d\alpha_z$ one has
$\|q_i^d F\|_{\T}\le 2(2Q)^d C_1/H_0$ for $i=1,2$.
The two nearest integers are compatible because their
cross-multiplied errors sum to less than $1$ by $H_0\ge Q^{3d}$.
As $q_1^d,q_2^d$ are coprime this gives
$\|F\|_{\T}\ll_d C_1/H_0$. Thus two clusters meeting in
two points of different prime labels have union of diameter
$O_d(C_1)$.

\item If
$D_{p,q}(x,y),D_{p,q}(x',y'),D_{r,s}(x,x')\le C_1$,
then $|ry-sy'|\ll C_1 Q$. Moreover, given $y,y',r,s$,
there is at most one possible prime $p$ for which these three
bounds hold yet $D_{r,s}(y,y')>C_d C_1$, for a large
fixed $C_d$. Indeed for $F=s^d\alpha_y-r^d\alpha_{y'}$
we have $\|p^d F\|_\T\le3(2Q)^d C_1/H_0$, so two choices
of $p$ give the previous compatibility calculation.

\item In a cluster through $(x,p_*)$ of diameter $C_1$
using at least two prime labels one can choose $\beta$ such that
\begin{equation}\label{app:G:root}
     p_*^d\beta=\alpha_x \text{ in }\T,\qquad
     \|r^d\beta-\alpha_{x'}\|_\T
                  \ll_d C_1/(Q^d H_0)
\end{equation}
for all $(x',r)$ in the cluster. First use a label $q\ne p_*$
and choose lifts of $\alpha_x,\alpha_y$ to real numbers
with $|q^d\alpha_x-p_*^d\alpha_y|\le C_1/H_0$ by coprimality.
Take $\beta=\alpha_x/p_*^d$ in these representatives.
For any other point the error $r^d\beta-\alpha_{x'}$ becomes
$O_d(C_1/H_0)$ modulo one upon multiplication by either $p_*^d$
or $q^d$, giving the conclusion.
\end{enumerate}

\subsection*{Covering and regularity}
Put $\eta=N^{-1/100}$.
For any fixed $C_1\ge1$ there exists a family of clusters $K$
of diameter $O_d(C_1)$ of total size $O_{d,C_1}(|A|N)$,
such that a point of any cluster $S$ of diameter $\le C_1$
and size $\ge\eta N$ belongs to some $K$ with $|K|\ge|S|$.
Also, except at $O_{d,C_1}(|A|\eta^{-4})$ points $(x,p)$,
the union of all such clusters $S$ through the point is empty
or has diameter $O_d(C_1)$.

To prove these assertions, greedily choose clusters $F_i$ of
diameter at most $C_1$ and size at least $\eta N$, each time
choosing one of largest size whose intersection with each
previous choice contains at most one prime label. We say
two clusters meet strongly if they share two labels in their
intersection. Each cluster contains $O(C_1)$ points per label
by separation of $A$. Each $F_i$ therefore contains
$\gg(\eta N)^2$ pairs of points with distinct labels, disjoint as pairs
from those of other $F_j$. There are $O_{C_1}(|A|N^2)$
possible pairs by their location condition, so
$\#\{i\}\ll_{C_1}|A|\eta^{-2}$. Moreover only
$O_{d,C_1}(\eta^{-2})$ of the $F_i$ can have a point with
$px$ within $O_d(C_1 Q)$ of a fixed real number, since the
whole cluster then lies in such a range and there are just
$O_{d,C_1}(N)$ available points there.

Enlarge each $F_i$ by all clusters of diameter $\le C_1$
meeting it strongly. Each enlargement has diameter $O_d(C_1)$
by applying the first geometry fact twice. Two enlargements
that intersect but do not meet strongly share $O_{d,C_1}(1)$
points, and there are $O_{d,C_1}(|A|\eta^{-4})$ such pairs
by the preceding local count. Every $S$ under consideration
meets some $F_i$ strongly by maximality. At a point outside
these exceptional intersections all the enlargements through
the point meet each other strongly, which proves regularity.
For the covering, at each covered point take an $S$ through
it of largest size and assign the point to the first $F_i$
meeting this $S$ strongly. Then $|F_i|\ge|S|$ by the greedy
rule. Take $K_i$ to be $F_i$ together with all points assigned
to it. The sum of the sizes of the $F_i$ is at most
$|A|N+O_{d,C_1}(|A|\eta^{-4})$ by counting their pairwise
intersections, proving the required total bound.

\subsection*{How clusters move along edges}
Fix a prime $p_*$. For an edge $(x,y,p,q)$ count the triples
$(x',y',s)$ with
\[
 D_{p,q}(x',y'),D_{p_*,s}(x,x')\le C_1,\qquad
 D_{p_*,s}(y,y')> C_d C_1.
\]
Also count the tuples $(x_i,y_i,s_i)_{i=1,2}$ with
\begin{align*}
 D_{p,q}(x_i,y_i)&\le C_1,\qquad
 D_{p_*,s_1}(x,x_1),D_{s_1,s_2}(x_1,x_2)\le C_1,\\
 D_{s_1,s_2}(y_1,y_2)&>C_d C_1.
\end{align*}
The first count summed over edges is $O_{d,C_1}(|A|N^2)$.
Indeed there are $O_{d,C_1}(|A|N)$ choices of $y,y',s$
by location, at most one $p$ by the second geometry fact,
$N$ choices of $q$ and boundedly many choices for $x,x'$.
The second count summed over edges is $O_{d,C_1}(|A|N^3)$
by using the first count on $x_i,y_i,s_i$, summing over $s_1$
in place of $p_*$, and allowing boundedly many choices of $x,y$.
For this last argument the first count has the same bound if
the original edge condition is relaxed to $D_{p,q}\le C_1$.

Outside $O_{d,C_1}(|A|N^{1.05})$ edges the two counts are
at most $N^{.95}$ and $N^{1.95}$ respectively. On such an edge
suppose $S_1$ is a cluster of diameter $\le C_1$ through
$(x,p_*)$, size $\ge N^{.989}$, each of whose points $(x',s)$
has a corresponding $y'$ with $(x',y',p,q)\in\cE$.
The targets $(y',s)$ are distinct by the location condition
in \eqref{app:G:pos}. On these targets join pairs of diameter
$\le C_d C_1$. The first count shows $(y,p_*)$ has all but
$o(|S_1|)$ neighbours, while the second shows that all but
$o(|S_1|^2)$ pairs are joined. Retain the targets of degree at
least $3|S_1|/4$. This retains $(y,p_*)$ and at least half
the targets. Any two retained points have common neighbours
of two different prime labels, so the retained set $S'$ is
a cluster of diameter $O_d(C_1)$ by the first geometry fact.
Each point in $S'$ still has a preimage in $S_1$ along an edge
with the original labels $p,q$.

Below we track all losses by powers. A quantity bounded below by
a positive constant times a fixed power of $\delta$ can be taken
much larger than any preassigned fixed negative power of $N$
by choosing $c_d$ small enough. There are only finitely many
such requirements. In particular we will not iterate a loss
depending on $\delta$ for a growing number of steps.

\section{A spectral comparison}

Use the measure $\mu$ of mass $1/Y$ at each vertex, so the
whole space has measure at most two. An integral kernel $T(x,y)$
acts using this measure. For a subgraph put
\[
  T(x,y)=\frac{Y}{N^2}\#\{(p,q):(x,y,p,q)\text{ is retained}\}.
\]
The row and column integrals are at most one by separation.
Write $e(S,T_1)$ for the number of edges from $S$ to $T_1$
divided by $YN^2$. This equals
$\langle \one_S,T\one_{T_1}\rangle$. Inner products on real
functions use $d\mu$. In this normalization integration of a
product of $l$ edge kernels over $l+1$ vertices counts paths
of length $l$ divided by $YN^{2l}$, with all labels counted.

For $\eps=N^{-c}$ with $c=1/3$ we have the entrywise comparison
\begin{equation}\label{app:G:dom}
 0\le T(x,y)\le B_*(x,y)+E_*(x,y),\qquad
 |B_*(x,y)|\ll1,\qquad \|E_*\|_{\rm op}\le\eps .
\end{equation}
Indeed the squared sinc majorant from Section~\ref{app:G:ex} gives
\[
 T(x,y)\le\frac{Y}{N^2}\sum_{p,q\in\cP}F(Y\log(px/qy))
 =\int_{-Y}^Y w(t)(x/y)^{it}\,dt,
 \qquad w(t)=\widehat F(t/Y)\frac{|\sum_{p\in\cP}p^{it}|^2}{N^2},
\]
absorbing the Fourier normalization in $F$. The prime estimate
there has error $O(N^{-1/3})$ after division by $N$, for $B$
sufficiently large, so $0\le w(t)\le C(1+|t|)^{-2}+O(N^{-2/3})$.
Use the weight $\min(w(t),C(1+|t|)^{-2})$ for $B_*$ and the
remainder for $E_*$. The former has bounded integral. The
latter gives operator norm $O(N^{-2/3})$ by the same separated
frequency estimate
\[
 \int_{-Y}^Y\left|\int f(x)x^{it}\,d\mu(x)\right|^2dt\ll\|f\|_2^2.
\]
Applying the comparison to $|f|,|g|$ yields
\begin{equation}\label{app:G:weighted}
 |\langle f,Tg\rangle|
 \ll \|f\|_1\|g\|_1+\eps\|f\|_2\|g\|_2 .
\end{equation}

\section{A dense relation detecting paths}\label{app:G:pathsec}

Prune the initial graph at minimum degree $d_0N^2$, where
$d_0=\delta/8$. At most $2d_0|A|N^2$ edges are lost. In
particular the pruned graph is nonempty. In this section $T$ denotes the kernel on the surviving vertices.

\begin{lemma}\label{app:G:paths}
There is a number $\kappa\gg\delta^{O(1)}$, independent of
$\sigma$, with the following property. For any $0<\sigma\le\kappa/10$
bounded below by a constant times a fixed positive power of
$\delta$, there is a set $U_0$ of measure at least $\kappa$ with
\begin{equation}\label{app:G:reach}
 \langle\one_S,T^4\one_{T_1}\rangle\ge\beta
 \quad\text{if } S,T_1\subset U_0,\quad \mu(S),\mu(T_1)\ge\sigma .
\end{equation}
Here $\beta\gg(\delta\sigma)^{O(1)}$. The upper bound on $c_d$
may depend on the fixed power in the lower bound for $\sigma$.
\end{lemma}

\begin{proof}
The total measure $m$ satisfies $d_0\ll m\le2$ by the minimum
degree and \eqref{app:G:weighted}. Put $r=\eps^{1/8}$. In an
orthonormal real eigenbasis $f_j$ of $T$, retain $|\lambda_j|\ge r$
and restrict all sums below to these indices. Write $J$ for
this truncation of $T$, $M=\sum_j\lambda_j^2$ and
$g=\sum_j|\lambda_j|f_j^2$. Row Cauchy--Schwarz gives
$\lambda_j^2 f_j^2\le T(f_j^2)$, hence $r^2g\le Tg$.
Since $\|g\|_1\le M/r$, \eqref{app:G:weighted} gives
$r^2\|g\|_2\ll M/r+\eps\|g\|_2$, so $\|g\|_2\ll M/r^3$.
By Cauchy--Schwarz against $T$ and \eqref{app:G:dom},
\begin{align*}
 M^2&=\left(\iint T(x,y)J(x,y)\,d\mu(x)d\mu(y)\right)^2
 \ll\iint T(x,y)J(x,y)^2\,d\mu(x)d\mu(y)\\
 &\ll M+\eps\sum_{i,j}|\lambda_i\lambda_j|\|f_if_j\|_2^2
 = M+\eps\|g\|_2^2 .
\end{align*}
Indeed $\iint J(x,y)^2\,d\mu(x)d\mu(y)=M$, and expanding this
square against $E_*$ gives the forms $\langle f_if_j,E_*(f_if_j)\rangle$.
Since $\eps/r^6=o(1)$, this proves $M\ll1$.

Put $K=J^2$ using operator composition, $a(x)=1+K(x,x)$ and
$F(x,y)=K(x,y)^2/(a(x)a(y))$. Then $0\le F\le1$ by positivity
of $K$ as a quadratic form. We have $\int a=m+\tr K=m+M\ll1$
and $\|K-T^2\|_{\rm op}\le r^2$. Thus
\[
 \iint F\ge\frac{(\iint K)^2}{(\int a)^2}
 \gg (d_0^2-r^2)^2m^2\gg d_0^6,
\]
since $\langle\one,T^2\one\rangle\ge d_0^2m$ and $r=o(d_0)$.
Take $D=\one_{F\ge h}$, $h=c_0d_0^6$, $\kappa=c_1d_0^6$,
with sufficiently small absolute constants so $\iint D\ge4\kappa$.
On every rectangle,
\[
 h D(S,Z):=h\int_{S\times Z}D\le\int_{S\times Z} F
 \le\langle\one_S,T^2\one_Z\rangle+O(r^2).
\]
Indeed replace one factor $K$ by $T^2$ in the numerator.
The error is at most $r^2\sum_j\lambda_j^2$ by expanding the
other factor and testing on $\one_S f_j/a,\one_Z f_j/a$.
The remaining multiplier $K(x,y)/(a(x)a(y))$ has modulus at
most one and $T^2$ has nonnegative entries.

Choose $z$ with law $\mu/m$ and take $U_0=\{x:D(x,z)=1\}$.
Its expected measure is at least $2\kappa$, so its measure is
at least $\kappa$ with probability at least $\kappa/2$.
Call $(x,y)$ bad if $\int D(x,w)D(y,w)\,d\mu(w)<v=\kappa\sigma^2/100$.
The expected mass of bad pairs in $U_0^2$ is at most $mv$.
Fix a choice with $\mu(U_0)\ge\kappa$ and bad mass at most
$\sigma^2/2$. For $S,T_1$ as in the lemma let
$A_S(w)=\int_S D(x,w)\,d\mu(x)$ and similarly for $T_1$.
Then $\int A_S A_{T_1}\ge v\sigma^2/2$, so
$\int\min(A_S,A_{T_1})\ge v\sigma^2/4$ since both are at most two.
Take $Z=\{T^2\one_S\le T^2\one_{T_1}\}$. The rectangle bounds give
\[
 \int\min(T^2\one_S,T^2\one_{T_1})
 \ge h\big(D(S,Z)+D(T_1,Z^c)\big)-O(r^2)\gg hv\sigma^2,
\]
choosing $c_d$ small enough that $r^2=o(hv\sigma^2)$.
Squaring and using Cauchy--Schwarz gives \eqref{app:G:reach} with
$\beta=c_2(hv\sigma^2)^2$ for a sufficiently small absolute $c_2$.
\end{proof}

\section{A subgraph stable under deletions}\label{app:G:stable}
Take
\[
    t_0=d_0\kappa/100,\qquad \sigma=c_3 t_0^4 ,
\]
where $c_3$ is sufficiently small and absolute. This is
permissible since $\kappa$ in Lemma~\ref{app:G:paths} was independent
of $\sigma$. Take $U_0,\beta$ as in that lemma.
By bipartite pruning between $U_0$ on one side and all
vertices on the other there are $U\subset U_0$ and $W$
in the vertex set with
\begin{equation}\label{app:G:uw}
       \mu(U),\mu(W)\ge t_0,\qquad
       \deg_W(u),\deg_U(w)\ge t_0 N^2\quad(u\in U,w\in W).
\end{equation}
Indeed the initial mass between the two sides is at least
$d_0\kappa$ and deletions at threshold $t_0 N^2$ cost at
most $4t_0$ in total. Membership of a vertex in both sets
poses no problem.

Put $V_0=U\cup W$ and $t_1=\min(t_0,\beta/1000)$.
For $1\le i\le4$ form $V_i$ from $V_{i-1}$ by adjoining
all vertices with at least $t_1 N^2$ neighbours counted
with labels in $V_{i-1}$. Use the graph induced on $V_4$.
The total mass of length-four paths starting in $U$ that
leave $V_i$ at their $i$th step for the first such failure
is at most $2t_1$. This follows by summing first over the
edge from $V_{i-1}$ to the complement of $V_i$, and using
row and column sums at most one on all other steps.
Hence \eqref{app:G:reach} for subsets of $U$ retains a lower bound
$3\beta/4$ on this induced graph.

We now describe how to maintain this graph through
$\lfloor(\log Y)^{10}\rfloor$ lifts. Fix $\gamma=10^{-4}$.
At each lift one may delete any symmetric collection of edges
of normalized mass at most $N^{-\gamma/2}$, called external
deletions. Additionally prune vertices as follows, dropping
all incident edges when a vertex is pruned.
\begin{itemize}
\item On $U,W$ require the two conditions of \eqref{app:G:uw} with
threshold $t_0 N^2/2$ into the respective surviving sets.
\item For a vertex in $V_i\setminus V_{i-1}$ require at least
$t_1 N^2/2$ neighbours among the survivors in $V_{i-1}$.
\end{itemize}
Delete failing vertices one at a time until all conditions hold.

The total mass of external deletions is at most $N^{-\gamma/4}$
by the lower bound on $Q$ with $B$ sufficiently large.
For example $B>10^6$ suffices for the comparison
$(\log Y)^{10}=o(N^{\gamma/4})$.
For \emph{every prefix} of the pruning, with $R$ the set of
all vertices pruned so far across the lifts, we have
\begin{equation}\label{app:G:prefix}
   (t_1/2)\mu(R)\le N^{-\gamma/4}
                          + C\mu(R)^2+C\eps\mu(R).
\end{equation}
Indeed each vertex had at least the original required degree
into the original designated set. At pruning, at least
$t_1N^2/2$ of these edges have been deleted externally or
lead to already pruned vertices. Count the latter by
\eqref{app:G:weighted} on the original graph. Since each pruning
adds only $1/Y$ to $\mu(R)$, \eqref{app:G:prefix} precludes
crossing $t_1/(8C)$ for large $Y$ and sufficiently small
$c_d$. Thus
\[
                   \mu(R)\ll N^{-\gamma/4}/t_1.
\]
In consequence both surviving $U,W$ have measure at least
$t_0/2$. The mass lost in length-four paths through all
deletions is at most $4(N^{-\gamma/4}+2\mu(R))$,
by summing over one missing edge at a time. The path bound
\eqref{app:G:reach} for the surviving $U$ holds with $\beta/2$.
These estimates apply over the entire sequence of lifts.
In particular the cost of pruning is incurred cumulatively,
without multiplying a factor $1/t_1$ at every lift.

\section{One lift}\label{app:G:one}
We use the geometry, covering, regularity and movement facts
in Section~\ref{app:G:points} at a fixed number of fixed radii. They apply
to arbitrary prescribed edges. We describe the parameters
in detail. Write $U,W,V_i$ for their surviving portions,
$\cE'$ for the current graph and $H$ for the current
frequency scale. We always have $H\ge Q^{3d}$.

\subsection*{Starting in $U$}
Join $(x,p)$ to $(y,q)$ on $V_4\times\cP$ for every
edge $(x,y,p,q)\in\cE'$. Each degree is at most $N$.
The number of length-two walks with middle point $(u,r)$,
$u\in U$, is at least $t_0^3 YN^3/8$, by Cauchy--Schwarz
over $r$ using \eqref{app:G:uw} with the halved threshold.
There are $O(YN^2)$ possible ordered endpoint pairs by
location. Walks with equal prime labels at the two endpoints
number $O(YN^2)$ since there is at most one neighbour per
label at a middle point. Endpoint pairs having fewer than
$\sigma N$ common neighbours account for $O(\sigma YN^3)$
walks. Thus $\gg t_0^3 YN^3$ walks remain for small $c_3$.
The common neighbours for each of these endpoint pairs form
a cluster of bounded diameter by the first geometry fact.
Each middle point accounts for at most $N^2$ walks.
Consequently there are at least $\alpha N$ choices for $p_*$
for which at least $4\sigma Y$ points $(u,p_*)$ with
$u\in U$ lie in these clusters, where
$\alpha=c_4 t_0^3$ for a sufficiently small absolute $c_4$.

\subsection*{Choice of edges}
Take radii $C_i=C_0D_d^i$ for $0\le i\le12$,
where $C_0$ covers the preceding diameters and $D_d$ covers
the increase from covering and moving a cluster above.
All are fixed in terms of $d$. Apply the covering and
regularity estimates with parameter $N^{-.01}$ and the
movement estimates at the resulting covering diameters.
We may
choose $p_*$ among the available labels and nested symmetric sets
$\cE_s\subset\cE_w\subset\cE'$ for which
\begin{align}
   \frac{|\cE'\setminus\cE_s|}{YN^2}
       &\ll_d \alpha^{-1}(\theta+N^{-.8}),\label{app:G:strong}\\
   \frac{|\cE'\setminus\cE_w|}{YN^2}
       &\ll_d \alpha^{-1} N^{-\gamma},                 \label{app:G:weak}
\end{align}
where $\theta=c_5\alpha\beta$ for a sufficiently small
$c_5=c_5(d)>0$. We spell out the properties used.
\begin{enumerate}
\item The endpoints of all retained edges, and at least
$3\sigma Y$ of the starting points in $U$, are regular at
all radii with label $p_*$. Thus through any such point
the union of clusters of diameter $\le C_i$ and size
$\ge N^{.99}$ is empty or has diameter $O_d(C_i)$.
\item Both exceptional counts for moving clusters at the
covering diameters are at most $N^{.95},N^{1.95}$
respectively on the retained edges.
\item Given any such covering cluster $K$ through $(x,p_*)$
and any retained $(x,y,p,q)$, at least a fraction $\xi$
of $(x',s)\in K$ have a $y'$ with $(x',y',p,q)\in\cE'$.
Here $\xi=\theta$ on $\cE_s$ and $\xi=N^{-\gamma}$
on $\cE_w$.
\end{enumerate}
Choose $p_*$ uniformly among the available primes. The
expected number of irregular vertices is $O_d(\alpha^{-1}N^{-.96}Y)$.
At each radius we discard
$O_d(YN^{1.05})$ edges for movement. For the last condition, fix $K,p,q$.
When the condition fails, fewer than $\xi|K|$ of the pairs
in $K$ can occur as $(x,p_*)$ of a witnessing edge, and
$y$ is unique. Sum the covering sizes $O_d(YN)$ and divide
by $\alpha N$ to average over the choices of $p_*$.
Markov's inequality gives the simultaneous bounds, deleting
edges in both directions. The strong threshold exceeds the
weak one for sufficiently small $c_d$. The exceptional counts,
regularity and covering here concern the graph before the
present lift.

\subsection*{Reaching the vertices}
Start at the regular initial points of $U$. Follow $\cE_s$
for four steps, adjoining all neighbours at each step.
By \eqref{app:G:strong} and the choice of $c_5$, deletion of the
other edges loses at most $\beta/4$ in normalized paths of
length four. The path lower bound for the current $U$
therefore implies that fewer than $\sigma Y$ points of $U$
are unreached.

Now follow $\cE_w$ for one step. If $R_U$ is the former
unreached part of $U$ and $R_W$ is the part of $W$ still
unreached, then
\[
    (t_0/2)\mu(R_W)
       \le O_d(\alpha^{-1} N^{-\gamma})
             + C\sigma\mu(R_W)
             + C\eps\sqrt{\mu(R_W)\sigma}.
\]
Indeed all edges counted by the degree requirement into $U$
must have been deleted or lead into $R_U$.
This uses \eqref{app:G:weak} and \eqref{app:G:weighted}.
Since $\eps=N^{-1/3}$ and $C\sigma<t_0/4$, we obtain
$\mu(R_W)\ll_d\delta^{-O_d(1)}N^{-\gamma}$.
A second weak step gives the same type of bound for the
unreached part of $U$ by its degree requirement into $W$.
For this step the total mass of edges ending in $R_W$
is at most $\mu(R_W)$ by the column sum bound.
For each of $V_1,\dots,V_4$ use one further weak step
and the same argument with threshold $t_1/2$. There are
only four additional steps. The unreached set has final
measure $O_d(\delta^{-O_d(1)}N^{-\gamma})$.

\subsection*{Frequency compatibility}
With each step a reached vertex $x$ has a cluster through
$(x,p_*)$. Given this for the source of a retained edge,
take the covering cluster of at least the same size.
Use the fraction in property 3 and move that set of points
along the edge as in Section~\ref{app:G:points}.
This gives a cluster at the target of at least $\xi/2$
times the size at the source and diameter at most the next
radius. The useful set contains the source point, and the
target cluster contains the target point. There are at most
four strong and six weak steps. Including one more
weak step for checking edges, every required size is at least
\[
          \sigma N(\theta/2)^4(N^{-\gamma}/2)^7
                               \ge N^{.995}
\]
for sufficiently small $c_d$ and large $Y$. This exceeds
the requirements above for covering, movement and regularity.

Use the root construction of the third geometry fact at
each reached vertex $x$, with the regular union at the last
radius, to choose $\beta_x$ with $p_*^d\beta_x=\alpha_x$
in $\T$. On each edge $(x,y,p,q)\in\cE_w$ with reached
endpoints, perform the last movement from $x$ to $y$.
For corresponding source and target points with a common
prime label $r\ne p_*$ the two root estimates and their
edge give
\[
       \|r^d(q^d\beta_x-p^d\beta_y)\|_\T\ll_d H^{-1}.
\]
Multiplication by $p_*^d$ instead gives $1/(10H)$ by the
original edge. Coprimality and $H\ge Q^{3d}$ imply that
the two nearest integers agree after cross multiplication.
It follows that
$\|q^d\beta_x-p^d\beta_y\|_\T\le1/(10p_*^dH)$.

Externally delete the edges outside $\cE_w$ and all edges
incident to unreached vertices. Their mass is
$O_d(\delta^{-O_d(1)}N^{-\gamma})\le N^{-\gamma/2}$.
Pruning restores the required degree conditions. This proves
the lift at the new scale $p_*^dH$ with the stated cumulative
control.

\section{Returning from the last scale}\label{app:G:return}
Perform $\lfloor(\log Y)^{10}\rfloor$ lifts. If $D_*$ is
the product of the lifting primes, the last frequency scale
is $H_*=D_*^d H_0$, exceeding every fixed power of $Y$,
and the last frequencies $\alpha_x^*$ obey
$D_*^d\alpha_x^*=\alpha_x$ in $\T$.

We give the parameter details for the last step of the argument.
The final graph has minimum degree at least $t_1N^2/2$.
Put $l=\lceil 2\log Y/\log N\rceil$. From any vertex,
walk $l$ steps without using any prime in both the first
and second label positions. Each step excludes at most
$(2l+1)N$ edges. The remaining
$(t_1 N^2/4)^l$ paths or more outnumber $(Y+1)(l!)^2$.
Indeed $t_1\ge N^{-1/10}$ for our choice of $c_d$,
and $\log l\le\log(3\log Y)$ is at most
$\tfrac1{10}\log N$ for large $B$. By uniqueness given
the ordered labels there are two paths with distinct ratios
of the two prime products and the same endpoint, since
the two products on each path are coprime. Closing the walk
gives two distinct products $R,S$ with
\[
     \|(R^d-S^d)\alpha_x^*\|_\T
        \le 2l(2Q)^{2ld}/H_* .
\]
As $(2Q)^{2ld}\le Y^{O_d(1)}$, we get reduced fractions
and small real residuals
\[
 \alpha_x^*=a_x/b_x+\rho_x\pmod1,\qquad
 b_x\le Y^{O_d(1)},\qquad |\rho_x|\le Y^{O_d(1)}/H_*.
\]
On every remaining edge the rational difference
$q^da_x/b_x-p^da_y/b_y$ is an integer by size, and
\begin{equation}\label{app:G:res}
             |q^d\rho_x-p^d\rho_y|\le1/(10H_*).
\end{equation}

Let $b=\max b_x$. Temporarily discard edges whose labels
are not coprime to $b$, at cost $O_d(N\log Y)=o(t_1N^2)$
per vertex. On the component of a vertex with denominator
$b$ all denominators are $b$, since on an edge with
$b_x=b$ the rational identity forces $b\mid b_y$.
Apply the character version of the expansion estimate in
Section~\ref{app:G:ex} to this component with unit residues $a_x$.
Its minimum degree gives
\[
 t_1\ll_d N^{-c}+
       \frac{\#\{\chi\bmod b:\chi^d=\chi_0\}}{\phi(b)}
       \ll_d N^{-c}+ b^{-1/2}.
\]
Here $c>0$ is absolute and the second inequality follows
from the prime power unit groups. Thus $b\ll_d t_1^{-2}<Q$.
Returning to the full final graph, all its edges have equal
denominators at the two endpoints, since both labels are
coprime to all denominators.

For the real residuals set $u_x=(x/Y)^d\rho_x$,
$D_0=1/(H_*Q^d)$, and let $u$ be a median of $u_x$ on the
surviving $U$. By \eqref{app:G:res} an edge gives
\[
        u_y=\left(\frac{q y}{p x}\right)^d u_x+O_d(D_0)
                    =(1+O_d(1/Y))u_x+O_d(D_0)
\]
with positive multiplier. The latter formula persists along
any path of length at most four with changed constants.
All but at most $2\sigma Y$ of the vertices in $U$ therefore
satisfy
\begin{equation}\label{app:G:med}
                |u_x-u|\ll_d D_0+|u|/Y.
\end{equation}
Indeed if at least $\sigma Y$ vertices lie above a sufficiently
large upper threshold in \eqref{app:G:med}, they are joined by a
length-four path to the vertices at or below the median,
contradicting the positive multiplier formula. Both sets
have the required size by $\mu(U)\ge t_0/2$. The lower
threshold is the same argument with signs reversed.
The neighbours of all these good vertices also satisfy
\eqref{app:G:med} with an enlarged constant.

Choose a common denominator occurring on at least a fraction
$1/b$ of the good vertices of $U$, and restrict to those
vertices and their neighbours. This keeps
$\gg t_0^2 b^{-1} YN^2$ edges, all with the same denominator.
We claim
\[
                    |u|\ll_d \delta^{-O_d(1)} YD_0.
\]
If $|u|$ exceeds a sufficiently large constant
times $YD_0$, use
\[
        v_x=Y(\rho_x/u)^{1/d}=Y^2/x+O_d(1).
\]
By \eqref{app:G:med} the positive roots exist, and the multiset
has bounded occupancy on unit intervals. By \eqref{app:G:res}
the retained edges satisfy $|qv_x-pv_y|\ll_d QYD_0/|u|$.
Apply the unweighted expansion estimate of Section~\ref{app:G:ex}
with labels reversed and location tolerance
$\max(Y^{-1},C_d YD_0/|u|)$, for a sufficiently large
constant $C_d$. It gives
\[
            t_0^2/b\ll_d N^{-c}+Y^{-1}+ YD_0/|u|.
\]
This proves the claim. Thus
\[
     \rho_x=uY^d/x^d+O_d(\delta^{-O_d(1)}D_0).
\]
Multiply the frequency formula by $D_*^d$, recalling
$H_*=D_*^dH_0$, to obtain Theorem~\ref{app:G:main}.

\clearpage
\part{Cancellation with marked primes}\label{app:part:H}
We prove the estimate used at the last length, allowing
the number of prime factors to grow. Use $L=\log X$,
$R=\log L$, $r=\log R$ and the ranges
\[
  e^{R/r}\le P\le L^2,\qquad L^{B_0}\le Q,\qquad
  Q^{20}\le h\le\exp(C_* R^2),\qquad 0\le j\le r ,
\]
where $C_*>0$ is fixed and $B_0$ is a sufficiently large
absolute constant. Take any set $\cP$ of primes in $[P,2P)$
with $V_P=\sum_{p\in\cP}1/p\ge R^{-5}$, and all primes
$\cQ$ of $[Q,2Q)$ with $V_Q=\sum_{q\in\cQ}1/q$. Set
\[
 \nu(n)=V_P^{-j}\sum_{p_1,\dots,p_j\in\cP}
              \one_{p_1\cdots p_j\mid n},\qquad
 W(n)=V_Q^{-1}\sum_{q\in\cQ}\one_{q\mid n},\qquad
 f(n)=\lambda(n)\nu(n)W(n).
\]
The sum is over ordered tuples with repetitions, and the
empty tuple gives $\nu=1$. The arithmetic estimates below will also apply
to these weights separately.

\begin{theorem}\label{app:H:thm}
Fix a dimension bound $m$ and degree bound $k$. There is
$\eta=\eta(m,k)>0$ such that, with $T=P^\eta$,
\[
 \frac1{Xh}\sum_{X\le u<2X}\ 
  \sup_{I,g,F,\psi,G/\Gamma}
      \left|\sum_{n\in I} f(n)\psi(n)F(g(n)\Gamma)\right|
                       \ll_{C_*,m,k} T^{-1}.
\]
Here $I\subset[u,u+h)$ is an interval, $G$ is a connected simply
connected nilpotent group of dimension at most $m$, $\Gamma$ a
lattice and $g$ a map with polynomial logarithmic coordinates of
degree at most $k$. We equip $G/\Gamma$ with a Mal'cev basis
of rationality at most $T$ in the convention of \cite{GT}, with its
associated metric. The functions $F,\psi$ have modulus at most
one, $F$ is Lipschitz with constant at most $T$, and $\psi$
has period at most $T$. All these data may vary with $u$.
\end{theorem}

\paragraph{Power bounds.}
A polynomial bound in a parameter $T\ge2$ means $O(T^C)$ for
some fixed $C$ depending only on dimension and degree bounds.
A lower bound of inverse polynomial size means $\gg T^{-C}$.
The exponents are independent of $C_*$ and $j$.
In particular $\exp(O((j+1)r))=P^{o(1)}=o(T)$ for
each fixed $\eta>0$.

\section{The quantitative geometric assertion}

Write $Y\to\infty$,
$(\log Y)^{B_1}\le Q\le Y^{1/3}$, $N=|\cQ|$ and
$Q^{20}\le h\le Y$, with $B_1$ sufficiently large
and absolute. The set $A\subset[Y,2Y)$ is $1$-separated and
the symmetric prescribed edges $(x,y,p,q)$ obey
\[
         |px-qy|\le Q/10,\qquad |\cE|\ge T^{-1}YN^2.
\]
Until Section~\ref{app:E:arithsec}, $r$ denotes a fixed
horizontal dimension. Let $g_x(t)=(v_x(t),z_x(t))$ be
polynomial coordinates on
$\R^r\times\R$ with law
\[
        (v,z)(v',z')=(v+v',z+z'+B(v,v')),
\]
where $B$ denotes a nonzero alternating integral form.
Its coefficients have modulus at most $T$. On every edge take
\[
       g_x(qt)=\epsilon_e(t)\,g_y(pt)\,\gamma_e(t).
\]
All coordinate polynomials in this statement have degree at most
$d$ fixed. The left factor has coordinates bounded by $T$ on
$|t-hx/q|\le h/Q$. The right factor has rational coefficients
with a common denominator at most $T$ over the edges.
Choose one comparison per unordered edge and use the
inverse comparison for the reverse direction, taking
the identity on a loop. The left and right factors then
invert in their respective positions. In particular the
right horizontal constants obtained below negate under
reversal. Since $|hx/q-hy/p|\le h/(10Q)$, the reverse
bound on the left factor holds with a constant depending
on $d$ by polynomial interpolation.

\begin{theorem}\label{app:H:geom}
There are $c>0,C<\infty$ depending only on $d,r$ such that
if $2\le T\le N^c$, then for some $0\ne\ell\in\Z^r$ of
norm at most $O(T^C)$, at least $\gg T^{-C}Y$ vertices satisfy
\[
 \ell\cdot v_x(t)=R_x(t)+O(T^C)\qquad (|t-hx|\le h)
\]
with rational polynomials of degree at most $d$ and
denominators at most $O(T^C)$.
\end{theorem}

Every threshold
$N^{-\alpha}$ below with fixed $\alpha>0$ can absorb any of
the specified polynomial losses in $T$ by decreasing $c$.
There will be only a bounded number of losses before or
inside each lift, and the change of central coordinates will
preserve all the input bounds used by the next lift.

\subsection*{Normalizing the horizontal coordinate}
We may exclude the horizontal conclusion on each remaining
vertex for every form and accuracy up to a prescribed polynomial
bound. Indeed the collection of such integral forms has polynomial
size. Either the conclusion follows by pigeonholing, or the union
of the exceptional vertices can be deleted at a cost of at most
$YN^2/(2T)$ edges, by the maximum degree $N^2$.
We will specify the necessary bounds by their uses below.
The size of this exclusion threshold will enter only in the
choice of $c,C$.

Apply Theorem~\ref{app:G:t:pol} successively to the $r$
horizontal coordinates. Clear the given denominator before
application and divide back afterward. The hypotheses hold
because a smooth error on the specified interval has
coefficient of order $i$ about the nearest integer to $hx/q$
of size $\ll_d T (Q/h)^i$, by interpolation.
We retain $\delta YN^2$ or more prescribed edges, with
$\delta\gg T^{-O(1)}$, and obtain on the retained vertices
\[
   v_x(t)=R_x(t)+W_0Y\log(t/(hx))+O(T^{O(1)})
                       \qquad(|t-hx|\le C h)
\]
for every fixed $C$. The rational polynomials $R_x$ have
common denominator polynomial in $T$ after rounding the free
constant term to the nearest integer. We have $|W_0|\le
Y^{O(1)}$. Replace $g_x(t)$ by $g_x(t)(-R_x(t),0)$ on the
right. This changes only the rational right factors in the
edge comparisons, still with a common polynomially bounded
denominator. Apply the group dilation $(v,z)\mapsto(bv,b^2z)$
for a suitable common multiple $b$ of polynomial size to clear
these denominators. With $W_*=bW_0$ we now have
\begin{align*}
 \gamma_e(t)&=(c_e,D_e(t)),\qquad
 &v_x(t)&=W_*Y\log(t/(hx))+O(T^{O(1)}),\\
 c_e&=W_*\Delta_e+O(T^{O(1)}),\qquad
 &\Delta_e&=Y\log(qy/(px)).
\end{align*}
Indeed the right horizontal coordinate differs from a
constant by $O(T^{O(1)})$ on an interval of length $h/Q$
since the two logarithms differ by a constant. A nonconstant
integral polynomial there would have leading coefficient
of modulus at least one, impossible by interpolation.
Thus $c_e\in\Z^r$ is constant. In these formulas
the approximation for $v_x$ holds on every fixed enlargement,
and $|W_*|\le Y^{O(1)}$. One common dilation of polynomial
size suffices by the common denominator conclusion in Part~\ref{app:part:G}.
Any polynomially bounded horizontal obstruction in these new
coordinates gives one of polynomial size in the old coordinates.
In particular we may require
\begin{equation}\label{app:H:irr}
         |a\cdot W_*|\ge H_2\quad
           (0\ne a\in\Z^r,\ |a|\le H_1)
\end{equation}
for any prescribed polynomial bounds $H_1,H_2$.

\section{Lifting the center at small densities}
Our goal is to make every $D_e$ integral on a very fine grid.
We work with ordinary polynomial coefficients, a slightly
stronger condition. For an integer $M\ge1$, say that a
comparison has level $M$ if the right factor belongs to
\[
          \mathcal D_M=\{(c,D(t)):c\in\Z^r,\ D\in\Z[Mt]\}.
\]
These factors are closed under multiplication, inversion and
substitution $t\mapsto a t$ with $a$ integral. Fix a degree
bound $d$ large enough for the central coordinates throughout,
including products of horizontal polynomials. This is possible
because the horizontal coordinates stay fixed and multiplication
in the center only adds terms and bilinear products of horizontal
coordinates. This enlargement does not weaken the horizontal
conclusion. If the rational approximant had degree $i$ above the
original bound, interpolation would bound its leading coefficient
by $T^{O(1)}h^{-i}$. A nonzero such coefficient has magnitude
at least $T^{-O(1)}$, which is impossible for small enough $c$.

\subsection*{Forbidden labels and comparison of paths}
For every prescribed polynomial bound $K$ one can mark $K^{O(1)}$ forbidden
primes of $\cQ$ at each vertex $x$, so that the following is
impossible. For a product $a$ of one or two unmarked primes,
some $0\ne k\in\Z^r$, $|k|\le K$, and $D\in\Z[t]$ of
degree at most $d$,
\begin{equation}\label{app:H:forb}
   k\cdot v_x(a t)=D(t)+O(K)
                          \qquad (|at-hx|\le h).
\end{equation}
Indeed for a fixed $k$ two coprime such $a,a'$ give
$D(t/a)-D'(t/a')=O_K(1)$ on $|t-hx|\le h$.
If the highest nonzero coefficient of positive index is in
degree $i$, it has absolute value at least $(aa')^{-i}$
and at most $O_K(h^{-i})$, impossible. Thus the two
polynomials agree in positive degrees, which by coprimality
makes those coefficients integral. This contradicts the
absence of the horizontal conclusion at a sufficiently large polynomial bound. It suffices to mark the factors of
one bad product for each $k$. The argument allows repeated
factors in $a$.

Here is the uniqueness property that we need. Suppose two
comparisons
\[
   g_x(at)=E_i(t)\,g_y(bt)(c_i,D_i(t)),\qquad i=1,2,
\]
have uniformly bounded left factors on $|at-hx|\le h$ and
$(c_i,D_i)\in\mathcal D_M$. Then $c_1-c_2$ is bounded.
Writing $h_i=(c_i,D_i(t))$, we have
$E_2 E_1^{-1}=g_x(at) h_2^{-1}h_1 g_x(at)^{-1}$.
Its central coordinate
\[
   2B(v_x(at),c_1-c_2)+D_1(t)-D_2(t)-B(c_2,c_1)
\]
is bounded. Thus $2B(v_x(at),c_1-c_2)$ differs from a
polynomial in $\Z[t]$ by a bounded amount. If $a$ is as in \eqref{app:H:forb}
and the bounds there are taken sufficiently large, it
follows that $c_1-c_2\in\rad B$, the kernel of the alternating
form. Then $D_1-D_2$ is constant, since it differs from a
constant by a bounded amount on an interval of length tending
to infinity and has integral coefficients. All bounds in this
application are fixed before marking the primes.

\subsection*{Comparability and clusters}
At a given level $M$, for $(x,p),(y,q)\in A\times\cQ$
write $(x,p)\cR_C(y,q)$ if $|px-qy|\le C Q$ and there is
a comparison as in the original edge identity at level $M$ with $\deg D\le d$ whose left
factor has coordinates bounded by $C$ on both intervals
$|t-hx/q|\le h/Q$ and $|t-hy/p|\le h/Q$.
This is symmetric since inversion negates both coordinates.
All retained prescribed edges belong to $\cR_{C_0}$ for one
initial radius $C_0$ polynomial in $T$. A cluster at radius $C$ is a set whose elements
are pairwise related by $\cR_C$. A cluster contains $O_C(1)$
elements with any specified prime label.

All constants depending on the radius $C\ge C_0$ in this argument are bounded by fixed powers of $1+C$, with the degree and dimension fixed. The following
two facts hold for some larger $C'$.
\begin{enumerate}
 \item If $(x,p),(z,r)$ have sufficiently many common
 neighbours at radius $C$ with distinct prime labels, then
 $(x,p)\cR_{C'}(z,r)$.
 \item Given $y,y',r,s$, suppose
 $(x,p)\cR_C(y,q)$, $(x',p)\cR_C(y',q)$ and
 $(x,r)\cR_C(x',s)$. Then $|ry-sy'|\ll_C Q$.
 Unless $(y,r)\cR_{C'}(y',s)$, there are only $O_C(1)$
 possible labels $p$ in such a configuration.
\end{enumerate}
For the first fact, a common neighbour with label $a$ gives
by composition
\[
              g_x(ra t)=E_a(t)g_z(pa t)(c_a,D_a(t))
\]
with $(c_a,D_a)\in\mathcal D_M$. After replacing $t$ by $t/a$
the smooth factors are bounded on both required intervals.
This follows by polynomial interpolation on constant enlargements
of the intervals, using the location conditions and that all
labels are comparable. The bounds on the factors also follow
directly from the two-step group law. The integer vectors $c_a$
differ by $O_C(1)$, by the horizontal equation. Among sufficiently
many labels we can therefore choose two distinct $a,b$ with
$c_a=c_b$. The two left factors then differ only by a bounded
central correction. Consequently
\[
              D_a(t/a)-D_b(t/b)=O_C(1)
\]
on an interval of length $\asymp h/Q$. By the same leading
coefficient argument as before, the nonconstant coefficients
of these two polynomials coincide. In degree $i$ they belong
both to $(M/a)^i\Z$ and to $(M/b)^i\Z$, hence to $M^i\Z$.
The constant coefficients are integral individually. This
gives the first fact, including the level $M$ condition.
For the second fact, the three comparisons compose to compare
$g_y(sp t)$ with $g_{y'}(rp t)$, through $g_x(sq t)$ and
$g_{x'}(rq t)$. Apply the same argument with $p$ as the
varying label. The location estimates in both facts follow
by the triangle inequality. These arguments require no
forbidden-label conditions.

\subsection*{Covering and regularity}
For each radius $C$ there are covering clusters $K$
of some larger radius, with sum of sizes
$O_C(|A|N)$, such that each member of a cluster $S$ of
radius $C$ and size at least $N^{.99}$ belongs to a $K$
of size at least $|S|$. Also, at all but $O_C(|A|N^{.04})$
pairs $(x,p)$, the union of all such $S$ through the pair
is empty or is a cluster of bounded radius. Call this
regularity at radius $C$. Here and below we work on sets
with $|A|\gg T^{-O(1)}Y$ and allow the reciprocal density as a further polynomial factor.

To see this, fix a constant $m_C$ so that two clusters of
radius $C$ sharing at least $m_C$ points have union of bounded
radius. This follows from the first fact and bounded occupancy
per label. Greedily take clusters $F_i$ of radius $C$, each
of maximum remaining size at least $N^{.99}$ subject to
having intersection of size less than $m_C$ with every previous
choice. In a window $px\in[z-DQ,z+DQ]$, for any fixed $D$,
at most $O_{C,D}(N^{.02})$ of the $F_i$ can have a point.
Indeed these sets lie in an enlarged window with $O_{C,D}(N)$
available points. If there are $m$ such sets, Cauchy--Schwarz
applied to their multiplicity gives
\[
          m^2 N^{1.98}\ll_{C,D}
                      N\left(mN+m^2 m_C\right).
\]
This proves the assertion for large $N$.

Enlarge each $F_i$ by all radius $C$ clusters sharing at least
$m_C$ points with it. Each enlargement has bounded radius by
the first fact applied twice, using that $|F_i|\ge N^{.99}$.
Two enlargements with sufficiently many points in common have
union of bounded radius by the same fact. All other intersecting
pairs have bounded intersection size. Cover the range of $px$
by $O(Y)$ windows of length $Q$. The local bound just proved
shows that the latter intersections have total size
$O_C(YN^{.04})$. Outside them, all enlargements through a
point have pairwise unions of bounded radius, proving
regularity by maximality. For the covering take a largest
eligible $S$ through each covered point and assign the point
to the first $F_i$ meeting $S$ in at least $m_C$ points.
The greedy rule gives $|F_i|\ge |S|$. Adjoin the assigned
points to $F_i$ to form $K_i$. Their total size is admissible
because the original $F_i$ have total size at most
$|A|N+O_C(YN^{.04})$, by counting their bounded intersections.

\subsection*{Moving a cluster}
Fix a label $p_*$. For an edge $(x,y,p,q)\in\cE$ count
triples $(x',y',s)$ with $(x',y',p,q)\in\cE$,
$(x,p_*)\cR_C(x',s)$, but $(y,p_*)$ unrelated to $(y',s)$
at the larger radius $C'$ of the second fact.
The sum over all edges of this count is $O_C(|A|N^2)$.
Indeed there are $O_C(|A|N)$ choices of $y,y',s$ by
location, boundedly many $p$ by the second fact, $N$ choices
of $q$ and at most one choice of $x,x'$ by the prescribed
edge condition.

Also count tuples $(x_i,y_i,s_i)_{i=1,2}$ with
$(x_i,y_i,p,q)\in\cE$,
$(x,p_*)\cR_C(x_1,s_1)$ and
$(x_1,s_1)\cR_C(x_2,s_2)$, but with the last relation failing
at radius $C'$ on the target pair $(y_1,s_1),(y_2,s_2)$.
This sum is $O_C(|A|N^3)$ by applying the first count to
the two indexed edges, summing over $s_1$ in place of $p_*$
and allowing boundedly many choices of $x,y$.

Outside $O_C(|A|N^{1.05})$ edges these counts are at most
$N^{.95}$ and $N^{1.95}$, respectively. Given such an edge,
let $S_1$ be a cluster through $(x,p_*)$ at radius $C$ of size
at least $N^{.989}$, every member $(x',s)$ of which has a
corresponding $y'$ with $(x',y',p,q)\in\cE$. The targets
$(y',s)$ are distinct by location. Join two targets if
related at radius $C'$. The first count shows that $(y,p_*)$
is joined to all but $o(|S_1|)$ targets. The second shows
that all but $o(|S_1|^2)$ pairs are joined. Retain those
of degree at least $3|S_1|/4$. This gives a set $S'$ containing
$(y,p_*)$, of size at least $|S_1|/2$. Any two retained
points have sufficiently many common neighbours of different
labels. Hence $S'$ is a cluster of bounded radius.

\subsection*{Dependence on the radii}
We give the explicit checks on the preceding power losses.
At any one radius bounded by a polynomial in $T$, all the
following costs are polynomial in $T$.
\begin{itemize}
\item The two comparison rules (common neighbours and movement)
use interpolation on polynomial enlargements of the reference
intervals. For polynomials of fixed degree the constants are
polynomial in the enlargement. Composition uses the displayed
group law a bounded number of times. The horizontal path
constants for fixed endpoints vary in a ball of polynomial
radius and hence have polynomially many possible integer
values. Thus the threshold for sufficiently many common
neighbours, the number of exceptional labels in the movement
rule and the increased radius are all polynomially bounded.
The leading coefficient tests there use only that $h/Q^5$
dominates the relevant polynomial bounds.
\item The forbidden primes above are obtained by excluding the
factors of one bad product for each nonzero integral form of
polynomially bounded size. Again the number is polynomially
bounded. The two-path uniqueness argument uses at most four
comparisons, and the form $2B(\,\cdot\,,c_1-c_2)$ in that
argument has polynomial height. The horizontal exclusion
threshold can be taken large enough to allow all these uses.
\item In a bounded enlargement by a factor $C_1$ a window
contains $O(1+C_1)$ points per label. In the covering proof
take $m_{C_1}$ larger than this factor times the above
common-neighbour threshold. The multiplicity estimate there
uses $m_{C_1}\ll N^{.98}$ with a sufficiently small implicit
constant. Consequently both the sum of covering sizes and the
regularity exception count are bounded by polynomial factors
times $YN$ and $YN^{.04}$ respectively. The two exceptional
counts summed before applying Markov's inequality in the movement argument are bounded by polynomial factors times
$YN^2,YN^3$ for each fixed lifting label. The same thresholds
$N^{.95},N^{1.95}$ work in the movement step.
\end{itemize}
These are polynomial bounds whenever the radii are produced by
a fixed number of applications of the rules. This is the reason
for using the bounded number of strong steps from Part~\ref{app:part:G}.

\subsection*{Forming the first clusters}
Apply the graph construction of Sections~\ref{app:G:pathsec}--\ref{app:G:stable} to
the normalized prescribed edges. Here take $\delta=c_0T^{-C_1}$
with a small constant $c_0$ and a sufficiently large fixed
exponent $C_1$, so $|\cE|\ge\delta |A|N^2$ and $\delta$
is also below $1/(1+J_0)$ for the bound $J_0$ below. This
makes the chosen $\sigma$ admissible in the path lemma.
Use its sets
$U,W,V_0,\ldots,V_4$ and its thresholds $t_0,t_1,\sigma,\beta$.
There is a lower bound of inverse polynomial size for the
measure $|U|/Y$, for $t_0$, and for the original parameter
$\kappa$ there, independently of the choice of $\sigma$.
Take $\sigma$ smaller by a polynomial factor than the stated
choice $c_3 t_0^4$, as specified below. The path lemma of
Part~\ref{app:part:G} allows this, and $\beta,t_1$ still have inverse
polynomial lower bounds. At every stage the surviving graph
has the given minimum degree conditions between $U,W$, with
threshold $t_0N^2/2$, and the given length-four path bound
between subsets of $U$ of measure at least $\sigma$.

Here a change in the starting argument is necessary. Two
common neighbours of a pair of points need not by themselves
give the central comparison. Requiring a growing number of
neighbours in an application of dependent random choice could
give a loss larger than any fixed power. Instead group the
middle points by a horizontal vector.

For a path $A_1,M_1,A_2$ of two edges in the graph on labelled
points $(x,p)$, assign the sum $c(A_1,M_1)+c(M_1,A_2)$ of
its two right horizontal constants in the indicated direction.
For fixed endpoints the number of possible sums is at most
$J_0=T^{O(1)}$, including a fixed constant in this bound.
Indeed compose the two comparisons and cancel the intermediate
label over the reals as in the common neighbour argument. The resulting horizontal
constant differs from the same difference of endpoint
polynomials by a polynomially bounded amount on a common
interval.

For fixed endpoints of distinct prime labels, all common
neighbours with the same sum form a cluster of polynomially
bounded radius. For two of these middle points $M_1,M_2$,
the paths between them via $A_1$ and via $A_2$ have equal
horizontal constants, by subtraction of the equal sums.
After removing the respective intermediate labels, their
central right polynomials differ by a bounded polynomial on
an interval of length comparable to $h/Q$, with bound
polynomial in $T$. Indeed the two left factors differ only
by a central factor. The distinct intermediate primes allow
the leading coefficient and coprimality argument above.
This yields exactly the required level $M$ comparison between
$M_1$ and $M_2$.

The number of two-edge walks with middle point over $U$ is
at least $t_0^3YN^3/8$, as in Part~\ref{app:part:G}. There are $O(YN^2)$
possible endpoint pairs and $O(YN^2)$ walks with the two
endpoint labels equal. The walks lying in any class of size
below $\sigma N$ for its endpoints and sum number
$O(J_0\sigma YN^3)$ in total. It suffices to choose
$\sigma=c_3t_0^4/(1+J_0)$, for a sufficiently small absolute
$c_3$. Hence there are at least $\alpha N$ choices of the
lifting label $p_*$ for which at least $4\sigma Y$ pairs
$(u,p_*)$, $u\in U$, are in the initial clusters, with
$\alpha\gg t_0^3$. This follows by dividing the retained walk
count first by $N^2$ per middle point and then using the
bound $|U|\le Y+1$. The threshold $J_0$ here depends only on
the prescribed edge radii, so it can be fixed before
$\sigma,\beta,t_1$.

\subsection*{Preserving the graph}
Use the 13 successive radii of Section~\ref{app:G:one}, each new
radius chosen by the comparison, covering and movement rules
above. Choose the forbidden primes with the bounds for all
these radii. Exclude an edge $(x,y,p,q)$ from both
retained sets if either label is forbidden at either
endpoint. This includes $q$ at $x$ and $p$ at $y$, the
labels in $g_x(qt),g_y(pt)$. The exclusions
cost $T^{O(1)}YN$ edges by separation, and are counted in
both deletion budgets. We may use the original clusters
and the full current graph for witnessing movements.

Write $\gamma=10^{-4}$ as in Part~\ref{app:part:G}. In its choice of the
two sets of edges, normalized by $YN^2$, the costs for strong
and weak thresholds $\theta,N^{-\gamma}$ are now at most
\[
    K\alpha^{-1}(\theta+N^{-.8}),\qquad
    K\alpha^{-1}N^{-\gamma}
\]
for $K$ polynomially bounded. Indeed these estimates sum the
covering sizes, regularity and failed movement counts just
given, exactly as in Part~\ref{app:part:G}. Here $K$ is independent of
$\theta$. Take $\theta=c_5\alpha\beta/K$ with $c_5$ small
enough that deletion of the missing edges from the strong
graph loses at most $\beta/4$ in the length-four path count.
The fraction of irregular starting vertices lost is negligible
compared with $\sigma$.

Four strong steps reach all but $\sigma Y$ of $U$ by the
path bound. The two weak steps for $W,U$ and the four steps
for the remaining sets $V_i$ leave at most
$T^{O(1)}N^{-\gamma}Y$ vertices unreached, by the expansion
and degree bounds in Section~\ref{app:G:one}.
The size bound for the clusters, including the last movement
for the edge check, is
\[
     \sigma N(\theta/2)^4(N^{-\gamma}/2)^7
                         \ge N^{.995}
\]
for small enough $c$. Thus all covering, regularity and
movement estimates apply, including the requirement that a
common label on a moved cluster avoid both forbidden sets.
\subsection*{Solving the simultaneous congruences}
For each reached $x$ let $S(x)$ be the regular union at
the final radius through $(x,p_*)$. It is a cluster
of polynomially bounded radius. For each member $(x',r)$ with $r\ne p_*$
unmarked at $x$, choose a comparison
\begin{equation}\label{app:H:branch}
 g_x(rt)=E_r(t)\,g_{x'}(p_*t)(c_r,D_r(t)),\qquad
                   D_r\in\Z[Mt].
\end{equation}
We suppress the possible dependence on $x'$ in the notation.
There is one $\tau_x\in\Z[Mt]$ of degree at most $d$ for which
\begin{equation}\label{app:H:root}
               D_r(t)+\tau_x(rt)\in\Z[Mp_*t]
\end{equation}
for \emph{all} these members. First solve for one of them
by taking $\tau_x(t)=-D_r(at)$ where $ar\equiv1\bmod p_*^d$.
For another member $(x'',s)$, compare $g_x(rs t)$ with
$g_{x''}(p_*r t)$ directly and by way of $g_{x'}(p_*s t)$.
The link between $x'$ and $x''$ uses the cluster property
and has its central polynomial evaluated at $p_*t$.
All left factors are bounded on $|rs t-hx|\le h$, by the
location conditions and inflation of fixed radii. The
uniqueness property at $x$ applies with $a=rs$. It gives
\[
            D_s(rt)-D_r(st)\in\Z[Mp_*t],
\]
since group products of the right horizontal constants
add only integral constants to the center. Adding
$\tau_x(rs t)$ gives \eqref{app:H:root} for $s$ after removing
the substitution $t\mapsto rt$, by $(r,p_*)=1$ and membership
of the polynomials in $\Z[Mt]$. This proof also covers $s=r$.

For each edge $(x,y,p,q)\in\cE_w$ with both endpoints reached, perform
one further cluster movement from the preceding radius. The useful
cluster and its image have sizes $\ge N^{.995}$
and are contained in $S(x)$ and $S(y)$ respectively.
Choose corresponding members $(x',r),(y',r)$ with
$r\ne p_*$ unmarked at both vertices. Thus
$(x',y',p,q)\in\cE$. Compare $g_x(qr t)$ with $g_y(pr t)$
directly and by the three links through
$g_{x'}(p_* q t)$ and $g_{y'}(p_*p t)$. Apply uniqueness
at $x$ with $a=qr$, allowed by the original edge deletion.
If $D_{x,r},D_{y,r}$ are the two polynomials in \eqref{app:H:branch},
the middle link has central polynomial in $\Z[Mp_*t]$ and
we obtain
\[
        D_e(rt)-D_{x,r}(qt)+D_{y,r}(pt)\in\Z[Mp_*t].
\]
By \eqref{app:H:root} this gives
\[
               D_e(t)+\tau_x(qt)-\tau_y(pt)\in\Z[Mp_*t],
\]
again using $(r,p_*)=1$. Replacing each central coordinate
by $z_x+\tau_x$ therefore lifts the retained prescribed
edges to level $Mp_*$ with the same smooth factors and
horizontal vectors. This exact preservation permits iteration
with the same bounds at every stage.

The normalized external deletion at one lift is at most
$T^{O(1)}N^{-\gamma}\le N^{-\gamma/2}$. The cumulative pruning
argument of Section~\ref{app:G:stable} therefore
applies through $\lfloor(\log Y)^{10}\rfloor$ lifts. Its proof
only requires the stated lower bounds for $t_0,t_1,\beta$,
the smallness of $\sigma$ and the external deletion bound.
The remaining graph has $\gg T^{-O(1)}YN^2$ edges and
minimum degree at least $t_1N^2/2$. The unequal-product
loop count of Part~\ref{app:part:G} applies since $t_1\ge N^{-1/10}$.
\section{Removing the rational central terms}
The final $M$ is the product of the lifting primes and
exceeds every fixed power of $Y$. After the last lift write
$z_x$ for the corrected coordinate.
Write $a_{xi}=[t^i]z_x(t)$.
For every edge and $1\le i\le d$, the edge identity implies
\begin{equation}\label{app:H:mod}
        q^i a_{xi}-p^i a_{yi}
             = [t^i]D_e(t)+O(Y^{O(1)}),\qquad
                        [t^i]D_e\in M^i\Z .
\end{equation}
Indeed the horizontal coordinates, $c_e$ and the coefficients
of every smooth factor have polynomial size in $Y$.

By the path count in Section~\ref{app:G:return}, every remaining
vertex starts a closed path of length $O(\log Y/\log N+1)$
whose products of first and second labels differ.

Telescope \eqref{app:H:mod} along such a path by multiplying by the
intervening label powers. The two products $R_x,S_x$ are
$\le Y^{O(1)}$. Consequently
\[
      (R_x^i-S_x^i)a_{xi}\in M^i\Z+O(Y^{O(1)}).
\]
We can therefore write
\[
       z_x(t)=\sum_{i=1}^d r_{xi}(Mt)^i+\beta_x(t),
\]
with rational $r_{xi}$ of denominator at most $Y^{O(1)}$
and every nonconstant coefficient of $\beta_x$ bounded by
$Y^{O(1)}$. Returning to \eqref{app:H:mod} gives the exact identities
\[
             q^i r_{xi}-p^i r_{yi}=[t^i]D_e/M^i,\qquad i\ge1,
\]
since a nonzero discrepancy would have absolute value at
least $Y^{-O(1)}$, while the upper bound is $Y^{O(1)}/M^i$.
Replacing $z_x$ by $\beta_x$ leaves the edge identity with the same
$\eps_e,c_e$ and central right factor constant.

\section{A real differential equation}
Use the local coordinate $u=u_x(t)=Y\log(t/(hx))$.
The inverse is $t=h x\exp(u/Y)$. Write
\[
 V_x(u)=v_x(h x\exp(u/Y)),\qquad
 Z_x(u)=\beta_x(h x\exp(u/Y))-B(V_x(u)-W_*u,W_*u).
\]
This is left multiplication by $(-(V_x(u)-W_*u),0)$, which
is polynomially bounded for bounded $u$. The new horizontal coordinate
is exactly $W_*u$. On an edge, if $u=u_x(qt)$, then
$u_y(pt)=u-\Delta_e$. The new left factor is still polynomially bounded
for bounded $u$ and has horizontal coordinate
$W_*\Delta_e-c_e$. Thus the central equation is
\begin{equation}\label{app:H:central}
 Z_x(u)-Z_y(u-\Delta_e)=2 B(W_*,c_e)\,u+
                             b_e+E_e(u),
\end{equation}
with a real constant $b_e$ and $E_e(u)=O_C(T^{O(1)})$ for
$|u|\le C$. In fact the two bilinear terms from the group
law are $B(W_*\Delta_e-c_e,W_*(u-\Delta_e))$ and
$B(W_*u-c_e,c_e)$.

All the functions of $u$ here belong to a common vector
space of exponential polynomials
\[
              \sum_{i=0}^{d'} (a_i+b_i u)e^{i u/Y}
\]
where $i$ in the exponent is the integer index and $d'$ is
fixed. Their derivatives of every fixed order on every fixed
compact interval are bounded by a constant times the supremum
on $[-1,1]$, uniformly in $Y$. Indeed they solve the linear
ODE $\prod_{i=0}^{d'}(\partial_u-i/Y)^2 F=0$. Unit initial
jets and $1/Y\in[0,1]$ range over a compact set and the
supremum on $[-1,1]$ has positive minimum for those jets
by uniqueness. In particular bounded families are precompact
in smooth convergence on compact intervals and all limits
as $Y\to\infty$ are polynomials.
With $P_x=Z_x''$ we therefore have
\begin{equation}\label{app:H:jets}
 \begin{split}
   Z'_x(u)-Z'_y(u-\Delta_e)&=2B(W_*,c_e)+O_C(T^{O(1)}),\\
   P_x(u)-P_y(u-\Delta_e)&=O_C(T^{O(1)})\qquad(|u|\le C).
 \end{split}
\end{equation}

\section{A quantitative central obstruction}
Hereafter $K\ge2$ denotes a polynomial bound in $T$, which
can be increased at a bounded number of stages. Use it to
bound $|c_e-W_*\Delta_e|$, both errors in \eqref{app:H:jets}, and
the derivatives of every fixed order needed of these errors.
Recall $|\Delta_e|\ll1$.
\subsection*{Flattening}
In this space there is a uniform constant $c_0>0$ such that
\begin{equation}\label{app:H:diff}
 \|f(\cdot+s)-f\|_{[-1,1]}\ge c_0|s|\,\|f'\|_{[-1,1]}
\end{equation}
for bounded real $s$ and all sufficiently large $Y$.
The norm is the supremum. Subtract $f(0)$ and normalize the
derivative norm to one. These functions are bounded on
$[-1,1]$, hence precompact in smooth convergence on compact
sets, with polynomial limits, by the ODE argument above.
A counterexample with $s\to0$ would give a limit with zero
derivative. For a nonzero limiting shift it would give a
periodic nonconstant polynomial. This proves \eqref{app:H:diff}.
Also any family bounded on $[-1,1]$ by an absolute constant
has a partition into $O(\epsilon^{-O(1)})$ classes of
diameter at most $\epsilon$ on any fixed enlargement.
Indeed quantize the bounded initial jets of the ODE, whose
order is fixed, and use the uniform bound in terms of jets.

Write $M_x=\|P'_x\|_{[-1,1]}$ and choose a small parameter
$\epsilon$ of inverse polynomial size. At adjacent vertices
$K+M_x\asymp K+M_y$ by \eqref{app:H:jets} and the ODE bound,
with absolute constants for fixed degree. For edges with
$2^l\le M_x<2^{l+1}$ and $2^l\ge C K/\epsilon$, use
the same scale on the other side, allowing only vertices
with $M_y\asymp 2^l$. Write
\[
    2^{-l}P_x(u)=n_x+f_x(u),\qquad
    n_x=\lfloor 2^{-l}P_x(0)\rfloor
\]
and similarly for $y$. The shapes $f_x,f_y$ are bounded
on fixed intervals by constants and have derivative norm
bounded below by a positive constant. The integer parts on
an edge differ by $O(1)$. Partition by integer and by shape
at precision $\epsilon$ on a sufficiently enlarged interval.
Two edges with the same pair of classes have displacements
differing by $O(\epsilon)$. Indeed subtract their rescaled
relations \eqref{app:H:jets} and apply \eqref{app:H:diff} to the two
translations of the same shape, restricting the argument
so that the first translation ranges over $[-1,1]$.

For an interval $J$ of length $w$ in a bounded range,
$Y^{-1}\le w\le1$, the number of quadruples in
$S\times S'\times\cQ^2$ with $\Delta_e\in J$, divided by
$N^2$, is at most
\begin{equation}\label{app:H:small}
        C\left(N^{-\alpha}\sqrt{|S||S'|}
                         +w\,|S||S'|/Y\right)
\end{equation}
for absolute $\alpha>0$, by Section~\ref{app:G:ex} after
rescaling the locations on one side.
For the above class pairs use \eqref{app:H:small} and sum over
the scales. Each vertex occurs at a bounded number of scales,
and each class has at most $\epsilon^{-O(1)}$ possible
opposite classes. Thus the total, normalized by $YN^2$,
is
\[
                   O(\epsilon)+O(\epsilon^{-O(1)}N^{-\alpha}).
\]
Choose $\epsilon$ sufficiently small compared with the current
edge density, still of inverse polynomial size. We retain
an inverse polynomial proportion of edges with $M_x,M_y$
polynomially bounded. On these edges $P_x(0),P_y(0)$ differ
by a polynomially bounded amount. Binning them at this width
retains a single bin pair with inverse polynomial edge mass.
Indeed each bin has $O(1)$ possible opposite bins, so
\eqref{app:H:small} bounds all edges touching bins of size below
$\epsilon'Y$ by $O((\epsilon'+N^{-\alpha})YN^2)$, and
$\epsilon'$ can again be taken of inverse polynomial size.
Consequently we may assume
\[
              P_x(u)=A_0+O(K)
\]
on the retained vertices for a common real $A_0$.

\subsection*{The thin set of displacements}
Put $z'_x=Z'_x(0)$ and
\[
 D_*=\max(|A_0|,\|2B(W_*,\cdot)\|),\qquad
 a=A_0/D_*,\qquad \ell=2B(W_*,\cdot)/D_* .
\]
By \eqref{app:H:irr} and the nonzero integer row of $B$ we can
require $D_*$ larger than any prescribed polynomial bound.
From \eqref{app:H:jets} we get
\[
 (z'_x-z'_y)/D_*+a\Delta_e
        =\ell(c_e-W_*\Delta_e)+O(K/D_*).
\]
The normalized endpoint values differ by $O(K)$. Bin them
as above and subtract a common real number from both, so
the new marks $b_x$ are bounded by $K$ after increasing it.
We still have normalized edge mass at least $\rho$ with
$\rho\gg T^{-O(1)}$. On these edges there exist $v$ with
\begin{equation}\label{app:H:strip}
 |v|\le K,\quad v\equiv-W_*\Delta_e\bmod\Z^r,\qquad
       |b_x-b_y+a\Delta_e-\ell(v)|\ll K/D_* .
\end{equation}

We record the quantitative Fourier estimate used here.
For all boxes in the two marks and in the displacement
and torus coordinates
\[
        (b_x,b_y,\Delta_e,W_*\Delta_e\bmod\Z^r),
\]
one can count the quadruples, normalized by $YN^2$, on
any fixed bounded displacement range, at cost
\begin{equation}\label{app:H:box}
 \ll \frac{|\{x:b_x\in I\}|\ |\{y:b_y\in I'\}|}{Y^2}\,
                  w\,v_0+\epsilon_0 .
\end{equation}
Here $I,I'$ are the two mark bins, the displacement interval
has length $w\le1$ and the torus box has volume $v_0$.
The error $\epsilon_0$ can be any prescribed inverse polynomial
in $T$, with \eqref{app:H:irr} imposed at polynomial bounds and
$c$ sufficiently small. All counts in this estimate are
over the full product of vertex and label sets.

To prove \eqref{app:H:box} we use majorants with bounded Fourier
support. For a displacement interval $J$ put $\xi=\epsilon_0$,
and use
\[
 2\,\one_{J+[-\xi,\xi]}*\eta_\xi,\qquad
 \eta_\xi(t)=\xi^{-1}\eta(t/\xi),
\]
where $\eta$ is a nonnegative squared sinc of integral one
with mass at least $1/2$ on $[-1,1]$. This majorizes
$\one_J$ and has Fourier transform bounded by $2(w+2\xi)$,
supported on $|t|\ll1/\xi$.
On the torus use twice the indicator of the box enlarged
by $\xi$ on each side convolved with the product of
Fej\'er kernels of order $\lceil C_r/\xi\rceil$.
The product has mass at least $1/2$ on $[-\xi,\xi]^r$
for $C_r$ large enough, by the bound $O(1/(M\|x\|_\T^2))$
for a kernel of order $M$. The Fourier coefficients are
$O_r(v_0+\xi)$ and vanish for $|k|\gg_r 1/\xi$.

Expand both majorants. The term at frequency $(t,k)$ has
the factor
\[
 \frac1Y\left(\sum_{b_x\in I}x^{-is}\right)
          \left(\sum_{b_y\in I'}y^{is}\right)
           \left|\frac1N\sum_{p\in\cQ}p^{is}\right|^2 ,
       \qquad s=2\pi Y(t+k\cdot W_*).
\]
For $k=0$ the main bound $O((1+|s|)^{-2})$ for the prime
square gives the required first term with $(w+\xi)(v_0+\xi)$
in place of $wv_0$, since the integral in $t$ is $O(1/Y)$.
This change costs $O_r(\xi)$. For $k\ne0$, take $H_2$ in
\eqref{app:H:irr} larger than twice the $t$ cutoff and $H_1$
larger than the frequency cutoff. Then $Y\ll |s|\le
Y^{O(1)}$ and the prime square is $O(N^{-2/3})$ by
Section~\ref{app:G:ex}. This also bounds the error for $k=0$.
On any unit interval of $t$ the absolute integral of the
position product divided by $Y$ is $O(1)$ by Cauchy--Schwarz
and \eqref{app:G:separated}, uniformly in the translation.
The total contribution of these errors is therefore
$O_r(\xi^{-r-1}N^{-2/3})=O_r(\xi)$ for sufficiently small $c$.

Now partition both marks, the displacement, and the torus
into intervals or boxes with side lengths comparable to
$\zeta\le1$ of inverse polynomial size. Take $D_*\gg K/\zeta$.
For each pair of mark bins the union of displacement and torus
boxes meeting \eqref{app:H:strip} has total volume
$O((1+K)^r\zeta)$. Indeed lift the torus box to $[0,1)^r$,
write $v=-u+m$ with $u\in[0,1)^r$ and $|m|\le K+\sqrt r$, and replace the
marks by their bin centers. Every point of a box meeting
the condition lies in one of these $O((1+K)^r)$ slabs
of thickness $O(\zeta)$ in the $(\Delta,u)$ coordinates.
At least one coefficient of the slab equation has absolute
value at least $1/\sqrt r$, since $\max(|a|,\|\ell\|)=1$.
This proves the volume bound. Summing the main terms of
\eqref{app:H:box} over the mark bins therefore costs
$O((1+K)^r\zeta)$ in normalized mass. Choose $\zeta$ so
this is less than $\rho/3$ and use $\epsilon_0$ small enough
that all errors together are less than $\rho/3$. There are
only polynomially many boxes. This contradicts \eqref{app:H:strip}.

All the needed powers in the horizontal exclusion can now be
specified. The comparison and forbidden-prime bounds were
determined by a fixed number of increases of radius, and
the displacement bounds have just been specified in terms of
the surviving edge mass and the smooth estimates. No stage
uses the horizontal exclusion threshold as a bound for the
new smooth errors. This proves Theorem~\ref{app:H:geom}.

\section{Local arithmetic for products of prime divisor counts}
\label{app:E:arithsec}
In this section write $r=\log R$ again. We allow the wider ranges
\begin{equation}\label{app:E:wide}
 \exp(R/r)\le P\le L^2,\qquad
  L^3\le Q\le\exp(R^3),\qquad 0\le j\le r .
\end{equation}
Take any set $\cP$ of primes in $[P,2P)$ with
$V_P\ge R^{-5}$, and all primes in $[Q,2Q)$ for $\cQ$,
so $V_Q\gg R^{-3}$. Write $\nu_j=\nu$ and $W$ as in the statement of
Theorem~\ref{app:H:thm}. Use any $\rho\in\{\nu_j,W,\nu_j W\}$.

\begin{lemma}\label{app:H:weights}
For $X^{1/2}\le Z\le X^2$, at any fixed number of distinct
integer shifts of modulus $\le\exp(2R^3)$, the mean on
$[Z,2Z)$ of the product of translates of $\rho$ is
\begin{equation}\label{app:F:mom}
                  1+O\big(P^{-1}\exp(O((j+1)r))\big).
\end{equation}
With repetitions the upper bound is $\exp(O((j+1)r))$.
Both estimates hold on any interval of length and location
comparable with $Z$.

Fix dimension and degree bounds. For $P\le b'\le\exp(R^3)$,
\begin{equation}\label{app:E:slide}
 \frac1{Zb'}\sum_{Z\le u'<2Z}
 \sup_{I,\Psi}\left|\sum_{n\in I}(\rho(n)-1)\Psi(n)\right|
                        \ll P^{-c_1}
\end{equation}
with $c_1>0$ depending only on the fixed bounds.
Here $I$ is a subinterval of $[u',u'+b')$ and
$\Psi(n)=\psi(n)F(g(n)\Gamma)$ with $|\psi|,|F|\le1$.
Allow any filtered nilmanifold as in Part~\ref{app:part:B} within the
dimension and degree bounds, any polynomial sequence $g$,
and adapted basis rationality, Lipschitz constant of $F$
and period of $\psi$ at most $P^{c_1}$. The result also
applies to maps of bounded ordinary degree in logarithmic
coordinates.
It holds for sums of suprema on disjoint blocks of length
$b'$ in the indicated range, with normalization $1/Z$.
\end{lemma}
\begin{proof}
For the moment estimates expand all prime choices, grouping
the $O(j+1)$ slots by equality of their prime labels. All
moduli are $\le\exp(O((j+1)R^3))=X^{o(1)}$. So is the
number of tuples. By counting residue classes the total
rounding error is $X^{-1/2+o(1)}$. A compatible assignment
contributes the reciprocal of the least common multiple of
the required divisors, before the normalizing factors.
An incompatible one contributes zero, apart from the stated
rounding convention.

When the shifts are distinct, the contribution with no
prime repeated is one up to the probability of a collision
for independent choices with the reciprocal prime weights.
This probability is $O((j+1)^2 R^5/P)$. For a prime used
twice inside one tuple we can sum the reciprocal squares
to get $O(1/P)$. A prime shared by two different shifts
must divide their difference, which has $O(R^3/\log P)$
possible prime factors in the bands. This also saves
$P^{-1}$ up to a power of $R$. For all other labels,
and for the upper bound without distinctness, use at
most one reciprocal prime sum per distinct label. These
sums are bounded. The normalizations cost $R^{O(j+1)}$,
and there are at most $(C(j+1))^{C(j+1)}$ equality
patterns. This proves \eqref{app:F:mom}. In particular
$\exp(O((j+1)r))=P^{o(1)}$ uniformly in \eqref{app:E:wide}.

Use a fixed $s\ge2$ greater than the filtration degree.
A polynomial of ordinary logarithmic degree $k$ is
filtered by repeating each term of the lower central
series $\max(k,1)$ times. This is a filtration by the
bracket rule and the logarithmic coefficients have the
required levels. The rationality and metric changes
to an adapted basis cost fixed powers by the coordinate
bounds of Section~\ref{app:D:conventions}.
Write $b''=\lceil b'\rceil$ and $D=10s b''$. On the
cyclic group of order $D$ put
\[
       f_{u'}(x)=\one_{[b'']}(x)(\rho(u'+x)-1).
\]
With all averages normalized, we have
\begin{equation}\label{app:E:uniformity}
     \E_{Z\le u'<2Z}\|f_{u'}\|_{U^s}^{2^s}
                        \ll P^{-1+o(1)} .
\end{equation}
Indeed each cube on the support lifts to an integer cube.
For distinct vertices the main terms cancel by expanding
the centered product and applying \eqref{app:F:mom}. The
fraction of cubes with repeated vertices is $O_s(1/b'')$,
so the upper moment bound suffices there.

We record the direct estimate for an arbitrary function
$f$ supported in $[b'']$. With $0<\tau<1/2$ and
$M\ge2$ bounding the test parameters in the adapted basis,
\begin{equation}\label{app:E:converse}
 \left|\E_{x\in\Z/D\Z} f(x)\one_I(x)\psi(x)F(g(x)\Gamma)\right|
 \ll \tau\E_x|f(x)|+
       (M/\tau)^{O(1)}\log(2D)\ \|f\|_{U^s}.
\end{equation}
Here $I$ is a subinterval of $[b'']$, and the translation by $u'$ is
incorporated in the orbit and periodic function.
To see this, use the corner completion proof of
Lemma~\ref{app:C:direct}. In the present fixed dimension all
its coordinate, metric and covering bounds are polynomial.
On integer cubes the value of $F$ at the origin is thus
approximated to $\tau$ by a sum of $(M/\tau)^{O(1)}$
products of one-bounded functions at the other vertices.
One uses the same cube with all directions reversed so
that the missing vertex is the origin.

For $x\in[b'']$ take uniform steps in the cyclic group
and impose that all $s$ singleton vertices $x+v_i$ lie
in $[b'']$. This has probability exactly $(b''/D)^s$
for every such $x$. All other vertices then have representatives
in $[-s b'',s b'']$ with the integer cube identities.
Multiply by the singleton restrictions, include them in the
other vertex functions, and divide by this common probability.
Gowers--Cauchy--Schwarz bounds the main term by
$(M/\tau)^{O(1)}\|f\one_I\psi\|_{U^s}$. The Fourier
coefficient sum in absolute value of $\one_I\psi$ on the cyclic
group is $O(M\log(2D))$, by expanding the period into
at most $M$ frequencies, then summing the geometric
progression bound at all cyclic frequencies. This needs
no divisibility of $D$ by the period. The triangle
inequality and invariance under linear twists for $s\ge2$
give \eqref{app:E:converse}.

Apply \eqref{app:E:converse} with $\tau=P^{-\epsilon}$
for a sufficiently small fixed $\epsilon>0$. The expectation
of the absolute mean of $f_{u'}$ is bounded by the moment
estimates. We have $\log(2D)=P^{o(1)}$. By
\eqref{app:E:uniformity} and H\"older, the second term saves
a fixed power of $P$ if $c_1$ is sufficiently small in terms
of $\epsilon$ and the degree and dimension bounds.
Decreasing $c_1$ gives \eqref{app:E:slide}, since the right
side of \eqref{app:E:converse} is uniform over the tests.
Each disjoint block lies in $\gg b'$ sliding intervals
of length $3b'$ with bounded multiplicity. The proof
allows this constant enlargement of lengths and of the
ambient range. This gives the partition assertion.
\end{proof}

\section{Quantitative transfer of the weights}\label{app:H:arithmetic}
Return to $X,P,Q,h$ and $T=P^\eta$. In the proof we can
take $\eta$ small enough to absorb any fixed polynomial
loss in $T$ into a fixed positive power of $P$.
We give details to avoid any compactness loss in passing
between the arithmetic and the geometric assertions.

\paragraph{Rational coordinates.}
We use \cite[Appendix A]{GT} throughout. In fixed dimension, for
a Mal'cev basis of polynomial rationality in $T$, logarithmic
coordinates and Mal'cev coordinates of the second kind are
related by bounded-degree polynomials of rational height
polynomial in $T$. This follows also by the triangular
Baker--Campbell--Hausdorff formula. The same bounds hold for
group multiplication and inversion. Rational subspaces defined
with polynomial heights have bases and complements with
polynomial heights by linear algebra. Lower central spaces
are obtained by taking spans of brackets of bounded length.
Subgroups and quotients by rational normal subgroups of
these heights have Mal'cev bases of polynomial rationality,
with inclusion and quotient maps of polynomial rational height
on the Lie algebras. Indeed in a rational basis extending one
of the subspace bases, the logarithm of the lattice lies between
$q\Z^m$ and $q^{-1}\Z^m$ for some polynomially bounded $q$,
by the coordinate changes and clearing denominators.
This property passes to intersections and projections.
Apply the weak basis argument in Section~\ref{app:D:conventions}
(see also \cite[Lemmas B.10--B.12]{L} and \cite[Propositions A.9--A.10]{GT}).
The same argument works with the lattice conjugated by a
rational element of polynomial height.

On bounded sets of polynomial radius the coordinate maps are
Lipschitz with polynomial constants, including comparison with
the group metrics of \cite[Lemmas A.3--A.6]{GT}. The nilmanifolds
have representatives of polynomial size by the fundamental
box. In particular their covering numbers at any inverse
polynomial scale are polynomially bounded. Pulling back
observables by a subgroup inclusion, or by a left translation
of polynomial size, preserves polynomial Lipschitz bounds
on the appropriate quotients. For a descended function one
can lift small increments in the quotient group by a rational
linear section in logarithmic coordinates of polynomial size.
This gives the same Lipschitz assertion for a quotient when
the function is constant on the fibres.

A rational polynomial factor with logarithmic coefficients of
common denominator bounded by a polynomial, of fixed degree,
has polynomially bounded period modulo the lattice, regardless
of the coefficient numerators. Indeed in $\gamma(t)^{-1}
\gamma(t+b)$ every coordinate polynomial in $t,b$ vanishes
at $b=0$, and the new denominators are polynomially bounded.
A sufficiently divisible $b$ of polynomial size gives lattice
values at every integer. There are bounded representatives
of its cosets of polynomial rational height by successive
Mal'cev reduction. These calculations require clearing the
denominators of only a bounded number of coefficients at
a time.

\paragraph{The weight estimate.}
We will apply Lemma~\ref{app:H:weights} to both $\nu$ and $\nu W$
at locations comparable with $X$ and $X/Q$, on blocks
of length comparable with $h$ or $h/Q$. These are within
its ranges because $h\ge Q^{20}$, $Q\gg L^{B_0}$ and
$\log h\le C_*R^2$. For any prescribed fixed power $T^{C_1}$
we can take $\eta$ small enough for the rationality, period
and Lipschitz bounds to be covered. Changes of filtration
or passage to the product of two tests use only fixed
degree and dimension bounds.

\subsection*{The Archimedean estimate}
For every fixed $C_2$ and $\eta$ sufficiently small,
the total of maximal subinterval sums of
$f(n)\psi(n)n^{i\tau}$ on separated blocks of length $h$
in $[X,2X]$ is $\ll X T^{-C_2}$, uniformly for a common
$|\tau|\le X^{O(1)}$ and even for periodic functions $\psi$
of period at most $T^{C_2}$ chosen separately on each block.
All periodic functions here have modulus at most one.
It suffices to prove the bound with any desired polynomial
saving in $T$ for each fixed residue class and modulus
up to this threshold and then sum over all choices.
We require $T^{C_2}<P$.

Separate the greatest common divisor $g$ with the modulus,
divide by $g$ and expand in Dirichlet characters. The marks
are unchanged. Set $X'=X/g$, $h'=h/g$. Writing $f'(n)=\lambda(n)\chi(n)\nu(n)W(n)$, we have for $0\le v\le 4h'/X'$
\[
 \int_{X'/2}^{3X'}\left|\frac1{h'}
        \sum_{x<n\le e^v x} f'(n)n^{i\tau}\right|^2\frac{dx}x
   \ll \int_{\R}
    \frac{|D_1(\tau-u)D_2(\tau-u)|^2}{1+(u h'/X')^2}\,du ,
\]
where
\[
 D_1(s)=\frac1{QV_Q}\sum_{q\in\cQ}\chi(q)q^{is},\quad
 D_2(s)=\frac Q{X'}\sum_{X'/(5Q)\le n\le4X'/Q}
                        \lambda(n)\chi(n)\nu(n)n^{is}.
\]
Indeed the Dirichlet polynomial of the relevant convolution,
divided by $X'$, is $-D_1 D_2$. The extracted prime is
coprime to the primes in $\nu$ and the cofactor range covers
these intervals. Apply Plancherel in $\log x$, using
$\min(v,2/|u|)$ for the Fourier transform bound of the
interval indicator. Both polynomials are $O(1)$ by the
first moments. The tail beyond a sufficiently
large fixed power of $X$ is negligible. By \cite{D} and the prime
calculation in Section~\ref{app:G:ex}, on the remaining range
\[
 |D_1(s)|\ll (1+|s|)^{-1}+Q^{-1/2}L^5,\qquad
 \int_{\mathcal J}|D_2(s)|^2ds
       \ll(1+|\mathcal J|Q/X')P^{o(1)}
\]
on any interval $\mathcal J$. The second estimate is the
Dirichlet polynomial mean square bound, using \eqref{app:F:mom}
at the cofactor scale and $\exp(O((j+1)r))=P^{o(1)}$.
Since $h'\gg Q^2$, the contribution from the prime error
is $O(Q^{-1}L^{10}P^{o(1)})$
by dyadic summation. For the first term it is enough to bound
$D_2(s)$ by an arbitrary negative power of $L$ when
$|s|\le L^{C_3}$, for any fixed $C_3$. Outside this range
use integrability of $(1+|s|)^{-2}$.
Expand $\nu$ and remove its prime factors. The cofactor
lengths are $X^{1+o(1)}$ since $\log Q+j\log(2P)=O(R^2)$,
and the normalized reciprocal weights for all ordered
tuples sum to one. In the low-height range the modulus
and $|s|$ are bounded by fixed powers of $L$, since
$P\le L^2$. Use
$\lambda(n)=\sum_{a^2\mid n}\mu_{\rm Mob}(n/a^2)$ with the
M\"obius function $\mu_{\rm Mob}$, truncate $a$ at a
sufficiently large logarithmic power and expand the character
in additive characters. Davenport's bound \cite{Da} (see also
\cite{GT2}) saves any
fixed power of $L$, which absorbs partial summation and
all these fixed logarithmic losses.
It follows that the displayed integral is $O(P^{-c_3})$
for an absolute $c_3>0$.

For the prefix approximation use a mesh
$\theta=P^{-c_3/10}$ and backward translations of length
$\theta h'$ at each block. For clarity, approximate a prefix from a
block start $x_0$ by $(x,e^v x]$, with $x$ averaged from
$x_0-\theta h'$ to $x_0$ and $v$ a nearest mesh multiple
of $\theta h'/X'$ to the logarithmic length. The two
changed endpoints are within $O(\theta h')$ of the originals.
A subinterval is a difference of two prefixes. At each
of the $O(\theta^{-1})$ values of $v$ the averaging ranges
have bounded multiplicity. Cauchy--Schwarz and the integral
estimate give a contribution at most
$O(X'\theta^{-2}P^{-c_3/2})$ per character and class.
The strips at moving endpoints have total length
$O(\theta X')$ and bounded multiplicity, so contribute
$O(X'\sqrt{\theta}\,P^{o(1)})$ by the global second
moment. Fixed boundary changes in the dyadic range are
harmless. This proves the asserted estimate after taking
$\eta$ sufficiently small.

\section{Proof of the marked estimate}\label{app:H:extract}
We explain the quantitative extraction to ensure that no
uniform approximation in a growing class of observables
has a hidden cost. Throughout, a significant quantity means
one bounded below by an inverse polynomial in $T$ in the
indicated normalization. The bounds on the exponents will
depend only on $m,k$.

Suppose the displayed average in the theorem exceeds $1/T$.
Use $H=100h$, $Y=X/H$ and
choose a $1$-separated set of locations $x\in[Y,2Y)$,
each carrying an interval inside $[Hx,Hx+h]$ with significant
absolute correlation after division by $h$. The number of
locations divided by $Y$ is significant. Indeed the normalized
mass of $\nu W$ on sliding blocks differs from one with
mean absolute error $O(P^{-c_1})$ by Lemma~\ref{app:H:weights}.
Discard the blocks of mass greater than twice the expected
mass, then use greedy separation. On all selected blocks the
mass is $O(h)$.

There are only polynomially many possible group models at
the stated rationality, up to the identification by their
ordered bases. The structure constants determine the simply
connected group, and Mal'cev integer coordinates specify
the lattice. Thus we can keep one model with significantly
many locations. The functions $F_x$ can remain different.
For each block one may sum over the classes of its periodic
weight and retain one class losing at most a polynomial
factor. The same selection can be made for new periodic
weights below.

We induct on dimension. The induction permits replacing $T$
by any prescribed fixed power of $T$, with fixed enlarged
degree bound, by choosing $\eta$ smaller. More precisely,
if a lower-dimensional reduction produces significant
correlation and polynomial data, choose a power $T'=T^C$
larger than the data bounds and the reciprocal of the
correlation (including losses in passing to sliding averages).
Taking $C$ slightly larger contradicts the lower-dimensional
bound as soon as $\eta C$ is below its exponent. The resulting
test class is contained in the one allowed by that bound
and its conclusion is at most a constant times $1/T'$.
For this purpose, separated selected blocks give significant
sliding averages at length $3h$ by containment, including
interval cutoffs. At the left endpoint one may discard the
first $O(1)$ selected blocks. Multiplying $h$ by a fixed
constant is allowed by increasing $C_*$ by one. The dimension-zero case
follows from the Archimedean estimate.

\subsection*{Arithmetic comparisons}
On any such significant set of blocks let $A(n)$ be the
chosen tests on the intervals, zero elsewhere, with phases
aligned. Cauchy--Schwarz in the cofactor after extracting $q$
from $W$ gives
\[
 \sum_{m'\asymp X/Q}\nu(m')
              \left|\sum_{q\in\cQ} A(qm')\right|^2
                 \gg T^{-O(1)}(X/Q)N^2 .
\]
This uses $\lambda(qm')=-\lambda(m')$, $\nu(qm')=\nu(m')$
and $QV_Q\asymp N$. For fixed $p,q$ the products
$A(qm')\overline{A(pm')}$ are on each block of length
comparable to $h/Q$ bounded sums of tests as in
Lemma~\ref{app:H:weights}, since the models, periods and Lipschitz
constants still have polynomial bounds. Thus the weight
$\nu$ may be replaced by one after expansion, with negligible
error relative to the lower bound. Each overlap comes from
$|px-qy|\le Q/10$ and has length at most $h/Q+1$. There
are $O(YN^2)$ possible edges. We get a symmetric graph
of significant density in that normalization, with the
correlation of $A_x(qt)$ and $A_y(pt)$ on the common
interval significant after division by $h/Q$ on each edge.
Loops are negligible by location. Here $A_x$ denotes the
test on the selected interval of $x$ including its cutoff.

For an abelian group, truncate the Fourier expansion of
each observable by Fej\'er averaging before extraction.
Frequencies of polynomial size give any required inverse
polynomial uniform error by the Lipschitz bound. Select
one frequency per vertex with significant correlation, so
that each test is a polynomial phase times a periodic factor.
On significant edges fix a class of the combined periods
retaining a significant sum. The scalar case of
\cite[Theorem 2.9]{GT} gives the difference of the phases as a
rational polynomial of polynomial denominator plus a
polynomial bounded by a polynomial in $T$ on the whole edge
interval used in Part~\ref{app:part:G}. Indeed use the binomial coefficients
on the selected progression, clear the fixed factorials,
undo its polynomially bounded step and interpolate from
the significant length to the full interval. A free constant
can be rounded. Pigeonhole a common denominator among the
edges and use Theorem~\ref{app:G:t:pol}.
One thereby obtains at significantly many vertices a common
Archimedean phase of height polynomial in $X$, a periodic
factor of polynomial period in $T$ and a smooth phase factor
of total variation polynomial in $T$. Partial summation
and the Archimedean estimate contradict the selected
correlations. Constant phases require only that estimate.

\subsection*{Reducing dimension}
For nonabelian groups, first decompose the functions under
the central torus, before extracting edges. The torus has
coordinates of polynomial rational height by the subgroup
basis calculation. Fej\'er averaging gives a polynomial number
of characters up to any required inverse polynomial accuracy,
since the central translation is Lipschitz with polynomial
control. Select a central component at each vertex and
pigeonhole one common character retaining significant mass.
Each component still has modulus at most one and polynomial
Lipschitz norm. If the connected kernel in the center is
positive dimensional, descend to the smaller quotient and
apply induction. We can therefore assume the center is
one dimensional and the common vertical character is nonzero.

At this point we can exclude any nonzero rational linear
form $\xi$ of polynomial height on the abelianization
satisfying
\begin{equation}\label{app:H:hor}
       \xi(\log g_x(t))=R_x(t)+O(K)\qquad(|t-Hx|\le H)
\end{equation}
with $R_x$ of polynomial denominator, bounded degree and
$K$ polynomial in $T$. As in the proof of
Theorem~\ref{app:H:geom} this means that any polynomial bounds
required later can be fixed in advance and exceptions at
those thresholds can be removed at negligible cost.
Indeed if the exceptions have significant density, fix
one such form by pigeonholing. Use a rational $U$ of
polynomial height with $\xi(U)=1$ to write
\[
 g_x(t)=\epsilon_x(t)\,g'_x(t)\,\exp(R_x(t) U),
 \qquad
 \epsilon_x(t)=\exp((\xi(\log g_x(t))-R_x(t))U).
\]
Then $g'_x$ is in the normal rational subgroup
$G'=\exp(\ker\xi)$. The left factor can be frozen to the
required accuracy by polynomially many subintervals by
interpolation and the coordinate bounds. Split into the
polynomially many residue classes of the last factor and
use a rational representative $y$ of polynomial height.
On each piece the test is
\[
  F_x(\epsilon y(y^{-1}g'_x(t)y)\Gamma).
\]
Here $y^{-1}g'_x(t)y$ lies in $G'$ and the observable
$z\mapsto F_x(\epsilon y z\Gamma)$ is defined on
$G'/(G'\cap\Gamma)$ with polynomial Lipschitz bound.
The degree after these operations is bounded in terms of
$m,k$ by the group law. On each block select a piece and
residue retaining a significant sum. This gives the
contradiction by induction. In particular one need not
take a net of all the $F_x$.

We can also exclude \eqref{app:H:hor} for $g_x(qt)$ on the
cofactor interval, except at polynomially many input labels
at each vertex. For each form and denominator, two coprime
such labels would give \eqref{app:H:hor} on the original interval
by the leading coefficient argument of the forbidden-label calculation above, after clearing the denominator.
All bounds grow only polynomially, including those from
interpolation on a significant subinterval. The lost edges
cost at most $T^{O(1)}YN$ by separation.

\subsection*{The subdirect product}
Use the graph from the arithmetic comparison on the
remaining vertical tests. We justify that the comparison
with one rational automorphism incurs only polynomial
losses. For a significant edge factor the pair polynomial
in $G^2$ as
\[
       (g_x(qt),g_y(pt))=\mathcal U(t)\,h_0(t)\,\mathcal V(t)
\]
where $\mathcal U$ is smooth with polynomial bounds on
the cofactor interval, $\mathcal V$ has polynomial denominator,
and $h_0$ takes values in a connected rational subgroup $K$
of polynomial height. Start with $K=G^2$ and trivial outer
factors. A proper projection of $K$ to either factor yields
a nonzero rational horizontal form annihilating that
projection. Indeed a subalgebra surjecting to the abelianization
of a nilpotent Lie algebra is the whole algebra, by successive
brackets. The form has polynomial height by linear algebra.
Applying it to the factorization gives the excluded horizontal
approximation on a dilated orbit.

Assume both projections are onto. If either has nontrivial
kernel, the other factor contains a nonzero ideal coming
from this kernel, hence a nonzero central direction, by
taking brackets to the last nonzero stage. Thus $K$ contains
a full one-sided center. Split by the combined periods of
the tests and $\mathcal V(t)\Gamma^2$, freeze $\mathcal U$
on a polynomial subdivision at accuracy small compared with
the correlation, and choose a progression retaining a
significant sum. Its length relative to $h/Q$ is of inverse
polynomial size and its step is polynomially bounded.
For the fixed rational representative $y$ of the right
factor the resulting observable is defined on
$K/(K\cap y\Gamma^2 y^{-1})$, with polynomial rationality
and Lipschitz bounds. Its Haar integral vanishes by the
one-sided center and the nonzero vertical character.
Use the lower central filtration of $K$ with each
positive layer repeated a number of times equal to a
bound for the logarithmic degree of $h_0$, and an adapted
basis for $K\cap y\Gamma^2y^{-1}$. Then \cite[Theorem 2.9]{GT}
gives a nonzero rational
horizontal form of polynomial height on $K$ whose value
on $h_0$ is rational of polynomial denominator plus a
smooth polynomial with polynomial bounds. As in the
abelian case undo the step and interpolate back to the
full edge interval. The removal procedure of \eqref{app:H:hor}
inside $K$ reduces its dimension while preserving the
factorization with polynomial bounds. At each stage use
the original significant correlation for the test of
the new factorization. At most $2m$ reductions are possible.

It follows that $K$ must be the graph of a rational
automorphism $\phi$ from the second factor to the first.
Its height is polynomial by linear algebra. Writing the two
coordinates of $\mathcal U,\mathcal V$ as $U_i,V_i$, we get
\[
    g_x(qt)=U_1\phi(U_2^{-1})\,\phi(g_y(pt))\,
                                    \phi(V_2^{-1})V_1
\]
with polynomial smooth bounds and rational denominator. Pigeonhole a single automorphism and a common
denominator, keeping significant edge mass. A random
bipartition retains a fixed fraction of these directed edges
from the left side to the right. Replace $g_y$ by its image
under the automorphism on the right side, and symmetrize
the comparisons by inversion.

Finally project to a two-step quotient preserving the entire
abelianization and one nonzero commutator direction.
Let $\mathfrak g=\Lie G$, $\mathfrak g_2=[\mathfrak g,\mathfrak g]$
and $\mathfrak g_3=[\mathfrak g,\mathfrak g_2]$.
The rational vector space $\mathfrak g_2/\mathfrak g_3$
is nonzero since $G$ is nonabelian and nilpotent. Use a
rational splitting in $\mathfrak g/\mathfrak g_3$ and a
nonzero rational functional on $\mathfrak g_2/\mathfrak g_3$.
The resulting quotient keeps the entire abelianization
and a one-dimensional commutator coordinate. Its group law
in logarithmic coordinates is the one in
Theorem~\ref{app:H:geom}, with $B$ given by half the projected
bracket. Scale the functional to make $B$ integral, preserving
its nonvanishing.  The splitting, functional and
integer rescaling of the form have polynomial height by
linear algebra. The degrees are bounded in terms of $m,k$.
Consequently Theorem~\ref{app:H:geom}, with length $H$ and
parameter a fixed power of $T$, applies. Indeed $\log Y\sim L$,
$Q,H=Y^{o(1)}$ and $H\ge Q^{20}$. We choose $B_0>B_1$
and all the scalar prime estimates are within the range
of Section~\ref{app:G:ex}. Its conclusion
is precisely a horizontal obstruction \eqref{app:H:hor} on
significantly many original vertices, after undoing the
automorphism on one side if necessary.

\paragraph{Dependence of the exponent.}
All polynomial losses in this last extraction are determined
by the input bounds and the significant edge threshold.
They do not depend on the accuracy chosen to exclude
\eqref{app:H:hor}. We can thus first fix the polynomial thresholds
needed for the subdirect product and the geometric assertion,
then the thresholds at the original vertices needed to
cover the two-prime comparison. The losses in the
lower-dimensional applications now involve a finite list
of fixed powers. Choose $\eta$ small enough for those
applications, Lemma~\ref{app:H:weights}, the Archimedean estimate,
Part~\ref{app:part:G} and Theorem~\ref{app:H:geom}. The number of choices of
degree and dimension bounds used in this induction depends
only on $m,k$. This completes the proof of Theorem~\ref{app:H:thm}.
\clearpage
\clearpage
\makeatletter\renewcommand*\toclevel@part{-1}\makeatother
\righthead{References}
\phantomsection
\addcontentsline{toc}{part}{References}
\begingroup
\small
\begin{thebibliography}{99}
\setlength{\itemsep}{.52em}
\setlength{\parskip}{0pt}

\bibitem{Ch}
S. Chowla, \emph{The Riemann Hypothesis and Hilbert's Tenth Problem},
Mathematics and its Applications \textbf{4}, Gordon and Breach, New York, 1965.

\bibitem{Da}
H. Davenport, \href{https://doi.org/10.1093/qmath/os-8.1.313}{\emph{On some
infinite series involving arithmetical functions (II)}}, Quart. J. Math.
Oxford Ser. \textbf{8} (1937), 313--320.

\bibitem{GT}
B. Green and T. Tao, \href{https://arxiv.org/abs/0709.3562}{\emph{The
quantitative behaviour of polynomial orbits on nilmanifolds}},
Ann. of Math. (2) \textbf{175} (2012), 465--540.

\bibitem{GT2}
B. Green and T. Tao,
\href{https://doi.org/10.4007/annals.2012.175.2.3}{\emph{The M\"obius
function is strongly orthogonal to nilsequences}},
Ann. of Math. (2) \textbf{175} (2012), 541--566.

\bibitem{GTZ}
B. Green, T. Tao and T. Ziegler,
\href{https://arxiv.org/abs/1009.3998}{\emph{An inverse theorem for the
Gowers $U^{s+1}[N]$-norm}}, Ann. of Math. (2) \textbf{176} (2012), 1231--1372.

\bibitem{H}
S. D. Hughes, \emph{Two-point Chowla and multiplicative functions
at shifted primes}, \href{https://arxiv.org/abs/2612.15815}{arXiv:2612.15815} (2026).

\bibitem{KKL}
N. Kravitz, B. Kuca and J. Leng,
\href{https://arxiv.org/abs/2407.08636}{\emph{Quantitative concatenation
for polynomial box norms}}, Adv. Math. \textbf{489} (2026), 110820.

\bibitem{L}
J. Leng, \emph{Efficient equidistribution of nilsequences},
\href{https://arxiv.org/abs/2312.10772v5}{arXiv:2312.10772v5} (2024).

\bibitem{LSS}
J. Leng, A. Sah and M. Sawhney, \emph{Quasipolynomial bounds on the
inverse theorem for the Gowers $U^{s+1}[N]$-norm},
\href{https://arxiv.org/abs/2402.17994v3}{arXiv:2402.17994v3} (2024).

\bibitem{M}
K. Matom\"aki, M. Radziwi\l\l, T. Tao, J. Ter\"av\"ainen and T. Ziegler,
\href{https://arxiv.org/abs/2007.15644}{\emph{Higher uniformity of bounded
multiplicative functions in short intervals on average}}, Ann. of Math.
(2) \textbf{197} (2023), 739--857.

\bibitem{O}
OpenAI,
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/Ordinary-two-point-correlations-of-multiplicative-functions-September-24-2026/final.pdf}{\emph{Ordinary two-point correlations of multiplicative functions}},
OpenAI Math Release, preprint, 24 September 2026.

\bibitem{D}
OpenAI,
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/The-extended-Riemann-hypothesis-for-Dedekind-zeta-functions-December-11-2026/paper.pdf}{\emph{The extended Riemann hypothesis for Dedekind zeta functions}},
OpenAI Math Release, preprint, 11 December 2026.

\bibitem{P}
C. Pilatte, \emph{Improved bounds for the Fourier uniformity conjecture},
\href{https://arxiv.org/abs/2604.26564}{arXiv:2604.26564} (2026).

\bibitem{Ra}
O. Ramar\'e, \href{https://doi.org/10.1007/978-3-319-74908-2_16}{\emph{Chowla's
conjecture: from the Liouville function to the Moebius function}}, in
\emph{Ergodic Theory and Dynamical Systems in their Interactions with
Arithmetics and Combinatorics}, Springer, 2018, 317--323.

\bibitem{Ta}
T. Tao, \href{https://arxiv.org/abs/1509.05422}{\emph{The logarithmically
averaged Chowla and Elliott conjectures for two-point correlations}},
Forum Math. Pi \textbf{4} (2016), e8.

\bibitem{T}
T. Tao, \href{https://arxiv.org/abs/1605.04628}{\emph{Equivalence of the
logarithmically averaged Chowla and Sarnak conjectures}}, in \emph{Number
Theory -- Diophantine Problems, Uniform Distribution and Applications},
Springer, 2017, 391--421.

\bibitem{TTa}
T. Tao and J. Ter\"av\"ainen, \href{https://arxiv.org/abs/1809.02518}{\emph{The
structure of correlations of multiplicative functions at almost all scales, with
applications to the Chowla and Elliott conjectures}}, Algebra Number Theory
\textbf{13} (2019), 2103--2150.

\bibitem{TTl}
T. Tao and J. Ter\"av\"ainen, \href{https://arxiv.org/abs/1708.02610}{\emph{The
structure of logarithmically averaged correlations of multiplicative functions,
with applications to the Chowla and Elliott conjectures}}, Duke Math. J.
\textbf{168} (2019), 1977--2027.

\bibitem{TT}
T. Tao and J. Ter\"av\"ainen,
\href{https://arxiv.org/abs/2107.02158}{\emph{Quantitative bounds for Gowers
uniformity of the M\"obius and von Mangoldt functions}}, J. Eur. Math. Soc.
\textbf{27} (2025), 1321--1384.

\bibitem{Wa}
M. N. Walsh, \emph{Stability under scaling in the local phases of
multiplicative functions}, \href{https://arxiv.org/abs/2310.07873}{arXiv:2310.07873}
(2023).
\end{thebibliography}
\endgroup
\end{document}